\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,booktabs,array,tabularx,verbatim,xcolor}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\repo}{https://github.com/mingusb/twin-primes}
\newcommand{\go}[2]{\href{\repo/blob/main/#1.lean}{#2}}
\newcommand{\rowface}[1]{{\fontfamily{lmtt}\fontseries{b}\upshape\selectfont #1}}
\newcommand{\rid}[1]{\leavevmode\hypertarget{#1}{\rowface{#1}}}
\newcommand{\linkrow}[1]{\hyperlink{#1}{\rowface{#1}}}
\newcommand{\toid}[1]{Feeds \linkrow{#1}}
\newcommand{\fromid}[1]{Uses \linkrow{#1}}
\newcommand{\ifid}[1]{If~\linkrow{#1}}
\newcommand{\sameid}[1]{With~\linkrow{#1}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\Count}{\mathcal{T}}
\newcommand{\dbar}{\overline d}
\newcommand{\pbar}{\underline P}

\newcommand{\catrow}[2]{\addlinespace\multicolumn{#1}{@{}l}{\bfseries #2}\\}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{V}{>{\raggedright\arraybackslash}X}
\newcommand{\tableface}{\footnotesize\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.17}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lpf}{lpf}

\DeclareMathOperator{\lcm}{lcm}

\newcommand{\proofref}[1]{\unskip\nobreak\hspace{2pt}\href{\repo/blob/main/paper/PROOFS.md\##1}{\textsuperscript{\textsf{Lean}}}}

\input glyphtounicode
\definecolor{ink}{HTML}{164B63}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A Calculator for Twin-Prime Bounds},pdfauthor={Brian Mingus},
 pdfsubject={Number theory. Prime pairs, sieve weights and admissible sets}}
\title{A Calculator for Twin-Prime Bounds}
\author{Brian Mingus\thanks{OpenAI Codex assisted with literature searches, calculations, proofs, programming, drafting and review. The automated reviews were not independent human peer review.}\\
\small Cognatory, LLC\\
\small\href{mailto:brian@cognatory.com}{brian@cognatory.com}}
\date{\small December 2026}
\begin{document}
\maketitle
\vspace{-1.15em}
{\centering\sffamily\bfseries\setlength{\fboxsep}{5pt}%
\href{https://mingusb.github.io/twin-primes/}{\colorbox{ink}{\textcolor{white}{\strut\quad Open the live calculator\enspace$\nearrow$\quad}}}%
\hspace{9pt}%
\href{\repo}{\colorbox{ink!9}{\textcolor{ink}{\strut\quad GitHub repository\enspace$\nearrow$\quad}}}\par}
\vspace{-0.5em}
\begin{abstract}
How many twin pairs do two estimates guarantee if each estimate alone allows none? For $4096<p\le8192$, two sieves on $p+2$ together guarantee 65 pairs. Direct counting gives 70. I compute the least count consistent with any finite list of nested sieves in this model. For each fixed $k\ge0$ and all sufficiently large $X$, at least $0.343248\,M(\log\log X)^k/k!$ of the neighbors $p+2$ with $X<p\le2X$ have $k+1$ or $k+2$ prime factors, counted with repetition. Here $M$ is the Hardy--Littlewood prediction for twins in the interval. After screening out small prime factors I recover the twin count from the total and $O(\log\log X)$ cosine sums with absolute errors strictly below one. For arbitrary integer counts one is the sharp error threshold. For nonnegative averages of $m$ cosine sums I characterize the smallest penalty required to withhold positive points from composites through a given factor count whenever the geometric bound is attained. With a variable screen, the number of readings can grow arbitrarily slowly for error $o(M)$. For a cutoff near the fourth root I give a point to neighbors with one or four prime factors. The sufficient hit rate tends to zero as the cutoff approaches the fourth root under a growth condition. At the fifth root, retaining the sizes of the prime factors lowers my sufficient rate from about $6.85\%$ to $3.72\%$. I have no proof that these rates are attained on arbitrarily late intervals. I also show that any 291 distinct integers contain an admissible set of 50. Using two translated copies of the same marks, I prove in Lean that at least 3,509 distinct prime gap sizes up to one million occur immediately after arbitrarily long gaps. A weighted estimate of Song and Yue for 34 shifts gives 5,596 sizes. Under explicit data and analytic hypotheses I obtain $B<2.07599605158322$ for Brun's constant.
\end{abstract}

\noindent\textbf{Keywords.} Twin primes, sieve methods, admissible tuples, pseudoprimes, Brun's constant.

\noindent\textbf{2020 Mathematics Subject Classification.} 11N36, 11N05, 11A51.

\section{What do we get if we use all the estimates at once?}\label{sec:intro}

Suppose I send you a list of primes $p$ such that $p+2$ has at most two prime factors.
You would like to know how many twin primes I sent you.
I tell you that I have many more entries than I had yesterday.
I also tell you how many of the products have nearly equal factors.
For all you know, every remaining neighbor is a product of two very unequal primes.

The question I had was whether we already knew enough \emph{in combination} to rule this out. I wrote a calculator in which I can fix one estimate, change another and see what else changes. The first thing I wanted back from a failed calculation was an example of how all the estimates could be true simultaneously with zero twins.

The example is surprisingly easy to give for one whole family of estimates. Count each prime neighbor as a product of two very unequal primes surviving every cutoff. The totals stay the same. The counts of products of three primes stay the same. So do the counts of products with nearly equal factors. This substitution works in a table of counts. Of course it does not turn a prime into a composite. The distinction is the point of the experiment.

\noindent\textbf{Software.} \href{\repo}{Source and proofs} \quad\textbullet\quad \href{\repo/blob/main/calculator/TwinPrimes.html}{Offline calculator} \quad\textbullet\quad \href{\repo/blob/main/paper/PROOFS.md}{Index of theorems}

Download \path{TwinPrimes.html} and open it in a browser. The file works offline. The \href{\repo/blob/main/paper/CLAIMS.md}{comparison table} lists the inputs that each conclusion still needs.

In Section~\ref{sec:calculation} I solve the resulting minimization problem exactly, allowing estimates that do distinguish the two kinds of entries.
Section~\ref{sec:signed} puts actual sieve constants into the calculation. Section~\ref{sec:parity} explains why improving just the main term eventually stops working. In Section~\ref{sec:moments} I change the observations. I give each neighbor a weight determined by its number of prime factors. This keeps track of all the neighbors the sieves discarded. In Section~\ref{sec:divisors} I retain the divisors and show why searching over cutoffs alone cannot produce the missing estimate. Sections~\ref{sec:rough}--\ref{sec:signedrows} use a growing list of small primes to limit the number of possible factor counts. I then ask how accurately we have to measure the sums to tell zero pairs from one. In Sections~\ref{sec:stride}--\ref{sec:turnprice} I trade accuracy for fewer observations and bound the cost of counting a composite as a prime. Section~\ref{sec:slide} asks how few hits would suffice if the test admitted one class of composites.
Sections~\ref{sec:marks}--\ref{sec:gap} deal with a related question. How many candidate positions do we need to guarantee 34 positions that pass every local test? Sections~\ref{sec:screen}--\ref{sec:brun} give two checks on how the calculator combines estimates. Tables~\ref{tab:external} and~\ref{tab:internal} distinguish comparisons to other work from comparisons between versions of a calculation.

\section{How many twins do the reported counts force?}\label{sec:calculation}

Fix an integer $X\ge5$, set $Y=2X+2$, and consider primes $X<p\le2X$. A neighbor means $p+2$. For a finite nonempty increasing list of numbers $a_i\in[1/4,1/3]$ keep a row if the least prime factor of its neighbor exceeds $Y^{a_i}$. Four prime factors, counted with multiplicity, would give a product greater than $Y$. The following four cases therefore exhaust the survivors.
\begin{description}
\item[$T$] The neighbor is prime.
\item[$N$] The neighbor is a product $qr$ of primes, $q\le r$, with $q^{101}\ge r^{99}$.
\item[$F_i$] The neighbor is a product $qr$ of primes, $q\le r$, with $q^{101}< r^{99}$.
\item[$D_i$] The neighbor has three prime factors.
\end{description}
Every twin survives. So does every product in $N$, since $q^{200}\ge(qr)^{99}$ and $(qr)^{97}>2^{200}$ if $qr\ge8$. Thus $q^3>2qr>Y$. The particular cutoff $99/200$ matches the estimate used below. Put
\[
 P_i=T+N+F_i,\qquad U_i=P_i+D_i .
\]
Both $P_i$ and $D_i$ are nonincreasing. We can divide all counts by the same positive number, which is useful when comparing different intervals.

\subsection{The inputs}

Let $t$ stand for a proposed value of $T$. Treat all the counts as nonnegative real numbers. This relaxation forgets integrality and everything about the actual primes except the ordering just given and the inequalities below.
\begin{align}
 N&\le n,& U_i&\ge h_i,& D_i&\le d_i,& F_i&\le f_iP_i, \label{eq:basic}\\
 P_i-D_i-2t&\le s_i U_i,&&&
 3P_i-D_i-12t&\le w_i. \label{eq:score}
\end{align}
Here $h_i,d_i,n\ge0$, $0\le f_i\le1$, $-1\le s_i\le1$. The last inequality is optional at each index. The first score in \eqref{eq:score} adds $+1$ for two factors and $-1$ for one or three. The second gives $-9,3,-1$, respectively, to neighbors with one, two and three factors. A proposed bound on a score must be supplied independently. An algorithm that reads the factorization of every neighbor in order to obtain the score has already done the count.

\begin{theorem}[Exact minimum]\label{thm:minimum}
Calculate, in order,
\begin{align*}
 \dbar_i&=\min_{j\le i}d_j,&
 L_i&=\max\bigl(0,\max_{j\ge i}(h_j-\dbar_j)\bigr),\\
 G&=\max_j(1-f_j)L_j,&
 \pbar_i&=\max(L_i,G).
\end{align*}
The least possible $t$ is the maximum of zero, $G-n$, and the following quantities over all indices $i$.
\begin{equation}\label{eq:minimal}
 \frac{(1-s_i)\pbar_i-(1+s_i)\dbar_i}{2},
 \qquad \frac{3\pbar_i-\dbar_i-w_i}{12},
 \qquad \frac{-\dbar_i-w_i}{9}.
\end{equation}
Omit the last two terms where $w_i$ is absent. Every larger $t$ is feasible as well.
\end{theorem}

\begin{proof}
Ordering gives $D_i\le\dbar_i$ and $P_i\ge L_i$. Since $t+N$ is common to every row, $P_i\ge t+N\ge G$ for every $i$. Substitution in \eqref{eq:score} gives the first two terms. Using $P_i\ge t$ instead gives the third. We also have $t\ge G-n$.

Conversely, for any $t$ at least this maximum, set
\begin{equation}\label{eq:certificate}
 D_i=\dbar_i,\qquad P_i=\max(t,\pbar_i),\qquad N=\max(0,G-t),\qquad F_i=P_i-t-N .
\end{equation}
The inequality $t\ge G-n$ gives $N\le n$. Then $t+N=\max(t,G)\le P_i$, and $(1-f_i)P_i\le\max(t,G)$ by the definition of $G$. The supply and ordering constraints hold. If $P_i=\pbar_i$, the first two bounds in \eqref{eq:minimal} give the scores. If $P_i=t$, the first score holds since $s_i\ge-1$ and the last bound gives the second score. This also constructs a witness to every feasible answer. \proofref{chain}
\end{proof}

Two passes through the ordered cutoffs, followed by a maximum, suffice. The linear running time counts field operations and comparisons. The result applies even when the estimates at the different cutoffs were obtained by completely different methods. They must refer to the same interval, populations and normalization.

\subsection{A check on the primes from 4097 through 8192}\label{sec:measured}

I used $X=4096$, $a_1=1/4$ and $a_2=3/11$. I gave the calculator only two summaries.
\begin{align*}
 \text{First sieve}\quad&15F_1\le7P_1,\quad N\le2.\\
 \text{Second sieve}\quad&U_2\ge128,\quad D_2\le4.
\end{align*}
The first allows the empty table. The second allows $128$ far products. Together they give
\[
 P_1\ge P_2\ge124,\qquad
 T\ge \frac{8}{15}\,124-2=\frac{962}{15}.
\]
Thus there are at least 65 twin pairs. Even if we insist on integer counts we cannot recover another pair from these summaries. Set $T=65$, $N=2$, $F_1=F_2=57$ and $D_1=D_2=4$.

Here is how to repeat the experiment. For every prime $p$ in the interval find $q$, the least prime factor of $m=p+2$. Keep $q^4>8194$ in the first sieve and $q^{11}>8194^3$ in the second. A retained neighbor has two factors precisely when $m/q$ is prime. Test $q^{200}\ge m^{99}$ on these products. The first sieve gives $N=2$, $F_1=63$, $P_1=135$. The second gives $U_2=128$ and $D_2=4$. Counting primes $m$ separately gives $T=70$.

Computing the summaries already uses enough arithmetic to count the pairs. The experiment measures how much information survives when we throw the underlying list away. It offers no shortcut for generating twin primes. The Lean proof of the lower bound takes only the two displayed summaries as input. A separate calculation verifies them and another counts the pairs directly. \proofref{measured}

\begin{corollary}[An entire search can be skipped]\label{cor:zero}
If only the $h_i,d_i,n$ bounds are available, the exact minimum is zero, for any finite number of cutoffs.
\end{corollary}
\begin{proof}
Take $s_i=f_i=1$ and omit $w_i$ in Theorem~\ref{thm:minimum}. Equivalently, replace each $F_i$ by $F_i+T$ and $T$ by zero. This second argument also preserves exact integer totals if a feasible integer table is given. \proofref{zero}
\end{proof}

The observation extends to a family of rearranged bounds often returned by a search. For any collection of fixed $b_j,e_j,r_j$, inequalities of the form
\[
 (1-r_j)b_j-e_j-(F-r_jP)\le T
\]
are unchanged under $(T,F)\mapsto(0,F+T)$ with $P$ fixed. The conclusion concerns the inequalities retained in the calculation. An independent estimate of $F-r_jP$ could change the conclusion. This example explains why counting the number of settings tested can be a poor measure of progress.

\section{What can we put in the calculator for arbitrarily large intervals?}\label{sec:signed}

Write $\Pi_X=\pi(2X)-\pi(X)$ and
\[
 C_2=\prod_{\substack{\ell>2\\\ell\ {\rm prime}}}
       \left(1-\frac{1}{(\ell-1)^2}\right),\qquad
 M(X)=2C_2\frac{X}{\log^2 X}.
\]
This is the scale suggested by Hardy and Littlewood \cite{src19}. Using it as a unit does not assume their prediction. In this section $T,N,F,D,P,U$ are counts, before division by $M=M(X)$, at the single cutoff $a=3/11$.

Let $z=Y^a$. For $6/11<\alpha\le5/8$ form a list $\mathcal D_\alpha$ of odd squarefree numbers. Include 1. For $d=q_1\cdots q_j$, $z\ge q_1>\cdots>q_j$ odd primes, include $d$ if
\begin{equation}\label{eq:stop}
 q_1\cdots q_{2i-1}q_{2i}^3\le X^\alpha\qquad(2i\le j).
\end{equation}
Write $\mu$ for the M\"obius function and $\varphi$ for Euler's totient. The signed error we keep is
\begin{equation}\label{eq:error}
 E_{\alpha,B}(X)=
 \sum_{\substack{d\in\mathcal D_\alpha\\ d>\sqrt{4X}/\log^B(4X)}}\mu(d)
 \left(\#\{X<p\le2X:p\ {\rm prime},\ d\mid p+2\}
                  -\frac{\Pi_X}{\varphi(d)}\right).
\end{equation}
A positive error helps. Replacing the error by zero would assume part of what we want to prove.

\begin{theorem}[Three simultaneous estimates]\label{thm:sim}
There exists $B\ge0$ such that, for every fixed $\alpha$ in the stated range and every
\[
 c<C(\alpha)=\frac2\alpha\log\left(\frac{\alpha}{a}-1\right),
\]
all sufficiently large integers $X$ satisfy
\begin{equation}\label{eq:three}
 U\ge cM+E_{\alpha,B}(X),\qquad
 D\le 0.304805786602M,\qquad N\le 0.08000266684M .
\end{equation}
The starting point may depend on $\alpha$ and $c$.
\end{theorem}

\begin{proof}
The bounds for products use an upper sieve. The bound for $U$ uses a lower sieve. I give the steps here and link the formal estimates including the endpoint errors.

For odd $m$ the sum of $\mu(d)$ over $d\in\mathcal D_\alpha$ dividing $m$ is at most $\ind_{\lpf(m)>z}$, where $\lpf$ is the least prime factor and $\lpf(1)=\infty$. If $m$ has a small prime factor, toggle the least one in every contributing subset of even cardinality. Its partner of odd cardinality satisfies all the even-prefix conditions in \eqref{eq:stop}. This pairs off every positive contribution. If no such factor exists the empty subset contributes one.

Sum at $m=p+2$. The main term is $\Pi_X\sum_{d\in\mathcal D_\alpha}\mu(d)/\varphi(d)$. The ordinary lower linear sieve of Jurkat and Richert \cite{src20}, in the implementation of \cite{src21}, gives a lower bound
\[
 \Pi_X\prod_{2<q\le z}\left(1-\frac1{q-1}\right)
 \left(\frac{2e^\gamma}{s}\log(s-1)+o(1)\right),
 \qquad s=\frac{\log(\lfloor X^\alpha\rfloor+1)}{\log(z+1)},
\]
with prime $q$ and Euler's constant $\gamma$. The strict cutoff $z+1$ is an upper bound on the already selected primes $2<q\le z$. The integer prefix tests use a strict bound $\lfloor X^\alpha\rfloor+1$. Mertens' product theorem gives the dimension-one condition, and $s$ tends to $\alpha/a\in(2,4)$. The product is asymptotic to $2C_2e^{-\gamma}/\log z$. The prime number theorem now gives the coefficient $C(\alpha)$. The Bombieri--Vinogradov theorem \cite{src21,src22} bounds the sum of the absolute errors for odd moduli up to $\sqrt{4X}/\log^B(4X)$ by $o(M)$ for a suitable fixed $B$. The rest is exactly \eqref{eq:error}. This proves the first inequality.

For a close product $qr$ with $q\le r$ one has $X^{99/200}<q\le Y^{1/2}$. For three primes $q\le r\le s'$ one has $Y^{3/11}<q\le Y^{1/3}$ and $q\le r\le(Y/q)^{1/2}$. Group $qr$ as the outer variable in the latter case. For fixed outer product $b$ the last prime lies in $((X+2)/b,Y/b]$ and the sifted expression is $b$ times this prime minus two. Let $A$ be the first power of two above $X$. Take a small $\eta>0$, put $\delta=\eta/(4(8+\eta))$, and choose $R=\lfloor A^{1/4-\delta/2}\rfloor$. The Selberg square on odd squarefree divisors $d\le R$ has $\lambda_1=1$, $|\lambda_d|\le1$, and equals one when the sifted expression is a prime greater than $X$.

Let $W$ count all pairs $(b,\ell)$ in those ranges before sifting. Here $b$ has just the restrictions on its factors given above. For the last prime $\ell$ use the entire displayed interval, dropping ordering and closeness restrictions on $\ell$. For $m=[d,e]$, the least common multiple, the count with $b\ell\equiv2\pmod m$ is $W/\varphi(m)+\Delta_m$. Every prime in $b$ exceeds $R$. Here $\Delta_m$ already sums over $b$. The balanced distribution estimate of \cite{src21} at both endpoints on scale $4X$ gives
\[
 \sum_{\substack{m\le R^2,\ m\ {\rm odd\ squarefree}\\
                    \text{all prime factors of }m\le R}}
 3^{\omega(m)}|\Delta_m|\ll X/\log^3 X=o(M).
\]
Indeed $(4X)^{1/4}\le b\le(4X)^{3/4}$ eventually and $R^2\ll X^{1/2-\delta}$. Ordered factorization of $b=qr$ is unique with $q\le r$. There are at most $3^{\omega(m)}$ pairs $(d,e)$ per least common multiple, where $\omega$ counts distinct prime factors. By the Selberg denominator estimate in \cite{src21}, the main term is at most
\[
 W\sum_{d,e}\frac{\lambda_d\lambda_e}{\varphi([d,e])}
 \le W(8+\eta)C_2/\log X .
\]
The prime number theorem gives at most $(1+o(1))X/(b\log(X/b))$ choices of $\ell$ uniformly over this range of $b$.

The resulting logarithmic volume bounds are
\begin{align}
 \limsup\frac{N}{M}
 &\le 4\int_{99/200}^{1/2}\frac{dt}{t(1-t)}
    =4\log(101/99),\label{eq:near}\\
 \limsup\frac{D}{M}
 &\le4\int_a^{1/3}\frac{dt}{t}
         \int_t^{(1-t)/2}\frac{du}{u(1-t-u)}
   =4\int_a^{1/3}\frac{\log((1-2t)/t)}{t(1-t)}\,dt .\label{eq:triple}
\end{align}
The logarithmic coordinates of $q,r$ are $t,u$. Summing reciprocals of the outer primes gives $dt/t$ and $du/u$. The last prime contributes the remaining logarithmic denominator. The factor 4 is the limiting ratio of $\log X$ to the logarithm of the sieve radius. In the formal proof one first enlarges the ranges by a fixed positive amount, covers moving endpoints by finitely many fixed intervals, and then lets the enlargement decrease to zero. The upper sums include repeated factors.

In \eqref{eq:triple} substitute $v=(1-3t)/(1-t)$. The integral becomes
\[
 4\int_0^{1/4}\frac{\log((1+v)/(1-v))}{1-v}\,dv.
\]
For the quotient in the integrand the degree $j$ coefficient is $c_j=\sum_{k=1}^j(1-(-1)^k)/k$. After degree 20 the remainder is at most $12v^{21}$, since $c_{20}<5$, the discarded logarithm terms total at most $4v^{21}$, and $1-v\ge3/4$. The integral including the factor 4 lies strictly between $.3048057866006$ and $.3048057866013$. Rounding the upper limits strictly outwards gives \eqref{eq:three}. \proofref{level}
\end{proof}

\subsection{The missing observations}

Suppose for the moment that at most four fifths of the survivors after the triples are removed are far products. Equivalently, $5F\le4P$. Then $5(T+N)\ge P=U-D$, so
\begin{equation}\label{eq:five}
 5T\ \ge\ (c-0.704819120802)M+E_{\alpha,B}(X).
\end{equation}
The number subtracted is $.304805786602+5(.08000266684)$. For the $B$ of Theorem~\ref{thm:sim}, it would suffice to have both $5F\le4P$ and a strictly positive right side of \eqref{eq:five} on the same arbitrarily late intervals, with fixed $\alpha,c$. A twin whose smaller prime exceeds any prescribed bound would then exist. Neither of these two conditions is established here. \proofref{window}

To see what changes when the level increases, keep the two costs fixed. The following entries use strict lower approximations $c$ to $C(\alpha)$.
\begin{equation}\label{eq:levels}
\begin{array}{rcr}
\alpha & c & c-0.704819120802\\
\hline
0.611       &0.705008709317&0.000189588515\\
0.613636363 &0.727282680435&0.022463559633\\
0.625       &0.818986797239&0.114167676437
\end{array}
\end{equation}
For the middle choice every modulus in the remaining error eventually has at least four prime factors. Indeed for a modulus with two or three factors, $d^3\le q_1 X^{2\alpha}\le Y^a X^{2\alpha}$ by \eqref{eq:stop}. The resulting exponent $(a+2\alpha)/3$ is below $1/2$ precisely when $\alpha<27/44$. A single prime is already at most $z$. At the last choice we get more room for a negative error, but the moduli making up the error also change. We cannot optimize the two columns independently. \proofref{prices}

\section{What changing the weights can accomplish}\label{sec:parity}

One can bypass the four-fifths hypothesis by asking directly about $F+D+N-E_{\alpha,B}$. Could a different weighting of $D$ and $N$ get more out of exactly the same observations? Write $d_0=.304805786602$, $n_0=.08000266684$, $E=E_{\alpha,B}(X)$ and $x_+=\max(x,0)$.

\begin{proposition}\label{thm:weight}
Under \eqref{eq:three}, for real $w,v$ define
\[
 G(w,v)=\bigl[c-(1-w)_+d_0-(1-v)_+n_0\bigr]M
                -(F+wD+vN-E).
\]
Then $G(w,v)\le G(1,1)\le T$. Consequently some choice gives a positive answer if and only if
\begin{equation}\label{eq:joint}
 F+D+N-E<cM.
\end{equation}
\end{proposition}
\begin{proof}
Since $0\le D\le d_0M$, one has $D\le wD+(1-w)_+d_0M$. Apply the same inequality to $N$ and use $U=T+N+F+D$. Equality in the first comparison is available at $w=v=1$. \proofref{scores}
\end{proof}

The qualifier \emph{same observations} matters. If a different linear combination is easier to estimate, its proved bound may be much better. This is one reason to search the literature for estimates of sums, including their signs.

The other way to avoid \eqref{eq:error} is to lower the stopping level. Allow the right side of \eqref{eq:stop} to depend on the prefix, with the additional ceiling $Y^{5/8}$. If every stopping level is at most $X^\theta$ for a fixed $\theta<1/2$, the resulting signed lower sieve eventually gives at most $0.17653M$. This bounds what that sieve can certify, even including its progression errors. It gives no upper bound on the number $U$ of survivors. 

Here is the calculation. Write $g(q)=1/(q-1)$ and $V(y)=\prod_{2<q\le y}(1-g(q))$ over primes. Select each odd prime through $z$ independently with probability $g(q)$. Averaging the signed subset sum over the selections gives the main density $\sum\mu(d)/\varphi(d)$. The part supported through $X^{1/8}$ contributes at most $V(X^{1/8})$ by the toggle argument. For each largest prime $X^{1/8}<q\le X^a$ put $y=(\sqrt X/q)^{1/3}<q$. The first prefix test forces all the smaller factors to be at most $y$. With $q$ fixed the same toggle pairs off every positive term if a smaller prime through $y$ is selected. Otherwise the singleton contributes $-1$. The group therefore contributes at most $-g(q)V(y)$. Larger $q$ contribute at most zero. All moduli are at most $X^{\max(\theta,1/3)}$ eventually by the last even test or the singleton bound. Bombieri--Vinogradov thus leaves $o(M)$ in total. By Mertens' theorem and the prime number theorem the normalized upper limit is at most
\[
 e^{-\gamma}\left(8-\int_{1/8}^{3/11}\frac{3\,dt}{t(1/2-t)}\right)
 =e^{-\gamma}(8-6\log(18/5))<.17653 .
\] \proofref{barrier}

This last obstruction is deliberately specific. Selberg's parity example \cite{src23,src24,src25} explains more generally why local divisor statistics can fail to distinguish integers with even and odd numbers of prime factors. Corollary~\ref{cor:zero} is a separate, exact assertion about the information retained by our calculator.

\subsection{How many weighted sums does it take to detect one pair?}\label{sec:moments}

Suppose I count the prime factors of $p+2$ for every prime $X<p\le2X$. I send you only a few weighted sums. Can you tell me how many times I found a prime? At $X=10^{12}$, seven sums on the grid below suffice with absolute errors of at most $0.05$ apiece. I first give a simple rule using ten and then show how I got to seven. There is a catch if I keep sending you the same number of sums as $X$ increases. I will quantify it below.

Take an integer $X\ge16$. Write $\Omega$ for the number of prime factors counted with repeats. In this subsection $N_k$ counts the starts $p$ with $\Omega(p+2)=k$, regardless of the least prime factor. Thus $T=N_1$ and $\sum_k N_k=\Pi_X$. For example, $43+2=3^2\cdot5$ contributes $t^2$ to the polynomial
\begin{equation}\label{eq:moment-poly}
 F_X(t)=\sum_{\substack{X<p\le2X\\p\ \mathrm{prime}}} t^{\Omega(p+2)-1}
       =T+N_2t+N_3t^2+\cdots.
\end{equation}
The first thing I tried was $2F_X(t/2)-F_X(t)$. This leaves the constant term alone and cancels the $N_2$ term. The same operation with $2$ replaced by $4$ in the multiplier cancels the quadratic term if I divide the result by $3$. This is Richardson extrapolation to zero on a geometric grid \cite{src50}. Put
\begin{equation}\label{eq:moment-rec}
 H_0(t)=F_X(t),\qquad
 H_j(t)=\frac{2^j H_{j-1}(t/2)-H_{j-1}(t)}{2^j-1}
 \quad (j\ge1).
\end{equation}
For the rest of the calculation use
\[
 L=\log\log X,\qquad r=\frac1{2L},\qquad
 h=m+1,\qquad A_m=\frac{h(h+1)}2.
\]

Here is what I can get out of just two sums. Write $x=F_X(r)$, $y=F_X(r/2)$ and use the Hardy--Littlewood prediction $M=M(X)$ as a unit. For all sufficiently large $X$, Theorem~\ref{thm:paired-score} gives
\begin{equation}\label{eq:both-rule}
 \boxed{\displaystyle T>2y-x+\frac{0.019684675944\,M+\max\{0,\,0.04290625\,M-(x-y)/2\}}{L}.}
\end{equation}
If the drop $x-y$ is less than $8.58125\%$ of $M$, I get an extra contribution from the last term in \eqref{eq:both-rule}. If I keep only the difference, \eqref{eq:composite-only} gives $T>0.691103428057\,M-4L(x-y)$. I do not know how to prove either right side nonnegative for arbitrarily large $X$. That would suffice for infinitely many twins. What if I can ask for more sums?

\begin{theorem}[One pair suffices]\label{thm:recover}
Choose the least positive odd $m$ with $2^{A_m}\ge X$. Then $H_m(r)>0$ if and only if $T>0$. Moreover, suppose that each of the $m+1$ inputs
\[
 F_X(r),\ F_X(r/2),\ \ldots,\ F_X(r/2^m)
\]
is given with absolute error at most $1/20$. Apply \eqref{eq:moment-rec} to these numbers using exact arithmetic. The nearest integer to the result is $T$.
\end{theorem}

\begin{proof}
A pair contributes one throughout. A monomial $t^j$ with $j\ge1$ acquires the multiplier
\[
 (-1)^m\frac{R_m(j)}{D_m},\qquad
 R_m(j)=\prod_{i=1}^m(1-2^{i-j}),\qquad
 D_m=\prod_{i=1}^m(2^i-1).
\]
For $1\le j\le m$ the multiplier is zero. For $j>m$ all factors in $R_m(j)$ are positive. If $0<t\le1/2$, the ratio of consecutive surviving weights in absolute value is
\[
 t\,\frac{R_m(j+1)}{R_m(j)}
   =t\,\frac{1-2^{-j}}{1-2^{m-j}}\le 2t\le1.
\]
The first surviving power gives the largest deduction since
$R_m(h)=2^{-m(m+1)/2}D_m$. Write $b_m(t)=t^h2^{-m(m+1)/2}$. For odd $m$,
\begin{equation}\label{eq:moment-loss}
 0\le T-H_m(t)\le b_m(t)(\Pi_X-T).
\end{equation}
As $X\ge16$, $0<r\le1/2$. We have $\Pi_X\le\lfloor X/2\rfloor$ by counting odd integers. With the stated choice of $m$, $b_m(r)\le 2^{-A_m}\le1/X$. A positive count therefore gives a strictly positive score. A zero count gives a nonpositive score. \proofref{moment-rule}

If every input error is at most $\delta$, the propagated error is at most $\kappa_m\delta$ where
\[
 \kappa_m=\prod_{i=1}^m\frac{2^i+1}{2^i-1}\le8.26.
\]
The product follows by the triangle inequality at each step. To check the bound, put $a_i=(2^i+1)/(2^i-1)$. Since $a_{i+1}^2\le a_i$, $a_i\kappa_i$ decreases for $i\ge1$. Check $\kappa_1,\kappa_2,\kappa_3$ and $a_4\kappa_4$ directly.

For $16\le X<256$, $m=3$. The deduction is at most $X/2048$ and $\kappa_3=45/7$. For $X\ge256$, $r\le3/10$ and the deduction is at most $(2r)^h/2\le(3/5)^4/2$. In both cases adding $\kappa_m/20$ gives less than $1/2$.

The calculator also uses the intermediate estimates. For $j$ steps starting at $t=r/2^i$, let $y$ denote the computed result, $u=\kappa_j\delta$ and $b=b_j(t)$. Use any known ceiling $P\ge\Pi_X$. The sign of $(-1)^j$ gives
\[
\begin{aligned}
 y-u &\le T\le (y+u+bP)/(1+b) &&(j\text{ odd}),\\
 (y-u-bP)/(1-b)&\le T\le y+u &&(j\text{ even}).
\end{aligned}
\]
These hold for any $i,j\ge0$ with $i+j\le m$. They remain valid if $t$ in $b$ is replaced by an upper bound at most $1/2$. Intersect the intervals and take integer endpoints inwards. An empty intersection rules out the given inputs at the stated precision. A nonempty one does not certify the inputs. \proofref{moment-precision}
\end{proof}

Taking the least odd $m$ in the theorem minimizes the order subject to that sufficient inequality. It does not minimize the number of measurements over all possible rules. For example, if I can ask for an arbitrarily small argument, the single value $F_X(1/X^2)$ differs from $T$ by at most $\Pi_X/X^2$. The question here is what happens on the prescribed grid.

\subsection{Can I get by with fewer sums?}\label{sec:seven}

I used ten sums in Theorem~\ref{thm:recover} at $X=10^{12}$. I can get the answer with seven. To see what happens with six, it helps to say precisely what information I give you.

Fix a population ceiling $P\ge1$, a rate $0<r\le1/2$ and an error allowance $\delta\ge0$. A table consists of finitely many nonnegative integer counts $N_1,N_2,\ldots$ totalling at most $P$. A reading at $t$ is a real number within $\delta$ of $\sum_j N_{j+1}t^j$. Take the first $n$ readings at $r,r/2,\ldots,r/2^{n-1}$. The question is whether \emph{every} two tables consistent with the same readings have the same $N_1$. I have deliberately left out the additional requirement that the tables come from primes.

\begin{theorem}\label{thm:seven}
Take $X=10^{12}$, $r=1/(2\log\log X)$, $P=51{,}282{,}051{,}282$ and $\delta=1/20$. Seven readings determine $N_1$. Six do not even determine whether $N_1$ is positive. The upper bound applies to the actual primes in $(X,2X]$.
\end{theorem}
\begin{proof}
For any integer $k\ge1$ with $2^k\le X$, each starting prime divides $\binom{2X}{X}$. Their product is at least $2^{k\Pi_X}$ and at most $4^X$. Thus $k\Pi_X\le2X$. Take $k=39$ and round the resulting ceiling down. Also $2^{39}\le X\le2^{40}$ gives $3<\log\log X<4$, so $1/8\le r\le1/6$.

Let $y_m$ be the output of \eqref{eq:moment-rec} on the first $m+1$ readings. With $r\le R\le1/2$ put
\begin{equation}\label{eq:centre}
 Z_m=y_m-(-1)^m b_m(R)P/2,\qquad
 B_m=\kappa_m\delta+b_m(R)P/2.
\end{equation}
The exact error has a known sign. It lies between zero and $(-1)^m b_m(R)P$, in either order, by the monomial calculation. Moving to the midpoint of this interval halves the worst possible contribution of the composites. Hence $|Z_m-N_1|\le B_m$. This works at even steps as well. \proofref{moment-centre}

With $m=6$ and $R=1/6$, I get
\[
 B_6=\frac{1}{20}\prod_{i=1}^6\frac{2^i+1}{2^i-1}
          +\frac{51{,}282{,}051{,}282}{2\cdot 6^7\,2^{21}}
 <0.444 .
\]
Round $Z_6$ to the nearest integer. This proves sufficiency. \proofref{moment-seven}

For necessity, start with $n$ readings. Make a polynomial with a zero at each of the $n$ arguments. Round its coefficients \emph{before} multiplying by $1-t$. Specifically, write
\[
 \prod_{i=0}^{n-1}(1+2^i z/r)=\sum_{j=0}^n c_jz^j,\qquad
 d_j=\lfloor c_j+1/2\rfloor,\qquad
 D(t)=(1-t)\sum_{j=0}^n d_j(-t)^j .
\]
The positive coefficients of $D$ give one table. The absolute values of the negative coefficients give the other. The first has one twin, the second none. Since $D(1)=0$, their populations agree. Each population is $\sum_j d_j$, since each $d_j$ contributes once to each table. At every argument $t=r/2^i$ with $i<n$, the unrounded polynomial vanishes. As $c_0=d_0=1$,
\[
 |D(t)|\le (1-t)\sum_{j=1}^n t^j/2\le t/2.
\]
Send the midpoint of the two values at each argument. The error for either table is at most $r/4\le1/24$. For $n=6$ the common population is at most
\[
 \prod_{i=0}^{5}(1+8\cdot2^i)+3=10{,}880{,}317{,}308<P .
\]
The same example rules out every shorter prefix. This construction allows any errors up to the stated tolerance. It does not prescribe a particular decimal rounding algorithm. \proofref{moment-hide}
\end{proof}

As a check one can enter $r=1/8$ in the calculator. In this case all the coefficients $c_j$ are integers. The two tables below give exactly the same first six sums, even with no error.
\[
\begin{array}{c|rrrr}
 \text{Factors}&1&3&5&7\\
 \text{First table}&1&83{,}832&176{,}369{,}664&10{,}703{,}863{,}808\\[2pt]
 \text{Factors}&2&4&6&8\\
 \text{Second table}&505&5{,}797{,}248&2{,}284{,}584{,}960&8{,}589{,}934{,}592
\end{array}
\]
Every unlisted entry is zero. Both tables total $10{,}880{,}317{,}305$.

\begin{proposition}\label{thm:near-minimal}
Fix $0<r\le1/5$ and $\delta=1/20$. Use $R=r$ in \eqref{eq:centre}. If $m$ is the first index with $B_m<1/2$, then $m+1$ readings suffice and fewer than $m$ cannot guarantee even the presence or absence of a twin in the table.
\end{proposition}
\begin{proof}
The index exists because $\kappa_m/20\le0.413$ and $b_m(r)\to0$. Put
\[
 V_n=\prod_{i<n}2^i/r,\qquad C_n=\prod_{i<n}(1+2^i/r)+n/2 .
\]
For $n<m$ I claim $P\ge C_n$. The construction above then works since $r/4\le\delta$. To check the claim, first observe that
\[
 (1+r/2^i)(1+2^{-i-1})\le1+2^{-i}.
\]
Multiplication gives $\prod_{i<n}(1+r/2^i)\le2$. Also $V_n\ge n+1$ by induction, so $C_n\le3V_n$. For $n\ge2$,
\[
 \kappa_n/20+b_n(r)C_n/2\le0.413+3r/2^{n+1}<1/2
\]
since $b_n(r)V_n=r/2^n$. For $n=0,1$ use $\kappa_0=1$, $\kappa_1=3$ in the same estimate. Thus a population ceiling of $C_n$ would have passed the test. Since $B_n\ge1/2$, our $P$ must be larger. \proofref{moment-plan}
\end{proof}
This one-reading guarantee uses the exact rate in the budget. The calculator often uses rational bounds on $r$ instead. It reports the lower and upper limits separately. A coincident pair of limits, as in Theorem~\ref{thm:seven}, certifies the minimum for the stated data.

\subsection{Letting the data choose what to cancel}\label{sec:adapt}

Suppose the charge comes mostly from neighbors with five prime factors. Why spend two steps canceling the ones with three and four? In the polynomial $1+32{,}768t^4$, the first four readings at $r=1/2$ are $2049,129,9,1.5$. The usual third step gives $-31$. The following rule recovers the one pair from those very same numbers.

Fix odd $m$ and take three consecutive values
\[
 x=H_m(t),\qquad y=H_m(t/2),\qquad z=H_m(t/4).
\]
For $j\ge h=m+1$ put $v_j=2^{-j}$ and $w_j=N_{j+1} R_m(j)t^j/D_m$. Then
\[
 (x,y,z)=T(1,1,1)-\sum_{j\ge h}w_j(1,v_j,v_j^2).
\]
In particular $y-x=\sum_j w_j(1-v_j)$ and $z-y=\sum_j w_jv_j(1-v_j)$. If $x=y$ all three scores equal $T$. Otherwise $(z-y)/(y-x)$ is a weighted average of the $v_j$. Choose $k\ge h$ so that
\begin{equation}\label{eq:select}
 b=2^{-(k+1)}\le\frac{z-y}{y-x}\le 2^{-k}=a,\qquad
 Q_k=\frac{z-(a+b)y+abx}{(1-a)(1-b)} .
\end{equation}

\begin{proposition}\label{thm:choice}
The largest lower bound from a linear combination of $x,y,z$ giving one point to every twin and at most zero to every possible composite is $Q_k$. In particular $H_{m+2}(t)\le Q_k\le T$.
\end{proposition}
\begin{proof}
The new factor in each deduction is
$(v_j-a)(v_j-b)/((1-a)(1-b))$. It is nonnegative since no node lies strictly between $a$ and $b$. It vanishes for neighbors with $k+1$ or $k+2$ factors. The ordinary choice is $k=h$. For optimality, set
\[
 \lambda=\frac{z-y-b(y-x)}{(a-b)(1-a)},\qquad
 \mu=\frac{a(y-x)-(z-y)}{(a-b)(1-b)}.
\]
Both are nonnegative by \eqref{eq:select}. Substitution gives
\[
 (x,y,z)=Q_k(1,1,1)-\lambda(1,a,a^2)-\mu(1,b,b^2).
\]
Any allowed linear combination has value one on the first vector and nonnegative values on the two vectors subtracted. Hence it gives at most $Q_k$. \proofref{moment-choice}
\end{proof}

In the example, $m=1$ gives $(-1791,-111,-6)$. The ratio is $105/1680=1/16$. Taking $k=4$ cancels the five- and six-factor neighbors, giving $Q_4=1$. With a common error bound $u$ on the three scores, substitute $x-u,y+u,z-u$ in the formula for $Q_k$. This gives a valid lower bound for every $k\ge h$, irrespective of how $k$ is chosen. If the adjusted ratio is undefined or nonpositive we can keep the direct bounds.

There is a second check on the count. Write $A=F_X(t)$, $B=F_X(t/2)$ for $0<t\le1/2$. Apply Cauchy--Schwarz to the $\Pi_X-T$ composite starts. Since $t^{2j}\le 2t(t/2)^j$ for $j\ge1$,
\[
 (A-T)^2\le2t(P-T)(B-T).
\]
If $A_-\le A$ and $B\le B_+$, it follows that $(A_--T)_+^2\le2t(P-T)(B_+-T)$. The calculator rejects counts that fail this check. \proofref{moment-consistency}

\subsection{Which deductions can I put back?}\label{sec:putback}

Suppose you send me just three numbers. In order of decreasing argument $1/2,1/4,1/8$ they are
\[
 68,\quad 243/8,\quad 971/64.
\]
You tell me there were at most 204 starts. The first two lower scores are $-29/4$ and $-1/32$. The upper score is $19/8$. If I allow all 204 starts to contribute to its error I get a lower bound below zero. But the same three numbers tell me that at least 112 starts have already dropped out of that error. This changes the lower bound to $20/21$. A count is an integer.

\begin{proposition}\label{prop:range-demo}
The possible constant terms of a polynomial with nonnegative integer coefficients, these three values and sum of coefficients at most 204 are precisely 1 and 2.
\end{proposition}
\begin{proof}
Write $x,y,z$ for the three readings. If $v=2^{-j}$ for $j\ge1$, then
$(1-2v)(1-8v)(1-10v)\ge0$. Check $j=1,2,3$ directly. For $j\ge4$ all factors are positive. At $j=0$ the value is $-63$. Sum with the polynomial coefficients as weights. This proves
\[
  \frac{20x-116y+160z-204}{63}\le T
  \le\frac{8z-6y+x}{3}.
\]
The right inequality is the even step. The endpoints are $20/21$ and $19/8$. Both remaining integers work. Try
\[
  1+112t+88t^3,\qquad 2+98t+56t^2+24t^3.
\]
The totals are 201 and 180. This is a test of the calculator with constructed inputs. \proofref{moment-chen-example}
\end{proof}

How did I get the 112 without seeing either polynomial? A first difference removes the constant. The next operation makes all the powers above the two I want contribute at most zero:
\[
  N_2+N_3\ \ge\
  \frac{8(y-z)-(x-y)}{3/4}=112.
\]
Use $204-112$ in place of 204 in the error for $H_2$. The lower bound in Proposition~\ref{prop:range-demo} is what you get on doing the algebra.

\paragraph{Recovering counts over a range.}
Use $j$ for a degree, so a start of degree $j$ has $j+1$ factors in its neighbor. Let $f(t)$ be the supplied value of $F_X(t)$, with absolute error at most $\delta$ on the first $m+1$ grid points. Assume $0<r\le R\le1/2$. Put
\[
 G_0=f,\quad G_{j+1}(t)=G_j(t)-2^jG_j(t/2),\quad
 e_j=\delta\prod_{v=0}^{j-1}(1+2^v),\quad p_j=\prod_{v=1}^j(1-2^{-v}).
\]
For $0\le j<b$ a lower bound $B(j,b)$ on $N_{j+1}+\cdots+N_b$ is the maximum of zero and
\begin{equation}\label{eq:inferred}
 \left\lceil
 \frac{2^b\big(G_j(t/2)-e_j\big)-\big(G_j(t)+e_j\big)}
      {(2^{b-j}-1)p_j(R/2^i)^j}
 \right\rceil,\qquad t=r/2^i,\quad 0\le i<m-j .
\end{equation}
Take zero when there is no such $i$. Indeed, with exact readings the coefficient of degree $d$ in $G_j(t)$ is $R_j(d+1)t^d$. It vanishes below $j$. From $j$ on it is nonnegative and nonincreasing by the ratio calculation in Theorem~\ref{thm:recover}. The new multiplier $2^{b-d}-1$ is nonpositive from $b$ on. The denominator therefore bounds each contribution inside the range. The numerator allows for the error at both ends. We can take the larger of this bound and any separately established lower bound for the same range. \proofref{moment-chen-input}

\begin{proposition}\label{prop:ranges}
Fix a first degree $l$ and a last endpoint $n>l$. Among all nonnegative integer tables satisfying the range bounds within $[l,n)$, one table simultaneously minimizes every prefix sum. Consequently it minimizes every cost with nonnegative nonincreasing weights.
\end{proposition}
\begin{proof}
Put $C_l=0$ and compute
\[
 C_b=\max_{l\le j<b}\{C_j+B(j,b)\},\qquad
 A_j=C_{j+1}-C_j.
\]
Every feasible prefix total to $b$ is at least $C_b$ by induction. Conversely $A_j\ge0$ and $\sum_{j=i}^{b-1}A_j=C_b-C_i\ge B(i,b)$. For weights $w_l\ge\cdots\ge w_{n-1}\ge w_n=0$, the cost is the sum of the prefix totals to $b$ times $w_{b-1}-w_b$. All coefficients are nonnegative. \proofref{moment-chen-optimizer}
\end{proof}

In a cell with $s$ steps starting at $t$, let $y$ be the computed score, $u=\kappa_s\delta$, $0\le a\le t\le v\le1/2$ and $b=b_s(v)$. Compute the minimum count $C$ on degrees $1,\dots,s$ and, separately, the minimum cost $W$ on degrees $s+1,\dots,n-1$ with weights $R_s(j)a^j/D_s$. Empty ranges cost zero. The first $C$ starts cannot contribute to the error. At least $W$ of the remaining error is unavoidable. This gives
\begin{align*}
 y-u+W&\le T\le\frac{y+u+b(P-C)}{1+b} &&(s\text{ odd}),\\
 \frac{y-u-b(P-C)}{1-b}&\le T\le y+u-W &&(s\text{ even}).
\end{align*}
The calculator uses $n=m+2$ and intersects all the resulting intervals. Higher degrees still enter the readings. Only their contribution to the minimum cost is dropped. We have minimized the cost given the range constraints. There can be more information in the readings. \proofref{moment-chen-interval}

\subsection{How much do two consecutive counts tell us?}\label{sec:chen}

Can we prove that the odd score left out some points, without knowing any of the sums? Yes. I use Chen's switching argument \cite{src52,src24} after setting aside a prescribed number of small prime factors. This lets me add back part of the deduction. The first bound concerns pairs of columns of the table. It does not say how the counts divide between the two columns.

\begin{theorem}\label{thm:adjacent}
For every fixed nonnegative integer $k$ and all sufficiently large $X$,
\begin{equation}\label{eq:moment-supply}
 N_{k+1}+N_{k+2}\ \ge\ 0.343248\,M(X)\frac{L^k}{k!}.
\end{equation}
For $k>0$ we can replace $0.343248$ by any fixed $c<0.34325$.
\end{theorem}

At $k=0$ this is a version of Chen's theorem. At $k=2$ it says that at least $0.171624\,ML^2$ of the partners have three or four factors. This second statement is useful for the original two readings because the two-factor term has already canceled.

\begin{proof}
Write $Y=2X+2$, $z=Y^{1/10}$ and $y=Y^{1/3}$. Let $Q$ run over the distinct products of $k$ primes in
\[
 \left[k+3,\ \left\lfloor X^{1/(100000(k+1))}\right\rfloor+1\right],
\]
allowing repetitions and taking $Q=1$ if $k=0$. Put
\[
 V(Q)=\prod_{\ell\mid Q,\ \ell\ {\rm prime}}\left(1-\frac1{\ell-1}\right),
 \qquad w_Q=\frac1{Q V(Q)},\qquad W=\sum_Q w_Q.
\]
Count $p$ in $S$ if $p+2=Qn$ and every prime factor of $n$ exceeds $z$. Once $X$ is large enough, $Q\le X^{0.00002}$ and $n>1$. All the small factors, including repeats, must occur in $Q$. Thus $p$ determines $Q$. Let $A$ count, with each start in $S$, every \emph{distinct} prime divisor $q$ of $n$ with $z<q\le y$.

For $n$ with at least three factors the smallest belongs to this range. If it is the only divisor counted by $A$, either $q^2\mid n$ or $n=quv$ for primes $y<u\le v$. Indeed three factors above $y$ would have product greater than $Y$. Let $B$ count all starts with a square of a prime in $(z,y]$ dividing $p+2$. Let $D$ count starts having a representation $p+2=(Qqu)v$ with primes $q,u,v$ satisfying $z<q\le y$ and $y<u\le\sqrt{Y/q}$. We can drop the restriction $u\le v$ in this upper count. We have
\begin{equation}\label{eq:chen-count}
  2S-A\le 2(N_{k+1}+N_{k+2}) + B + D .
\end{equation}

\emph{The sieve on $n$.}
For $\ell\mid Q$ the local density to remove is $1/\ell$, and otherwise it is $1/(\ell-1)$ for odd primes $\ell$. This accounts for $w_Q$ in both sieve terms. Use levels $\lfloor Y^{0.499975}\rfloor+1$ for $S$ and $\lfloor Y^{0.499975}/q\rfloor+1$ for $A$. In the latter case remove $q$ before sieving the remaining cofactor. The progression moduli, including the marked factors, are eventually at most $X^{0.499999}$. The total absolute remainder for the two sums together is at most $10^{-6}M$ for all sufficiently large $X$. Indeed, a given modulus is used at most $2(\log X/\log 2)^{k+1}$ times. The distribution estimate in \cite{src21,src22} absorbs this fixed power of the logarithm. \proofref{moment-chen-setup}

Here are details of the comparison of the two main terms. Use the Jurkat--Richert factors $f,F$ of \cite{src20,src21}. Here $F$ is the upper sieve function. Define
\[
 I(s)=\int_2^{s-1}\frac{\log(t-1)}{t}\,dt,\quad
 J=\int_3^4\frac{I(s)}s\,ds,\quad
 K=\int_3^4\frac{10I(s)}{s(5-s)}\,ds.
\]
On $3\le s\le4$, $sF(s)=2e^\gamma(1+I(s))$ and $0\le I(s)\le1/2$. Integrating the delay equation gives $5f(5)=2e^\gamma(\log4+J)$. On reducing the argument from 5 to 4.99975 the loss in $sf(s)$ is at most $0.00025e^\gamma$. Thus the lower main term for $S$, in units of $MW$, is eventually at least $4(\log4+J-0.000125)$.

For $t=\log q/\log Y$ the upper parameter is $s=4.99975-10t$. Since $sF(s)$ is nondecreasing and $s\ge1.66$, we have $F(s)+10^{-6}\le1.00016 F(s+0.00025)$. Allowing for the prime product and the replacement of $1/(q-1)$ by $1/q$, the factor becomes $1.00018$. The reciprocal prime sum has limiting integral
\[
 10e^{-\gamma}\int_{1/10}^{1/3}F(5-10t)\,\frac{dt}{t}
   =4(\log8+K/2).
\]
This gives an eventual upper coefficient $4.00072(\log8+K/2)+10^{-6}$ for $A$. \proofref{moment-chen-sieve}

\emph{Where the numerical saving comes from.}
I need $J-K/4$. Estimating the integrals separately loses the cancellation. I used the joint integral in \cite{src52,src21} and searched for polynomials whose errors have nonnegative coefficients in the basis $x^i(1-x)^{d-i}$. This gives a linear program. I used its solution to choose which coefficients to set to zero, then solved the remaining equations over the rationals. Here is one certificate. Put
\begin{align*}
 E(x)&=\tfrac{459989}{7325360}x^6(1-x)^4
       +\tfrac{14341}{915670}x^3(1-x)^7,\\
 R(x)&=\tfrac{38029654650317}{9167928311808000}x^8(1-x)^3
       +\tfrac{131935368293}{127332337664000}x^5(1-x)^6.
\end{align*}
Use the polynomials $P,Q_0$ determined by $P(0)=P'(0)=Q_0(0)=0$ and
\begin{align*}
 (1+x)\big((2+x)P'(x)\big)' &= 1+E(x),\\
 (3+x)(2-x)Q_0'(x)&=(x+1/2)P(x)+R(x).
\end{align*}
The divisions are exact. One can recover the coefficients by integrating from zero in the indicated order. On $0\le x\le1$ both errors are nonnegative. Integrate the first identity to get $(2+x)P'(x)\ge\log(1+x)$, then again to get $P(x)\ge I(3+x)$. The second now gives
\[
 \frac K4-J=\int_0^1\frac{(x+1/2)I(3+x)}{(3+x)(2-x)}\,dx
 \le Q_0(1)\le0.014888.
\]
Lean checks the polynomial identities and the integral comparison. Using $J\le1/6$ and subtracting the remainders gives \proofref{moment-sift-integral}
\[
  2S-A\ge (2.65072W-0.000002)M .
\]

\emph{Switching the remaining count.}
The square contribution is bounded by $(Y/z)\sum_{z<q\le y}1/q=o(M)$, the sum being over primes. In $D$ fix $b=Qqu$ and sieve $bv-2$ as $v$ runs over primes in $((X+2)/b,(2X+2)/b]$. Take each distinct $b$ only once before applying the mean value estimate of \cite{src40,src21}. The two smaller primes satisfy $1/3<\log(qu)/\log Y\le2/3$. The resulting $b$ therefore lies in the balanced range used in Section~\ref{sec:signed}. The level is $\lfloor (X^{0.249999})^2\rfloor+1$ and the prime cutoff is $X^{0.249999}$. Exclude primes dividing $b$ from the sieve. The primes in $Q$ contribute the factor $1/V(Q)$, while the corresponding loss for $q,u$ is at most $1.000001$ eventually.

The upper sieve density is at most $4.00004(2C_2)/(V(Q)\log X)$. The prime number theorem bounds the number of choices of $v$ by $1.00008X/(Qqu\log(X/(qu)))$ eventually, uniformly over the indicated products. The remaining logarithmic volume is
\[
 \int_{1/10}^{1/3}\frac{dt}{t}\int_{1/3}^{(1-t)/2}\frac{da}{a(1-t-a)}
 =\int_{1/10}^{1/3}\frac{\log(2-3t)}{t(1-t)}\,dt.
\]
For this integral use the polynomial $P_1$ given by
\[
 P_1(0)=10^{-7},\qquad
 (1+x)P_1'(x)=1+x^3\left(\frac{7-10x}{17}\right)^5.
\]
The numerator vanishes at $-1$. On $0\le x\le0.7$, $P_1(x)>\log(1+x)$ by integration. Write
$P_1(1-3t)=A_1(1-t)+B_1t+t(1-t)R_1'(t)$
by division, with $R_1(0)=0$. The volume is therefore less than
\[
 A_1\log(10/3)+B_1\log(27/20)+R_1(1/3)-R_1(1/10)<0.49101 .
\]
Here $A_1>0>B_1$. We used $\log(10/3)<1.203973$ and $\log(27/20)>0.30010459$, by summing twelve terms of the exponential series and six terms of the odd series for $\log((1+x)/(1-x))$ at $x=7/47$, respectively. \proofref{moment-sift-outer}

The strict upper bound allows fixed rectangles around the moving endpoints before taking the limit in the reciprocal prime sums. Since $4.00004\cdot1.00008\cdot0.49101<1.96422$, we obtain $D\le(1.96422W+10^{-6})M$ and $B\le10^{-6}M$ eventually. \proofref{moment-chen-switch}

Substitution in \eqref{eq:chen-count} leaves $(0.34325W-0.000002)M$ for the two columns. For $k=0$, $W=1$. Otherwise, each product has at most $k!$ orderings. As $w_Q\ge1/Q$, $k!W$ is at least the $k$th power of the sum of the reciprocals of the allowed primes. This sum is $L+O_k(1)$. The assertion follows. \proofref{moment-chen-columns}
\end{proof}

\subsection{Which products of two primes did I pay for twice?}\label{sec:smaller}

Consider the case $k=0$. Write $p+2=qs$ with $q\le s$ prime. If $q\le z$ the start never entered $S$. If $z<q\le y$ I already deducted a point for it in $A$. Why charge all these starts the same amount?

\begin{theorem}\label{thm:weighted-miss}
Set $c_0=0.343248$. Count products with $q>y$ in $B_*$, those with $z<q\le y$ in $U$ and the rest in $O$. For all sufficiently large $X$,
\begin{equation}\label{eq:charged}
 \boxed{T\ \ge\ c_0M-B_*-\tfrac12 U.}
\end{equation}
\end{theorem}

\begin{proof}
More generally, keep only the members of $S$ for which the remaining cofactor $n$ is prime or a product of two primes. Count each with weight one, reduced to one half if a prime in $(z,y]$ divides $n$. Denote this sum by $S_k^*$. A start of reduced weight contributes at most one to $2S-A$. The same case split for $n$ with three or more factors that gave \eqref{eq:chen-count} gives
\[
 2S-A\le 2S_k^*+B+D .
\]
Hence $S_k^*\ge(0.34325W-0.000002)M$. For $k=0$, $S_0^*=T+B_*+U/2$ since $p+2$ prime implies $p+2>y$ for large $X$. \proofref{moment-sift-count}
\end{proof}

For the same sieve estimate this gets back $G=O+U/2$ of the points lost in subtracting $N_2$. It requires knowing something about the factors themselves. I cannot read $G$ from a list of the $N_j$.

\paragraph{Three upper bounds.}
Suppose $B_*\le bM$, $U\le uM$ and $B_*+U\le nM$ on the same intervals. How much could I have to deduct? In units of $M$, the largest possible charge given these three bounds on nonnegative real counts is
\[
 C=\min\{n,\ b+u/2,\ (n+b)/2\}.
\]
The last entry follows by adding the bounds on $B_*+U$ and $B_*$, then dividing by two. To attain the minimum of the three upper bounds, first use $f=\min(b,n)$ in the full group, then $\min(u,n-f)$ in the half group. Thus $b=0.20$ and $n=0.44$ would give $T\ge0.023248M$, even if all I know about $U$ is that it counts part of the total. The two bounds are trial inputs. \proofref{moment-sift-caps}

\paragraph{Should I expect a positive result from \eqref{eq:charged}?}
Here is a check on the scale. Use the local density heuristic of Hardy and Littlewood \cite{src19} for the two forms $s,qs-2$. For a fixed odd prime $q$ the local factor relative to twins changes only at $q$, by $(q-1)/(q-2)$. If I extrapolate this heuristic to $q$ growing like $X^v$, the predicted contribution per $q$ is about $M/(q(1-v))$. Replacing the sum of $1/q$ by its logarithmic integral predicts
\[
 \frac{B_*+U/2}{M}\ \approx\
 \int_{1/3}^{1/2}\frac{dv}{v(1-v)}
 +\frac12\int_{1/10}^{1/3}\frac{dv}{v(1-v)}
 =\log2+\tfrac12\log(9/2)\simeq1.445.
\]
This would swamp $c_0$. I have no uniform estimate justifying the extrapolation. It explains why I also look for information on which of the two counts a sieve is detecting.

\subsection{What does it cost to stop after a fixed number of steps?}\label{sec:moment-tail}

It is tempting to do three steps, say, and leave it at that. At three steps the total deduction eventually amounts to at most $0.00020549$ times the Hardy--Littlewood prediction. But the deduction itself eventually exceeds $\sqrt X$. Here are the bounds I get using the actual primes.

\begin{theorem}[Size of the deduction]\label{thm:deduction}
For every fixed positive odd $m$ and all sufficiently large $X$,
\begin{equation}\label{eq:moment-two}
 \frac{0.171624(2-2^{-m})}{h!\,2^{A_m}L}
 \ \le\ \frac{T-H_m(r)}{M(X)}
 \ \le\ \frac{4.04(1+1/h)}{h!\,2^{A_m}} .
\end{equation}
For $m=1$ one can replace the upper bound by $0.326$. For any fixed positive integer $B$, the upper bound with $h$ replaced by $\min(h,B)$ \emph{outside} $A_m$ holds simultaneously for every odd $m\ge1$ once $X$ is large enough in terms of $B$.
\end{theorem}

\begin{proof}
I first give the sieve inputs, including the order of the quantifiers. Set $M=M(X)$. For each fixed $j\ge0$ and fixed $c>0$, the following inequalities hold for all sufficiently large $X$:
\begin{align}
 \sum_{k\le j+1}N_k &\le 4.04\,M L^j/j!, \label{eq:moment-few}\\
 F_X(c/L)&\le (5.6014e^c+1)X/\log^2 X, \label{eq:moment-critical}
\end{align}
For comparison, Ford \cite[Corollary 1]{src51} gives a Hardy--Ramanujan bound for shifted primes with a prescribed number of \emph{distinct} prime factors. In \eqref{eq:moment-few} the count includes repeated factors. I use the upper and lower linear sieves of \cite{src20,src21} and the distribution estimates used in Section~\ref{sec:signed}. The Lean files give the full sieve arguments. The following details specify how the constants enter.

For \eqref{eq:moment-few}, mark the distinct odd prime divisors up to $X^{1/(100000(j+1))}$. In the count on the left either fewer than $j$ are marked or the marked set has exactly $j$ elements and contains every prime divisor up to $X^{1/4.001}$. The latter assertion uses $p+2>X$ to exclude a product entirely accounted for by these distinct divisors. Apply the upper sieve to each specified set and sum over the sets. The two contributions, in units of $ML^j/j!$, are at most $0.008$ and $4.032$, respectively. The first bound uses that fewer than $j$ marks cost only $O_j(ML^{j-1})$ for $j>0$. For $j=0$ this first set is empty.

The uniform estimate underlying \eqref{eq:moment-critical} bounds $F_X(t)$ for $0\le t\le1/2$ by
\[
 \left(5.6014e^{tL}+28t e^{2tL}\right) X/\log^2 X .
\]
Here the upper sieve first weights distinct prime divisors up to $X^{1/4.001}$. The extra term covers the case in which their number exceeds $\Omega(p+2)-1$. At $t=c/L$ the extra coefficient tends to zero.

For the lower bound I will use Theorem~\ref{thm:adjacent}. The formalization also includes a coarser three-column estimate obtained by excluding products with too many factors. \proofref{moment-mass}

For the upper bound in \eqref{eq:moment-two}, apply the maximum-weight calculation in \eqref{eq:moment-loss} at $t=1/2$, keeping the factor $L^{-j}$ on power $j$. All powers $1,\ldots,h-1$ disappear. Thus for $1\le a\le h$,
\begin{equation}\label{eq:moment-tail}
 2^{A_m}(T-H_m(r))\le \sum_{j\ge a} N_{j+1} L^{-j}.
\end{equation}
One cannot sum \eqref{eq:moment-few} over an unbounded set of indices with an unspecified starting point. Instead fix $a$ and take the first $n$ terms. They contribute at most $4.04M\sum_{i=0}^{n-1}1/(a+i)!$. The remainder is at most $2^{-n}F_X(2/L)$. Put $w_a=(1+1/a)/a!$. Since $1/a!+w_{a+1}<w_a$, the finite sum of reciprocals is at most $1/a!+w_{a+1}$. Choose $n$ large enough that \eqref{eq:moment-critical} absorbs the remainder in the strict slack. This gives $4.04w_aM$ for the right side of \eqref{eq:moment-tail}. Set $a=h$ for fixed $m$. To use one starting point for all $m$, take the maximum of the starting points for $1\le a\le B$ and put $a=\min(h,B)$.

For $m=1$ keep the individual multipliers. The same truncation argument bounds the limiting upper ratio by
\[
 4.04\sum_{j\ge1}\frac{(1-2^{1-j})2^{-j}}{j!}
 =4.04(e^{1/4}-1)^2<0.326.
\]
The following are upper bounds rounded outwards. They apply simultaneously for sufficiently large $X$. The proof provides no numerical starting point. \proofref{moment-tail}
\[
\begin{array}{rcr}
 m&\text{Sums}&\text{Upper bound on } (T-H_m(r))/M\\
 \midrule
 1&2&0.326\\
 3&4&2.0549\times10^{-4}\\
 5&6&3.122\times10^{-9}\\
 7&8&1.641\times10^{-15}\\
 9&10&3.400\times10^{-23}
\end{array}
\]

The first two remaining degrees are $h$ and $h+1$. Among them the smaller deduction per start is the one at $h+1$, namely
\[
 \frac{R_m(h+1)r^{h+1}}{D_m}
 = \frac{2-2^{-m}}{2^{A_m+1} L^{h+1}}.
\]
Multiply by \eqref{eq:moment-supply} with $k=h$. All later deductions have the same sign. This proves the lower bound. \proofref{moment-floor}
\end{proof}

At $m=1$ this calculation lets me put back $0.01608975 M/L$ of the points I deducted. It uses only $N_3+N_4$. Can I also use $N_4+N_5$? Yes, if I account for the fact that I just used $N_4$. \proofref{moment-chen-relaxed}

\subsection{How much can I put back using all the columns?}\label{sec:jointcharges}

Fix $a>0$ and use $t=a/L$. The original rate is $a=1/2$. Write
\[
 w_j(t)=\frac{R_m(j)t^j}{D_m},\qquad
 u_k(a)=\frac{w_{k+1}(a)}{k!},\qquad
 B_m(a)=0.34325\sum_{k=h}^\infty u_k(a).
\]
The index $k$ in $u_k$ refers to the bound on $N_{k+1}+N_{k+2}$. In particular $w_{k+1}(t)$ is the cost of the second column in this pair.

\begin{theorem}\label{thm:jointcharges}
For every fixed odd $m\ge1$, fixed $a>0$ and $b<B_m(a)$, all sufficiently large $X$ satisfy
\begin{equation}\label{eq:sum-all}
  T>H_m(a/L)+b\,M/L .
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:moment-rec}, $T-H_m(t)=\sum_{j\ge h}w_j(t)N_{j+1}$. For $j\ge h$ the ratio $w_{j+1}(t)/w_j(t)$ is $t(2^j-1)/(2^j-2^m)$, which is at most $2t$. Use only the first $n$ pairs for now. Each column occurs once at its own cost or less and at most once more at a cost of at most $2t$ times its own. Hence
\[
 (1+2t)(T-H_m(t))\ \ge\
 \sum_{k=h}^{h+n-1}w_{k+1}(t)(N_{k+1}+N_{k+2})
 \ \ge\ c\,\frac{M}{L}\sum_{k=h}^{h+n-1}u_k(a)
\]
eventually for each $0<c<0.34325$, by Theorem~\ref{thm:adjacent}. The series converges by comparison with the exponential series. Choose $n$ and $c$ so that the coefficient on the right exceeds $b$. Since $1+2t$ tends to one, this proves \eqref{eq:sum-all}. The argument needs only finitely many starting points for any specified $b$. \proofref{moment-chen-overlap}
\end{proof}

For a closed form, put $G_0(a)=a e^a$ and
\[
 G_{j+1}(a)=\frac{G_j(a)-2^{j+1}G_j(a/2)}{2^{j+1}-1}.
\]
Expanding $a e^a$ shows that $G_m(a)=\sum_{k\ge0}u_k(a)$. The terms through $k=m-1$ vanish. The term at $k=m$ is $a^{m+1}/(2^{m(m+1)/2}m!)$. Subtract it and multiply by $0.34325$ to obtain $B_m(a)$. In particular, \proofref{moment-chen-series}
\[
 B_1(a)=0.34325\,a\left(e^a-e^{a/2}-a/2\right).
\]

\begin{corollary}\label{cor:late}
It suffices for the twin prime conjecture to prove that for arbitrarily large $X$,
\begin{equation}\label{eq:relaxed}
 \boxed{\displaystyle F_X(r)-2F_X(r/2)\le0.019684675944\,\frac{M(X)}{\log\log X}.}
\end{equation}
\end{corollary}
\begin{proof}
Take $m=1$ and $a=1/2$. With $s=0.34325\sum_{k=2}^{11}u_k(1/2)$, rational arithmetic gives
\[
 0.019684675944<s<B_1(1/2)
 \le s+0.68650\,u_{12}(1/2)<0.019684675945 .
\]
Indeed the ratio of successive terms starting at $u_k$ is at most $2a/(k+1)$, at most $1/2$ here. Theorem~\ref{thm:jointcharges} is strict, so equality in \eqref{eq:relaxed} is enough. \proofref{moment-chen-rule}
\end{proof}

We can now tolerate a deficit about $22\%$ larger than the one obtained from $N_3+N_4$ alone. I do not know whether \eqref{eq:relaxed} holds for arbitrarily large $X$. Factoring the partners to compute the two sums would already tell us which ones were prime. Changing $a$ changes the two sums as well as the allowance.

For every fixed $A>0$ and $s<1$, the deduction eventually exceeds $AX^s$ at any bounded choice of odd order. Indeed $M/L$ grows faster than $X^s$, and for finitely many orders we can take a common starting point. If such a score is positive, there must then be more than $AX^s$ pairs. This explains why I let the number of steps grow. With $m=m(X)$ as in Theorem~\ref{thm:recover},
\[
 \left(\forall n\ \exists X\ge\max(n,16),\ H_{m(X)}(r)>0\right)
 \quad\Longleftrightarrow\quad
 \left(\forall n\ \exists p>n,\ p,\ p+2\ \text{both prime}\right).
\]
For the reverse implication take $X=p-1$ for a sufficiently large pair. The unresolved part is to obtain the sign from estimates of the sums. Factoring all the neighbors to get the sums would already identify the pairs.

\paragraph{Does the adaptive rule help with the actual primes?}
For every fixed $0<t\le1$ and fixed odd $m$, it strictly improves on $H_{m+2}(t)$ for every sufficiently large $X$. To see this, fix $K\ge h$. In $y-x$ the contribution through degree $K$ is $O_{K,m,t}(ML^K)$ by \eqref{eq:moment-few}. The next two degrees contribute at least a positive constant times $ML^{K+1}$ by \eqref{eq:moment-supply}, since their multipliers are fixed and positive. In $z-y$ every term above degree $K$ acquires an additional factor at most $2^{-K-1}$. Thus $(z-y)/(y-x)<2^{-K}$ eventually. Taking $K=h+1$ already gives $Q_{h+1}>Q_h$ by subtraction in \eqref{eq:select}. This is a strict improvement of a lower bound which might still be negative. At $t=1/(2L)$ Proposition~\ref{thm:choice} still guarantees no loss, but the proof of strict improvement used a \emph{fixed} $t$. \proofref{moment-strict}

\subsection{What stops us at that decimal?}\label{sec:limitprofile}

Suppose I try to put back $0.019684675945\,M/L$ instead. That is an increase of one in the last place printed in \eqref{eq:relaxed}. I can give you a table with no twins that passes the resulting test, even if you check all the fixed pairs of columns in Theorem~\ref{thm:adjacent}. Here is precisely what you get to check.

A row for a prime $p$ in $(X,2X]$ carries the label $j(p)=\Omega(p+2)-1$. I replace some labels by nonnegative integers $v_X(p)$, leaving the list of primes alone. Use a tilde for the counts and sums computed with the new labels. I require
\begin{enumerate}
\item For each fixed $k\ge1$ and $c<0.34325$,
$\widetilde N_{k+1}+\widetilde N_{k+2}\ge cML^k/k!$ eventually.
\item For each fixed $\varepsilon>0$, uniformly over all $|f(p,j)|\le1$,
\begin{equation}\label{eq:bounded-check}
 \left|\sum_{X<p\le2X}\big(f(p,v_X(p))-f(p,j(p))\big)\right|
 =o\big(M(\log X)^\varepsilon\big).
\end{equation}
\end{enumerate}
The second check even allows you to choose $f$ after I have changed the labels. Its precision matters. For instance, counting just the labels equal to zero is allowed, but the error scale in \eqref{eq:bounded-check} exceeds the predicted number of twins.

\begin{theorem}[Sharp cutoff for one score]\label{thm:best}
Fix an odd integer $m\ge1$ and $a>0$. The assertion
\[
 \widetilde T>\widetilde H_m(a/L)+bM/L
 \quad\text{for all sufficiently large }X
\]
holds for every family of tables passing these checks if and only if $b<B_m(a)$. At the boundary, a family with $\widetilde T=0$ gives a strictly positive corrected score for all sufficiently large $X$.
\end{theorem}
\begin{proof}
The lower bound in Theorem~\ref{thm:jointcharges} uses only the first check. The actual labels pass both checks. \proofref{moment-profile-model}

For the converse, let $n=\lceil4\log L\rceil$, $t=a/L$ and
\[
 A_k=\left\lceil 0.34325\,ML^k/k!\right\rceil
 \qquad(0\le k<n).
\]
For each $k$ put $A_k$ distinct starts in degree $k+1$, subject to two changes. Put the $k=m$ group in degree $m$, where it costs nothing. Reduce the size of the $k=m+2$ group by $A_{m+1}$. This is possible since $m$ is fixed and $L$ tends to infinity. In the pair of degrees $m+2,m+3$, the first already contains $A_{m+1}$ starts. The reduced group completes the requirement for that pair. All other requirements hold by construction, including the one at $k=0$. Give every unused start the label $\max(j(p),n+1)$. No label is zero. \proofref{moment-profile-layout}

Why are there enough starts? The number assigned to the groups is at most $2nML^n$. The number of original labels up to $n$ is at most $L^n F_X(1/L)\le13ML^n$. To see the last inequality, sum \eqref{eq:moment-few} up to any fixed degree $D$ with weights $L^{-j}$ and bound the rest by $2^{-D}F_X(2/L)$. By \eqref{eq:moment-critical} we may choose $D$ to make this remainder at most $M$. Thus $F_X(1/L)\le(4.04e+1)M$. Thus we need at most $ML^{n+2}$ starts or label changes for large $X$. Since $(n+2)\log L=O((\log L)^2)=o(L)$ and $e^L=\log X$, this is $o(M(\log X)^\varepsilon)$ for every $\varepsilon>0$. The prime number theorem gives us $\sim X/\log X$ starts. Each change affects the sum by at most two. \proofref{moment-profile-edits}

Before reducing the group at $k=m+2$, the assigned groups cost at most $B_m(a)M/L+a$. Indeed the unrounded cost is a partial sum of the series defining $B_m(a)$ times $M/L$, and rounding costs at most $nt\le a$. The reduction saves at least
\[
  A_{m+1}w_{m+3}(t)\ \ge\
  0.34325(m+2)u_{m+2}(a)\,M/L^2 .
\]
This coefficient is strictly positive. The remaining starts cost at most $2^{-n}F_X(2a/L)=o(M/L^2)$, since $2^n/L^2\longrightarrow\infty$ and $F_X(2a/L)=O_a(M)$. Thus the saving eventually exceeds the rounding cost and the cost of the unused starts combined. \proofref{moment-profile-price}

It follows that $-\widetilde H_m(t)<B_m(a)M/L$ eventually. By the first part, the ratio of this deficit to $M/L$ tends to $B_m(a)$ from below. In particular the replacement decimal above gives a false positive in this model. \proofref{moment-profile-cutoff}
\end{proof}

There is no assertion that the changed labels are the factor counts of actual integers $p+2$. A test that uses additional arithmetic information need not obey this cutoff.

\subsection{What if I keep the difference between the readings?}\label{sec:paired}

The cutoff in Theorem~\ref{thm:best} applies to $2y-x$. I also have $x-y$. Can I get anything out of it? Consider the product
\[
 (1+t)F_X(t)=T+(T+N_2)t+(N_2+N_3)t^2+(N_3+N_4)t^3+\cdots.
\]
These coefficients are exactly the sums in Theorem~\ref{thm:adjacent}. Form $J_m$ by starting \eqref{eq:moment-rec} with this product. For odd $m$ we have
\[
 T-J_m(t)=\sum_{k\ge m}w_{k+1}(t)(N_{k+1}+N_{k+2}).
\]
Every term on the right is nonnegative for $t\ge0$. Each occurrence of a count has its own weight. We can apply all the lower bounds without any adjustment for overlap. \proofref{moment-paired-itself}

\begin{theorem}\label{thm:paired-score}
Fix $a>0$, an odd $m\ge1$ and $b<B_m(a)$. Put $t=a/L$ and
\[
 \Delta_m(t)=\frac{H_{m-1}(t)-H_{m-1}(t/2)}{2^m-1}.
\]
For all sufficiently large $X$,
\[
 T>H_m(t)+\frac{bM+\max\{0,\,0.34325\,u_m(a)M-a\Delta_m(t)\}}{L}.
\]
\end{theorem}
\begin{proof}
Take any finite initial segment of the sum for $T-J_m$. For any fixed $0<c<0.34325$ each term is eventually at least $c\,u_k(a)M/L$. Since $b+0.34325\,u_m(a)<0.34325\,G_m(a)$, we can choose the segment and $c$ so that
\[
 T>J_m(t)+(b+0.34325\,u_m(a))M/L .
\]
Here the extra term comes from the pair $N_{m+1}+N_{m+2}$, which we could not use in Theorem~\ref{thm:jointcharges}. \proofref{moment-paired-sum}

Applying the recursion to $tF_X(t)$ gives $J_m(t)-H_m(t)=-t\Delta_m(t)$. Substitute and keep the larger of this bound and \eqref{eq:sum-all}. For $m=1$ and $a=1/2$ we have $\Delta_1(r)=x-y$ and $0.34325\,u_1(1/2)=0.04290625$. This proves \eqref{eq:both-rule}. \proofref{moment-paired-rule}
\end{proof}

We can use an upper bound $vM$ on $\Delta_m(t)$ in this calculation. It helps precisely when $v<0.34325\,u_m(a)/a$. For example, suppose I can prove $x-2y\le0.03M/L$ and $x-y\le0.04M$ on the same arbitrarily late intervals. The first estimate by itself misses the cutoff. Together the two estimates would give $T>0.012590925944\,M/L$ on those intervals once $X$ is large enough. I have proved neither premise.

\subsection{Can I squeeze more out of those two bounds?}\label{sec:two-prices}

A bound of zero on the drop would be too good. In fact
$2^m\Delta_m(t)=H_{m-1}(t)-H_m(t)>0$ eventually, since the even score is at least $T$ and the odd one is eventually strictly below $T$.

\begin{theorem}[Two simultaneous bounds]\label{thm:both-cutoff}
Use the model of Theorem~\ref{thm:best} and also require $\widetilde N_1+\widetilde N_2\ge0.343248M$ eventually. Fix $a>0$, an odd $m\ge1$ and $v>0$. Set $t=a/L$. The two estimates
\[
 -\widetilde H_m(t)\le bM/L,\qquad \widetilde\Delta_m(t)\le vM
\]
force a positive twin count in every such table for all sufficiently large $X$ if and only if
\[
 b<B_m(a)+\max\{0,0.34325\,u_m(a)-av\}.
\]
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{thm:paired-score} gives sufficiency. To see necessity write
\[
 u=u_m(a),\quad z=\min(0.34325,av/u),\quad U=ML^m/m!,\quad
 B=B_m(a)+(0.34325-z)u.
\]
Choose $C\ge0$ with $Cu\ge2aB$. In the construction of Theorem~\ref{thm:best} replace the groups at indices $m-1,m$ by
\[
 \left\lfloor(z-C/L)U\right\rfloor\text{ labels of degree }m,\qquad
 \left\lfloor(0.34325-z)U\right\rfloor\text{ labels of degree }m+1.
\]
For large $X$ the first group by itself covers the requirement at $m-1$. The sum is at most $A_m$ and is asymptotic to $0.34325U$. This is why the construction works even for very small fixed $v>0$. The other groups stay put. All checks continue to hold, including the one at $k=0$. \proofref{moment-dual-plan}

The new group in degree $m+1$ costs at most $(0.34325-z)uM/L$. Hence $-\widetilde H_m(t)<BM/L$. Each label of degree $j$ contributes $w_{j+1}(t)$ to $t\widetilde\Delta_m(t)$. Below $m$ this is zero, at $m$ the entire group contributes at most $(z-C/L)uM/L$, and above $m$ use $w_{j+1}\le2tw_j$. Thus
\[
 t\widetilde\Delta_m(t)<(zu-Cu/L+2tB)M/L\le tvM .
\]
There are no labels of degree zero. \proofref{moment-dual-price}
\end{proof}
For example, at $m=1$, $a=1/2$ and $v=0.04$, a deficit bound of $0.042590925944M/L$ suffices. A bound of $0.042590925945M/L$ permits zero. The comparison concerns the two inequalities, not exact knowledge of the two readings. \proofref{moment-dual-cutoff}

\subsection{How many rows of the calculator do I actually need?}\label{sec:score-list}

Try the first two rows of Table~\ref{tab:two-test}. The bound on the score in row 1 is too weak. So is the one in row 2. Even with the drop in each row, I can give you a table of counts with no twin pairs for either row separately. I cannot give you one for both.

\begin{table}[tbp]
\caption{Two trials, each using two rows. A dash means I have no bound on the drop. The last column gives a strict lower bound on $T/(M/L)$ if the two proposed rows hold on the same sufficiently late interval. None of the four rows is an observation.}\label{tab:two-test}
\centering
\begin{tabular}{@{}crrrrr@{}}
\toprule
Row & Order $m$ & Scale $a$ & Deficit $d$ & Drop $v$ & Together\\
\midrule
1 & 1 & $1/2$ & $0.03$ & $0.10$ & \\
2 & 1 & $1/4$ & $0.01$ & $0.02$ & $0.012590925944$\\
\midrule
3 & 1 & $1/2$ & $0.03$ & --- & \\
4 & 3 & $1/2$ & $0.00003$ & --- & $0.000040824124$\\
\bottomrule
\end{tabular}
\end{table}

A row $(m,a,d,v)$ means
\[
 -H_m(a/L)\le dM/L,\qquad \Delta_m(a/L)\le vM
\]
with the second inequality optional. In this subsection $m$ is a positive odd integer, $a>0$, $d$ is real, and $v>0$ if given. Each row is fixed as $X$ grows. Write $u^{(m)}_k$ and $w^{(m)}_j$ to make the order explicit, and put $U_k=ML^k/k!$.

What did row 2 tell me about row 1? A product of two primes contributes half as much to the drop in row 2. Thus row 2 caps this part of the drop in row 1 at $0.04M$. This says nothing yet about the rest of that drop. I will use the score in row 1 to bound the rest. \proofref{moment-cross}

\begin{theorem}[Two rows suffice]\label{thm:score-list}
Use the comparison model of Theorem~\ref{thm:both-cutoff}. For any finite nonempty list of rows let $m_0$ be the smallest order. Starting with $z=0.34325$, take the minimum with
\[
 \frac{a v}{u^{(m_0)}_{m_0}(a)}
\]
for each row of order $m_0$ with a drop bound. Put $z_{m_0}=z$ and $z_m=0$ for $m>m_0$. In a second pass take the maximum over rows,
\begin{equation}\label{eq:cross}
 W=\max_{(m,a,d,v)}
 \left\{B_m(a)+(0.34325-z_m)u^{(m)}_m(a)-d\right\}.
\end{equation}
For any $y\ge0$, the list forces $\widetilde T>yM/L$ on all sufficiently late intervals where the rows hold if and only if $y<W$. The same one or two rows suffice for every $y$.
\end{theorem}

\begin{proof}
Drop the tildes. Suppose $T\le yM/L$. Each row gives $0\le T-H_m(t)\le(y+d)M/L$ with $t=a/L$. By the contribution of degree $m$ and the ratio of successive charges,
\[
 0\le t\Delta_m(t)-\frac{N_{m+1}}{U_m}u^{(m)}_m(a)\frac ML
 \le 2t(T-H_m(t)).
\]
Thus a drop bound gives $N_{m+1}/U_m\le av/u^{(m)}_m(a)$. The remaining charges in $t\Delta_m(t)$ are $O(M/L^2)$.

Now consider a higher order $m>m_0$. Use any row of order $m_0$, at scale $b$. Its score deducts a fixed positive multiple of $L^{-m}$ per label of degree $m$. Consequently
$N_{m+1}=O(ML^{m-1})$, so $N_{m+1}/U_m=O(1/L)$. This is how row 3 helps row 4 without any drop bound. \proofref{moment-orders}

For the maximizing row, use Theorem~\ref{thm:paired-score}. If $z_m=0.34325$, just use \eqref{eq:sum-all}. In the other cases the preceding estimates give $a\Delta_m(t)/M\le z_m u^{(m)}_m(a)+O(1/L)$. If $y<W$, take $b$ in Theorem~\ref{thm:paired-score} close enough to $B_m(a)$ to contradict $T\le yM/L$. This uses only the maximizing row and, if needed, one row of minimum order.

For the converse suppose $y\ge W$. Use $\lfloor yM/L\rfloor$ labels of degree zero. Write $g=1-C/L$ with $C>0$ fixed. For $0\le k<n=\lceil4\log L\rceil$ ordinarily put $\lfloor 0.34325gU_k\rfloor$ labels in degree $k+1$. Replace the groups for $k=m_0-1,m_0$ by
\[
 \lfloor gzU_{m_0}\rfloor\ \text{in degree }m_0,\qquad
 \lfloor g(0.34325-z)U_{m_0}\rfloor\ \text{in degree }m_0+1.
\]
Since $z>0$ and $g\to1$, the first group covers the preceding requirement and the two together cover every fixed coefficient below $0.34325$ at $m_0$. The base bound $0.343248M$ holds eventually. The degree-zero labels fit in the places freed at $m_0-1$. Treat unused starts as in Theorem~\ref{thm:best}. The same estimate on the number of changed labels applies. \proofref{moment-sim}

For a row put $P=B_m(a)+(0.34325-z_m)u^{(m)}_m(a)>0$. Pricing the groups in degrees above $m$ by their unrounded sizes gives
\[
 T-H_m(t)\le gP M/L+o(M/L^2)<P M/L-1 .
\]
The remainder comes from the unused starts. As $M/L^2\to\infty$, this saves enough to round $T$ down even when $y+d=P$. For the drops of minimum order, take $C$ so large that $Czu^{(m)}_m(a)\ge 2aP$ in each such row. The first display of this proof then gives $t\Delta_m(t)\le avM/L$ whenever the cap is present. Higher orders have $\Delta_m(t)=O(M/L)$, which meets any fixed positive cap in units of $M$. This one table meets the entire list. \proofref{moment-limit}
\end{proof}

In each trial of Table~\ref{tab:two-test}, increasing the last decimal by one unit in the last place gives a target the rows cannot force in this model. In both cases the assumptions are consistent in the model, and each row separately permits zero. To use either trial to prove the conjecture I would still have to establish its two rows on the same arbitrarily late intervals for the actual primes.

\subsection{Can I give every twin a score of zero?}\label{sec:misses}

I subtract the readings. Each twin contributes $1-1=0$. A product of two primes contributes $t/2$. A product of three contributes $3t^2/4$. What could a small total tell me?
\[
 D(t)=F_X(t)-F_X(t/2)
 =\sum_{j\ge1}(1-2^{-j})t^jN_{j+1}.
\]
Suppose I know $T+N_2\ge qM$. I can subtract an upper bound on $N_2$. Charging all of $D(t)$ to $N_2$ gives the crude bound $T\ge qM-2D(t)/t$. How much of $D(t)$ did the other composites have to contribute?

\begin{theorem}\label{thm:composite}
Fix $a>0$ and $q$. Set $t=a/L$ and $K(a)=0.34325(2e^a-e^{a/2}-1)$. For every fixed $b<q+K(a)$ we have, for all sufficiently large $X$,
\[
 T+N_2\ge qM\quad\Longrightarrow\quad T>bM-\frac{2L}{a}D(t).
\]
\end{theorem}
\begin{proof}
Take $b_0<0.34325\,G_0(a)-0.34325a$ and $b_1<0.34325\,G_1(a)$. Looking at the coefficients of $(1+t)F_X(t)$ once more gives
\begin{align*}
 (1+t)F_X(t)-T &>t(T+N_2)+b_0M/L,\\
 T-J_1(t)&> b_1 M/L .
\end{align*}
For the first line keep the linear term and apply Theorem~\ref{thm:adjacent} to finitely many coefficients starting with the quadratic term. For the second use the proof of Theorem~\ref{thm:paired-score}. Since $F_X(t)-J_1(t)=(2+t)D(t)$, these imply
\[
 tN_2 + [b_0+(1+t)b_1] M/L <(1+t)(2+t)D(t).
\]
Add $tT$ and use $T+N_2\ge qM$. Dividing by $(1+t)(2+t)t/2$ makes the coefficient of $T$ at most one. The coefficient of $M$ tends to $q+(b_0+b_1)/a$. We can choose $b_0,b_1$ so that this exceeds $b$. \proofref{moment-composite-upper}
\end{proof}

Take $a=1/2$ and $q=0.343248$ from Theorem~\ref{thm:adjacent}. For all sufficiently large $X$,
\begin{equation}\label{eq:composite-only}
 \boxed{T>0.691103428057\,M-4L\,D(r).}
\end{equation}
The value of $q+K(1/2)$ lies strictly between $0.691103428057$ and $0.691103428058$. Sum $u_k$ for $1\le k\le12$ separately at orders zero and one. Bounding each tail by twice its first omitted term as in Corollary~\ref{cor:late} gives the stated decimals. \proofref{moment-composite-drop}

The same proof with $N_2\ge0$ gives $D(r)>0.08696385701425\,M/L$ eventually. Thus it would suffice to show that for arbitrarily large $X$,
\[
 0.08696385701425 < \frac{L}{M}D(r) \le 0.17277585701425 .
\]
Only the right inequality is missing. It asks for a drop on the scale $M/L$, much smaller than the scale $M$ used in Theorem~\ref{thm:both-cutoff}. In particular $N_2\le4L\,D(r)$ would have to be $O(M)$ along those intervals. I have no evidence that this happens. The point of \eqref{eq:composite-only} is to see what one could infer having kept only the contributions of composites. \proofref{moment-composite-floor}

\subsection{What if I try every scale at once?}\label{sec:allscales}

I was trying to find combinations of estimates that would beat each estimate individually. Here is a case where I can rule that out, even if I try a continuum of combinations.

Let $0<\alpha\le A$. A test is a pair $(a,d)$, with $\alpha\le a\le A$. It asserts
\begin{equation}\label{eq:row-cap}
 D(a/L)\le dM/L.
\end{equation}
Use the label model of Theorem~\ref{thm:best} with the additional requirement $\widetilde T+\widetilde N_2\ge qM$ eventually, where $q\ge0$. A set $E$ of tests is \emph{consistent} if some sequence of such tables meets every test simultaneously for arbitrarily large $X$. Say $E$ \emph{forces} $\widetilde T>xM$ if, for each sequence of tables, this conclusion holds whenever all the tests pass and $X$ is sufficiently large. Put
\[
 P(a,y)=\frac a2\,[y+K(a)].
\]

\begin{theorem}[One scale suffices]\label{thm:sweep}
The set $E$ is consistent if and only if $d\ge P(a,0)$ for all $(a,d)\in E$. For $0\le x\le q$,
\[
 E\text{ forces }\widetilde T>xM
 \quad\Longleftrightarrow\quad
 d<P(a,q-x)\text{ for some }(a,d)\in E .
\]
\end{theorem}

\begin{proof}
The lower estimates in Theorem~\ref{thm:composite} use just the stated inequalities between counts. If $d<P(a,0)$, the bound on the composite contribution alone eventually rules out that row. If $d<P(a,q-x)$, take $b$ strictly between $x+2d/a$ and $q+K(a)$. The resulting lower bound exceeds $xM$.

For the converses I need the \emph{same} table at every scale. Fix $0\le x\le q$, put $y=q-x$, and use $\lfloor xM\rfloor$ labels of degree zero and $\lceil yM\rceil+1$ of degree one. This meets the requirement at the base. Use $n=\lceil4\log L\rceil$ and $A_k=\lceil0.34325ML^k/k!\rceil$ as in Theorem~\ref{thm:best}. For $1\le k<n$ put $A_k$ labels in degree $k+1$ with one exception. Use $A_2-A_1$ in degree three since degree two already contains $A_1$. This saves more than enough places for the two base counts as $L\to\infty$. Keep the label $\max(j(p),n+1)$ on unused starts. The estimate on the number of changes is the same as before. \proofref{moment-sweep-model}

Let $t=a/L$. A degree $j$ label costs $(1-2^{-j})t^j$ in $\widetilde D(t)$. Before the saving and rounding, the first $n$ positive degrees cost at most
\[
 \left\{\frac{ya}{2}+0.34325\sum_{k\ge1}
   (1-2^{-k-1})\frac{a^{k+1}}{k!}\right\}\frac{M}{L}
 = P(a,y)\frac{M}{L}.
\]
Rounding adds at most $nt\le A$ eventually. The saving is at least
$0.34325\,(7/8)\alpha^3 M/L^2$. The unused starts cost at most
$2^{-n}F_X(2A/L)=o(M/L^2)$, uniformly in $a$. Thus for all sufficiently large $X$, \emph{simultaneously} for all $a\in[\alpha,A]$,
\[
 \widetilde D(a/L)<P(a,y)M/L .
\]
This strict inequality is why equality in a test at the cutoff cannot force a larger count. \proofref{moment-sweep-price}

Take $x=q$ for consistency. For any $x$ in the stated range, if no single test forces $\widetilde T>xM$, the table just constructed passes every test with $\widetilde T=\lfloor xM\rfloor$. \proofref{moment-sweep-exact}
\end{proof}

\paragraph{What the calculator does with three estimates.}
Take $q=0.343248$. Suppose the three proposed bounds $(1/4,0.05)$, $(1/2,0.12)$ and $(1,0.50)$ hold on the same intervals. They are consistent in the model. The third alone forces more than $0.300174M$ twin pairs. All three together fail to force more than $0.300175M$. The calculator compares $q+K(a)-2d/a$ by rational bounds. The proof uses no sampled intervals. Nothing here says the inputs are true for the primes. \proofref{moment-sweep-three}

The distinction matters. If I want an improvement from combining information, I have to keep something besides separate upper bounds of the form \eqref{eq:row-cap}. The difference between two readings and the score $2y-x$ are one example.

\subsection{Can I combine a drop with the smaller factor?}\label{sec:split-drop}

A two-factor neighbor contributes $t/2$ to $D(t)$. How much of this can I remove when I learn the smaller factor? With $G=O+U/2$ as in Section~\ref{sec:smaller}, set
\[
 D_*(t)=D(t)-\frac{t}{(1+t)(2+t)}G .
\]
The factor multiplying $G$ lies strictly between $t/2-3t^2/4$ and $t/2$ for $t>0$. In the proof of Theorem~\ref{thm:composite}, subtract $tG$ from both sides of the inequality for $tN_2$. The two remaining quantities are $t(B_*+U/2)$ and $(1+t)(2+t)D_*(t)$. Apply \eqref{eq:charged} in place of the unweighted count. For fixed $a>0$ and $h<c_0+K(a)$ we obtain, eventually,
\begin{equation}\label{eq:refund-drop}
 T>hM-\frac{2L}{a}D_*(a/L).
\end{equation}
This uses a third input. It adds $2G/((1+t)(2+t))$ to the bound from the drop alone. \proofref{moment-sift-rule}

\paragraph{What if I have several bounds?}
Assume $D(a/L)\le d M/L$ and fix $k<K(a)$. The estimate for $tN_2$ in the same proof gives
\[
 N_2 < (2d/a-k)M .
\]
Indeed choose $b_0+b_1>ak$, divide by $t$ and let $t$ tend to zero. For finitely many such estimates take the smallest value of $2d/a-k$ and call it $w$. The calculator obtains each $k$ from a finite sum with a strictly positive remainder.

\begin{theorem}\label{thm:factor-join}
In addition to the three upper bounds of Section~\ref{sec:smaller}, suppose $G\ge gM$ and $N_2<wM$. Take $b,u,n,g\ge0$ and $g<w$. In the model of nonnegative real counts subject only to these five bounds and \eqref{eq:charged}, the bounds imply $T>vM$ for $v\ge0$ exactly when
\[
 C<c_0-v\quad\text{or}\quad
 w-g\le c_0-v\quad\text{or}\quad
 (w+b)/2\le c_0-v .
\]
\end{theorem}

\begin{proof}
The charge in units of $M$ is at most $C$, strictly below $w-g$ and strictly below $(w+b)/2$. For the converse suppose all three tests fail. Set $z_0=\max(0,c_0-v)$. In units of $M$ put $f=\min(b,z_0)$ in the full group, $j=2(z_0-f)$ in the half group and $\max(0,g-j/2)$ in the excluded group. Then $j\le u$, $f+j\le n$ and $f+j<w$. The total including the excluded group is $\max(f+j,z_0+g)<w$. The charge is $z_0$, so we can take $T=vM$. This proves sharpness for the reduced information. It makes no assertion that the table is realized by primes.
\end{proof}

For example, take $a=1/2$, $d=0.20$ and $B_*\le0.20M$. With the twelve terms used for \eqref{eq:composite-only}, the calculator gets
$0.4521445719424<w<0.4521445719425$.
The drop alone leaves room for zero twins. So does the bound on $B_*$ alone. Together they would give
\[
 T>0.0171757140287\,M .
\]
Lean checks this implication for the primes and the cutoff to the last digit in the reduced model. I have not established either input on arbitrarily large intervals. \proofref{moment-sift-joint}

\subsection{What if I use a completely different rule?}\label{sec:ambiguity}

The two tables used to prove Theorem~\ref{thm:seven} had nothing to do with the primes in any interval. I can also start with the actual counts. I keep their sum, as many initial composite counts as you like, and every zero entry among the composite counts.

\begin{theorem}\label{thm:ambiguity}
Fix positive integers $n,K$. Set $r=1/(2L)$. There is a constant $c=c(n,K)>0$ such that for every sufficiently large $X$ and every nonnegative integer $T'$ with
\[
 |T-T'|\le c M/L,
\]
there is a nonnegative integer table $N'_k$ with $N'_1=T'$ and total $\Pi_X$. It agrees with the true table at $k=2,\ldots,K+1$ and wherever $k\ge2$ and $N_k=0$. For each $i=0,\ldots,n-1$,
\begin{equation}\label{eq:ambiguity}
 0\le F_X(r/2^i)-\sum_{j\ge0}N'_{j+1}(r/2^i)^j\le r^K .
\end{equation}
\end{theorem}

\begin{proof}
Take $n+1$ disjoint pairs of consecutive degrees beginning at $a=K+1,K+4,\ldots,K+1+3n$. By \eqref{eq:moment-supply} each contains a degree $j$ with
\[
 N_{j+1}r^j\ge\frac{0.171624}{2^{a+1}a!}\,\frac{M}{L}.
\]
Indeed one count is at least half the combined lower bound, and $r^j\ge r^{a+1}$. \proofref{moment-chen-width} Call the largest selected degree $J$ and the set of the others $S$. I need signed weights on these $n+1$ degrees that reproduce a single twin at all $n$ arguments and preserve the population.

Put $v_j=2^{-j}$. By polynomial interpolation at the distinct nodes $v_j$, $j\in S$, take coefficients $p_j,q_j$ with
\[
 \sum_{j\in S}p_jv_j^i=1,\qquad
 \sum_{j\in S}q_jv_j^i=v_J^i \qquad(0\le i<n).
\]
Set
\[
 u=\frac{r^J-\sum_{j\in S}p_jr^{J-j}}
          {1-\sum_{j\in S}q_jr^{J-j}},\qquad
 w_J=\frac{u}{r^J},\qquad w_j=\frac{p_j-uq_j}{r^j}\quad(j\in S).
\]
The denominator tends to one and $u\to0$. The weights sum to one and $\sum_j w_j(r/2^i)^j=1$ at every required argument. Also $|w_j|r^j$ is bounded uniformly, since only finitely many selections of degrees are possible. Replace $T$ by $T'$ and add $(T-T')w_j$ to each selected count. By the first inequality in this proof a sufficiently small $c$ keeps all counts nonnegative. \proofref{moment-exchange}

Round down the adjusted counts in $S$. Give the remainder to degree $J$, which then has an integer count since the total is an integer. If the fractional parts discarded were $e_j$, the decrease in the reading at $t=r/2^i$ is
\[
 \sum_{j\in S} e_j(t^j-t^J)\in[0,nr^{K+1}].
\]
Eventually $nr\le1$, giving \eqref{eq:ambiguity}. \proofref{moment-ambiguity}
\end{proof}

For example, the readings can hide an additional $\lfloor\sqrt X\rfloor$ pairs. In the other direction, if $T\le cM/L$, the choice $T'=0$ works. The alternative table need not occur in an interval of primes. The conclusion is about what follows from these data alone, including when the rule used to interpret them is nonlinear. It gives no upper or lower bound on $T$ itself.

\subsection{What if I keep the divisors?}\label{sec:divisors}

If I tell you that $p+2$ is the product of two primes, I have told you how to fill out one column of my table. I have thrown out both factors. Here is one way of keeping them. The resulting test uses all the divisors, including those of numbers with arbitrarily many prime factors. The unresolved sum gets no contribution from a twin.

Write $n=p+2$, $\mathcal P=\{p\text{ prime}:X<p\le2X\}$, $P=\#\mathcal P$ and $1\le D\le X$. Let $\mu(d)$ be zero if a prime square divides $d$, and $(-1)^k$ if $d$ is the product of $k$ distinct primes. In particular $\mu(1)=1$. Put
\[
 w_d(p)=\frac{\log(n/d)}{\log n},\qquad
 C_D(p)=-\!\!\sum_{\substack{d\mid n\\D<d<n}}\!\!\mu(d)w_d(p),\qquad
 C_D=\sum_{p\in\mathcal P} C_D(p).
\]
I call $C_D(p)$ the charge. At $D=7$ the prime 101 costs nothing since 103 is prime. For 103 the neighbor is $105=3\cdot5\cdot7$. Its divisors 15, 21 and 35 give
\[
 C_7(103)=-\frac{\log 7+\log 5+\log 3}{\log105}=-1.
\]
For 131 only the divisor 19 of 133 qualifies and the charge is $\log7/\log133$. The square $167+2=13^2$ costs $1/2$. I will account for the other half below.

What do I subtract the charge from? I count a small divisor $d$ of $n$ by asking whether $p\equiv-2\pmod d$. For odd $d$ this is one of the $\varphi(d)$ reduced residue classes. Replace the indicator by $1/\varphi(d)$ for \emph{every} $p$, even when $d$ does not divide $n$. This gives the first input to the calculator,
\begin{align}
 B_D&=\sum_{\substack{d\le D\\d\ {\rm odd}}}\frac{\mu(d)}{\varphi(d)}
           \sum_{p\in\mathcal P}w_d(p) \notag\\
    &=P\sum_{\substack{d\le D\\d\ {\rm odd}}}\frac{\mu(d)}{\varphi(d)}
       -\left(\sum_{p\in\mathcal P}\frac1{\log(p+2)}\right)
        \sum_{\substack{d\le D\\d\ {\rm odd}}}\frac{\mu(d)\log d}{\varphi(d)}.
        \label{eq:divfunds}
\end{align}
Only two totals on the starting primes are needed to compute $B_D$ at any number of cutoffs.

\begin{theorem}\label{thm:divisor}
Fix an integer $j\ge0$ and $0\le\theta<1/2$. With $M=2C_2X/\log^2 X$,
\[
 \max_{1\le D\le X^\theta}\big| B_D-C_D-T \big|
       =o\!\left(\frac{M}{(\log X)^j}\right).
\]
One may also take every integer $D\le X$ up to the Bombieri--Vinogradov cutoff $\sqrt{4X}/(\log(4X))^b$, for a suitable $b=b(j)$.
\end{theorem}
\begin{proof}
First use the actual small divisors. Write
$A_D=\sum_{p\in\mathcal P}\sum_{d\mid n,\,d\le D}\mu(d)w_d(p)$.
By M\"obius inversion $\sum_{d\mid n}\mu(d)\log(n/d)=\Lambda(n)$, the von Mangoldt function. The missing endpoint $d=n$ has weight zero. Thus
\[
 A_D-C_D=T+R,\qquad
 R=\sum_{\substack{p\in\mathcal P,\ p+2=q^e\\q\ {\rm prime},\ e\ge2}}\frac1e .
\]
This explains the other half at 169. Subtracting $R$ removes all the higher powers. The difference of the two Chebyshev functions at $2X+2$ bounds $R\log X$ and is $O(\sqrt X)$.
\proofref{moment-divisor-rule}

It remains to replace $A_D$ by $B_D$. Let $E_d$ denote the maximum absolute prime-count error relative to $\operatorname{li}(y)/\varphi(d)$ over the reduced classes modulo $d$ and endpoints $y\le4X$. On every suffix $(u,2X]$ with $X\le u\le2X$ the count in the class $-2$ differs from its share of the actual prime count by at most $4E_d$. Indeed two endpoints cost $2E_d$, as does the average over reduced classes. Every prime in the interval exceeds $d$.

For $d\le D$ the weights $w_d(p)$ are increasing in $p$ and between zero and one. Write a weight as its starting value plus its successive increments. Each increment multiplies a suffix error. The absolute error summed over $d$ is consequently at most $4\sum_{d\le D} E_d$. Apply the prefix form of Bombieri--Vinogradov \cite{src22,src21} with the logarithmic saving increased by $j+3$. The same bound works for all the cutoffs. \proofref{moment-divisor-BV}
\end{proof}

Suppose $B_D$ is at least $M$ and $C_D$ at most $0.99M$ on the same sufficiently late intervals. They would have more than $0.0099M$ twin pairs. In general put $U=M/(\log X)^j$. For any common baseline $Z$, if $B_D-Z\ge fU$ and $C_D-Z\le cU$, then $T>yU$ for every fixed $y<f-c$ once $X$ is large enough. Equality $y=f-c$ leaves no room for the error. A fixed positive difference on arbitrarily late intervals would settle the conjecture. I have no such bound.

There is also a negative result for the search. Even if I choose $D$ after seeing all the charges, the best and worst values of $B_D-C_D$ differ by $o(U)$ over the entire range of the theorem. Subtract the two estimates for $T$. Changing $D$ can make a bound easier to prove. It cannot by itself create a persistent surplus. The problem is cancellation in a signed sum over shifted primes. For another approach to such sums see Murty and Vatwani \cite{src53}. \proofref{moment-divisor-target}

\subsection{A check with a known denominator}\label{sec:mix}

I also wanted a version where I knew the first sum before looking at any divisors of the neighbors. The price is that a twin now contributes to the second sum. Start with the short divisor sum of Goldston and Y{\i}ld{\i}r{\i}m \cite[eq.~(1.1)]{src54} and its complement,
\[
 U_z(n)=\sum_{\substack{d\mid n\\d\le z}}\mu(d)\log(z/d),\qquad
 V_z(n)=\sum_{\substack{d\mid n\\d>z}}\mu(d)\log(d/z).
\]
For $n>1$, $U_z(n)-V_z(n)=\Lambda(n)$ at every $z>0$, since $\sum_{d\mid n}\mu(d)=0$.
Let $a(1)=1$, $a(q)=1/(q-1)$ for odd primes $q$, and extend $a$ completely multiplicatively on odd numbers. Throughout this calculation $k$ is odd. Put
\[
 A(D)=\sum_{k\le D}a(k),\qquad
 V=\sum_{k\le D} a(k)\sum_{p\in\mathcal P} V_{D/k}(p+2)
\]
and define $U$ likewise. The model for $U$ is \emph{exactly} $P\log D$. To see why, group terms by $m=kd$. For odd $d$ we have $\mu(d)/\varphi(d)=\mu(d)a(d)$. The coefficient of $P\log(D/m)$ in the model is therefore
\[
 a(m)\sum_{d\mid m}\mu(d).
\]
Only $m=1$ survives. The error in $U$ is bounded by $4A(D)\log D\sum_{d\le D}E_d$. Divide by $A(D)$ and use the same distribution estimate and power correction as before. For fixed $j$ and $\theta<1/2$ this gives, uniformly for $1\le D\le X^\theta$,
\[
 \frac{P\log D-V}{A(D)}
  =\sum_{\substack{p\in\mathcal P\\p+2\ {\rm prime}}}\log(p+2)
    +o\!\left(\frac{M}{(\log X)^j}\right).
\]
\proofref{moment-divisor-pair}

\begin{lemma}\label{lem:massdiv}
For every integer $D\ge4$ one has $|2C_2A(D)-\log D|\le3$.
\end{lemma}
\begin{proof}
For a finite set $S$ of odd primes, let $F_S(D)$ sum a completely multiplicative weight over odd $k\le D$. Give $q$ weight $1/(q-1)$ on $S$ and $1/q$ outside $S$. Put
\[
 L_S=\prod_{q\in S}\left(1-\frac1{(q-1)^2}\right),\quad
 H_S=\sum_{q\in S}\frac{\log q}{(q-1)(q-2)},\quad s_D=\log(D+1).
\]
I claim
\[
 s_D-H_S\le2L_S F_S(D)\le s_D+2+\log2.
\]
The empty set gives the ordinary harmonic sum with the even terms removed. Use $\log(D+1)\le\sum_{k=1}^D1/k\le1+\log(D+1)$ and subtract half the harmonic sum through $\lfloor D/2\rfloor$.

For $q\notin S$ an odd prime, write $F=F_S$, $G=F_{S\cup\{q\}}$, $J=G-F$, $a=1/(q-1)$, $b=1/q$ and $d=\lfloor D/q\rfloor$. Only multiples of $q$ change, so
\[
 J(D)=aJ(d)+(a-b)F(d).
\]
Both $J$ and $F$ are nondecreasing. Replacing $d$ by $D$ on the right gives $(1-a)G(D)\le(1-b)F(D)$, proving the upper bound. For the lower one, use $s_d\ge s_D-\log q$ and induct on $D$ in the same recurrence to obtain
\[
 2L_S(1-a)J(D)\ge (a-b)\left(s_D-H_S-\frac{\log q}{1-a}\right).
\]
At $D=0$ the right side is nonpositive. Adding $2L_S(1-a)F(D)$ and dividing by $1-b$ gives the claim.

Take $S$ to contain exactly the odd primes through $D$. Then $F_S(D)=A(D)$. The summand in $H_S$ is at most $g(q)-g(q+1)$ for $g(x)=\log x/(x-2)+1/(x-1)$, by $\log(1+1/q)\le1/q$. Summing over all integers from 3 gives $H_S\le\log3+1/2$. The product over \emph{all} integers beyond $D$ telescopes to $1-1/D$, so $(1-1/D)L_S\le C_2\le L_S$. Substitution, using $s_D-\log D\le1/D$ and $(\log D)/D\le1$, proves the stated bound. \proofref{moment-divisor-weight}
\end{proof}

Let $D=D(X)\to\infty$ with $D\le X^\theta$ for fixed $0<\theta<1/2$, and put $\rho=V/(P\log D)$. The prime number theorem gives $P\sim X/\log X$. Lemma~\ref{lem:massdiv} and $\log(p+2)=\log X+O(1)$ now give, for every fixed $\varepsilon>0$ and integer $j\ge0$, eventually
\[
 \big|(1-\rho)M-T\big|\le\varepsilon\left(T+\frac{M}{(\log X)^j}\right).
\]
For example, $\rho\le0.99$ implies $T>0.0099M$ on sufficiently late intervals. Conversely, $T\ge0.01M$ implies $\rho<0.9901$ there. The denominator in $\rho$ is $P\log D$. The denominator for the twin counts in this comparison is $M$. \proofref{moment-divisor-share}

\subsection{How many factor counts do I need to keep?}\label{sec:rough}
Suppose I have 14 numbers in five bins. Bin $i$ contains the numbers with $i$ prime factors, counting repetitions. I keep bins 1, 3 and 5 and report the number kept minus the number removed. My score is $-2$. I keep bins 1 and 5 out of the three and report 0. Finally I keep bin 1 and report $-1$. How many primes did I start with?
\[
 14\ \xrightarrow{\ (-2)\ }\ 6\ \xrightarrow{\ 0\ }\ 3\ \xrightarrow{\ (-1)\ }\ 1 .
\]
I added each score to the number I had and divided by two. All my scores were nonpositive. Taken together they forced a prime. Drop any one and zero is possible. This is a constructed example. The point of the next calculation is to get such a table for $p+2$ with a bound on how many bins there are, without assuming a bound on how many factors any integer can have.

Put $Y=2X+2$, $L=\log\log X$. I remove every $n=p+2$ divisible by an odd prime at most $z$. Let $\mathcal R$ be the remaining set of starts $p$, and $R$ its size. Here $R$ replaces the earlier notation for the prime-power correction. Write
\[
 g(q)=\frac{1}{q-1},\qquad
 V(A)=\prod_{q\in A}(1-g(q)),\qquad W(z)=V(\{q:3\le q\le z,\ q\text{ prime}\}).
\]
In this section $A$ consists of odd primes. $P$ still counts all the starting primes in $(X,2X]$.

\begin{theorem}\label{thm:rough}
For every fixed integer $j\ge0$, uniformly for integers $k\ge(2j+8)L$, use $z=Y^{1/k}$. Then
\[
 R=P W(z)+o\big(M/(\log X)^j\big).
\]
For all sufficiently large $X$ every twin is retained and every remaining neighbor has fewer than $k$ prime factors.
\end{theorem}

\begin{proof}
Here is the argument with an optional small-divisor sum. It also gives the effect of excluding any subset $A$ of the odd primes through $z\le X$. Set $Q=\prod_{q\in A}q$. Omit $d$ with $(d,Q)>1$ from $B_D$ in \eqref{eq:divfunds}, and multiply the result by $V(A)$. Call this $B_D(A)$. Sum $C_D(p)$ only where $(n,Q)=1$, obtaining $C_D(A)$.

In inclusion--exclusion a subset $S$ of $A$ contributes a test modulo $d\ell$, where $\ell=\prod_{q\in S}q$. We can read off $\ell$ as $(d\ell,Q)$. Consequently no modulus is charged twice within the expansion. Also $\varphi(d\ell)=\varphi(d)\varphi(\ell)$. If $DQ\le X^\theta$ for fixed $\theta<1/2$, the proof of Theorem~\ref{thm:divisor} applies directly. The same argument for any odd $Q$ uses its divisors with coefficients $\mu(\ell)$. \proofref{moment-screen}

For larger lists keep only $|S|<r$. If $b>0$ of the listed primes divide $n$, the truncated indicator is $(-1)^{r-1}\binom{b-1}{r-1}$, by pairing subsets that differ by a single designated prime. Its absolute error is at most $\binom br$. At $b=0$ it is exact. Thus we only have to charge one additional sum over $|S|=r$. Put
\[
 H=\sum_{\substack{S\subseteq A\\ |S|\ge r}}\prod_{q\in S}g(q),\qquad
 J=\sum_{\substack{d\le D,\ d\ {\rm odd}\\(d,Q)=1}} a(d),
 \qquad a(d)=\prod_{q^e\parallel d} g(q)^e .
\]
In particular $|\mu(d)|/\varphi(d)\le a(d)$ for odd $d$. The omitted model terms cost at most $PJH$. For the actual terms majorize $w_d$ by 1 on the boundary, count the starts modulo $d\ell$ and apply the same error bound again. If $D z^r\le X^\theta$, the two costs together are at most $2PJH+8\sum_{u\le X^\theta}E_u$. Here one can use $\lfloor z\rfloor$ in place of $z$ throughout. \proofref{moment-screen-tail}

How much is $JH$? Removing multiples of a further prime $q$ reduces the remaining sum of $a(d)$ by at most the fraction $g(q)$, since $a(qd)=g(q)a(d)$. After removing all odd primes through $X$ at most 1 is left. Hence $JW(X)\le V(A)$. Also
\[
  3^r H\le\prod_{q\in A}(1+3g(q))\le V(A)^{-3},\qquad
  JH\le \frac{1}{3^r W(X)^3}.
\]
Use $W(X)\log X\to 2C_2 e^{-\gamma}$ by Mertens' product theorem \cite{src21} and $P\sim X/\log X$. Thus if $3^r/(\log X)^{j+4}\to\infty$, the combined error is $o(M/(\log X)^j)$. Higher powers of primes contribute at most the earlier correction. This proves the estimate for $B_D(A)-C_D(A)-T$. \proofref{moment-screen-uniform}

For $D=1$ the actual small-divisor sum is $R$ and $B_1(A)=PW(z)$ for the full list. We can compare those two terms directly, with no prime-power correction. Take $r=1+\lfloor15k/32\rfloor$. Then $z^r\le X^{0.49}$ eventually and $(15/32)(2j+8)\log 3>j+4$. No prime $p+2$ is removed. The product of $k$ factors each larger than $z$ exceeds $Y$. For $X\ge2$ the neighbors are odd, so this covers every prime factor. \proofref{moment-screen-depth}
\end{proof}

\subsection{What would the score have to be?}\label{sec:cycle}
Let $m=\lfloor4L\rfloor+1$, $h=2m+1$ and $k=h+1$ in Theorem~\ref{thm:rough}. Write $d_p=\Omega(p+2)-1$. These are the bin indices starting at zero. A prime earns one point. A composite earns between $-1$ and 1, depending on the angle $t$. Define
\[
 F(t)=\sum_{p\in\mathcal R}\cos(d_p t),\qquad
 S=\frac{2}{h M}\sum_{a=1}^{m} F(2\pi a/h).
\]
Computing $\Omega$ for each neighbor would settle its primality on the spot. I am interested in estimates of the sums without those individual values.

\begin{theorem}\label{thm:circle}
With $\gamma$ Euler's constant,
\[
 T=\frac{R}{h}+MS,\qquad
 \lim_{X\to\infty}\left(\frac{T}{M}-S\right)=e^{-\gamma}.
\]
The equality holds whenever the screen retains the twins and $\Omega(p+2)\le h$ on $\mathcal R$. If there are only finitely many twin pairs, $S$ tends to $-e^{-\gamma}$. A lower bound $S\ge-0.56$ on arbitrarily late intervals would imply more than $0.0014M$ twin pairs there for all sufficiently large $X$.
\end{theorem}
\begin{proof}
The geometric sum over the $h$th roots of unity is $h$ when $h\mid d_p$ and zero otherwise. Here $0\le d_p<h$, so only $d_p=0$ survives. The real parts at $a$ and $h-a$ agree. Retain $F(0)=R$ and double the sum over the other $m$ angles. This is just the constant term of the discrete Fourier transform \cite{src55}. \proofref{moment-screen-circle}

Since $\log z=(\log Y)/k\to\infty$, Theorem~\ref{thm:rough} with $j=0$ gives
\[
 \frac{R}{h M}=\frac{P\log X}{X}
     \frac{W(z)\log z}{2C_2}\frac{k}{h}\frac{\log X}{\log Y}+o(1)
       \longrightarrow e^{-\gamma}.
\]
To check the decimal, $H_n-\log(n+1/2)$ decreases to $\gamma$, where $H_n$ is the harmonic sum. Apply $\log(1+x)\ge 2x/(2+x)$ at $x=1/(n+1/2)$. With $H_{30}<3.995$ we get $e^{-\gamma}>30.5(1.005)e^{-4}>0.5614$. \proofref{moment-screen-limit}
\end{proof}

The calculator accepts a proposed lower bound $s$ on $S$. On sufficiently late intervals meeting that bound the count exceeds $(s+0.5614)M$. The question is whether we can prove such a bound with $s\ge-0.5614$ on arbitrarily late intervals. I cannot. Having $S$ tend to $-e^{-\gamma}$ would also be compatible with infinitely many twins if $T=o(M)$. \proofref{moment-screen-test}

There is a version for smaller margins. For fixed $j\ge0$ take any integer $m\ge(j+4)L$, with $h,k,z$ defined as above. The difference between
\[
 P W(z)+2\sum_{a=1}^m F(2\pi a/h)
 \quad\text{and}\quad hT
\]
is $o(M/(\log X)^j)$ uniformly. A fixed positive multiple of $M/(\log X)^j$ as a lower bound for the first expression on arbitrarily late intervals would suffice.

\subsection{What if I cannot measure the sums exactly?}\label{sec:coserror}
I separate what is true about the measurements from what may be true about primes. For this calculation allow any nonnegative real amounts $c_0,\ldots,c_N$, $N=2m$, $m\ge1$. Write $f(t)=\sum_{d=0}^N c_d\cos(dt)$.

\begin{proposition}
With the total known, $m$ cosine readings determine $c_0$. Fewer than $m$ nonzero complex arguments of $\sum c_d Z^d$ can leave even $c_0>0$ undecided, including when the arguments are chosen successively.
\end{proposition}
\begin{proof}
The same roots give the upper bound. For the converse run the procedure on $c_0=0$, $c_1=\cdots=c_N=1$. Let $A$ be the set of arguments it uses. Add a small positive multiple of
\[
 (1-Z)\prod_{w\in A}\big(Z^2-2\operatorname{Re}(w)Z+|w|^2\big).
\]
Its degree is at most $1+2\#A\le N$. The constant becomes positive. The other coefficients stay positive. The total and every response stay the same, so the same choices can be made in the same order. \proofref{moment-screen-minimum}
\end{proof}

\begin{theorem}
Suppose $P_0\ge0$ is the reported total, $|P_0-f(0)|\le\eta$, and every reported cosine sum is within $\delta$ of its true value, with $0\le\eta\le\delta$. The least possible worst-case absolute error in $c_0$ is
\[
 E=\min\left\{\frac{P_0+\eta}{2},\ \frac{\eta+N\delta}{N+1}\right\}.
\]
The $m$ angles above suffice. Even access to all real angles cannot improve the guarantee.
\end{theorem}
\begin{proof}
The first bound uses the midpoint of $[0,P_0+\eta]$. The second adds the errors in the Fourier formula. To see why both bounds matter put $A=2E$, $B=\max(0,A-2\eta)$ and $U=P_0+\eta-A$. Start both histograms with mass $U$ at $d=1$. In the first put $A$ at zero. In the second distribute $B$ among $1\le d\le N$ with proportions $2(N+1-d)/(N(N+1))$. Both totals lie in the allowed interval.

The difference in readings at $t$ is
\[
 A-\frac{2B}{N(N+1)}\sum_{d=1}^N (N+1-d)\cos(dt).
\]
Twice the sum plus $N+1$ equals $|\sum_{r=0}^N e^{irt}|^2$, by counting pairs of indices with a given difference. This is the unnormalized Fej\'er kernel \cite{src56}. Thus the difference lies between $0$ and $A+B/N\le2\delta$. Report the midpoint at every angle. One of the two errors in $c_0$ must be at least $A/2$. \proofref{moment-screen-minimax}
\end{proof}

\subsection{What changes if the counts are integers?}\label{sec:signedrows}
Take any $n\ge2$ bins, now indexed by $0\le d<n$, with nonnegative integer counts $c_d$. For the screened primes bin zero counts the twins. Put $J=\lceil\log_2 n\rceil$. Define
\[
 G_j=\sum_{2^j\mid d}c_d,\qquad
 W_j=2G_{j+1}-G_j,\qquad 0\le j<J .
\]
Start with $G_0=f(0)$. Keep the even indices and halve them. Give one point for each entry kept and deduct one for each entry discarded. The difference is $W_0$. Repeat with the new indices. Each composite gets discarded exactly once, at the first step where its current index is odd. At the end $G_J=c_0$.

\begin{theorem}\label{thm:whole}
With the positive integer total known, errors strictly below one count in the cosine sums suffice to recover $c_0$. At one count of error even a reading at every angle can fail to distinguish zero from one.
\end{theorem}
\begin{proof}
The sum of the roots of unity gives
\[
 W_j=\frac{1}{2^j}\sum_{a=0}^{2^j-1}
        f\!\left(\frac{(2a+1)\pi}{2^j}\right).
\]
Indeed subtract the even terms from the sum on the full grid of size $2^{j+1}$. The error in this average is strictly below one. Given $G_j$ exactly, add the reported average to it, divide by two and round to the nearest integer. The result is $G_{j+1}$ exactly. Induct on $j$.

For sharpness put everything in bin one, then move one entry to bin zero. The change at angle $t$ is $1-\cos t\le2$. Report the midpoint of the two values at each angle. \proofref{moment-screen-round}
\end{proof}

What if we have bounds on the signed scores themselves? The calculator keeps the whole interval of possible answers.

\begin{proposition}
Suppose the possible values of $G_j$ fill the integer interval $[\ell,u]$ and we impose $a\le W_j\le b$ with integer bounds. For nonempty input intervals the next range is
\[
 \left[\max\left(0,a,\left\lceil\frac{\ell+a}{2}\right\rceil\right),
       \min\left(u,\left\lfloor\frac{u+b}{2}\right\rfloor\right)\right].
\]
An empty range means the bounds are inconsistent.
\end{proposition}
\begin{proof}
A proposed $G_{j+1}=x\ge0$ needs a predecessor $G_j=y$ with $x\le y$ and $a\le 2x-y\le b$. That is,
\[
 \max(\ell,x,2x-b)\le y\le \min(u,2x-a).
\]
Comparing the endpoints gives exactly the stated range. Work backwards from any allowed final count. Put that count at $d=0$ and put $G_j-G_{j+1}$ at $d=2^j$ for each $j<J$. All these indices are below $n$. This realizes every step at once. \proofref{moment-screen-range}
\end{proof}

For the 14 entries in Section~\ref{sec:rough} the final range is $[1,1]$. Omit the middle score and it becomes $[0,2]$. The examples attaining the endpoints are integer tables. Whether both tables can arise from actual prime neighbors is a different question.

\subsection{How long can I keep from rewarding a composite?}\label{sec:stride}
I can use a smaller number of cosine sums if I am willing to give a point to an occasional composite. Suppose I can afford six sums. I can make it all the way to 25 prime factors before I have to award that point. The price is a full point off at 13 factors.

\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Stride $q$ & 1 & 2 & 3 & 4 & 6 & 12\\
\midrule
Largest deduction & $1/12$ & $1/6$ & $1/4$ & $1/3$ & $1/2$ & 1\\
First factor count losing points & 2 & 3 & 4 & 5 & 7 & 13\\
First composite factor count earning points & 14 & 15 & 16 & 17 & 19 & 25\\
\bottomrule
\end{tabular}
\end{center}

Here is how I got the table. With $m\ge1$ readings, choose any positive divisor $q$ of $2m$ and put $H=2m+q$. The index of a neighbor with $d+1$ prime factors is still $d$. Use
\begin{equation}\label{eq:rotated}
 f_q(d)=
 \begin{cases}
  1& H\mid d,\\
  -q/(2m)& q\mid d,\ H\nmid d,\\
  0& q\nmid d .
 \end{cases}
\end{equation}
Zero is a multiple of $H$. Thus a prime earns one point. For $q=12$ in the table the next positive indices are $24,48,72,\ldots$. The negative ones are $12,36,60,\ldots$.

Why cosine sums? From the $H$th roots of unity remove the $q$th roots. No real root remains. Indeed, 1 is removed, and if $H$ is even so is $q$. Keep one angle $\theta_i$ from each conjugate pair. The $2m$ remaining roots give $m$ readings since conjugates have the same real part. Subtracting the geometric sums gives
\[
 \frac1m\sum_{i=1}^m \cos(d\theta_i)
  =\frac{H\ind_{H\mid d}-q\ind_{q\mid d}}{2m}=f_q(d).
\]
The arithmetic rule works without having to evaluate a cosine. \proofref{moment-turn-grid}

\begin{theorem}\label{thm:stride}
Let $f(d)=\sum_{i=1}^m w_i\cos(d\theta_i)$, where $w_i\ge0$ and $\sum w_i=1$. If $q$ is a positive integer and $-c\le f(d)\le0$ for $1\le d<2m+q$, then
\[
             c\ge \frac{q}{2m}.
\]
Equality is possible if and only if $q\mid 2m$. No choice of the angles and weights postpones the first positive score beyond $d=4m$. A choice that gets that far gives exactly $f_{2m}(d)$ at every index $d$.
\end{theorem}

\begin{proof}
The $4m$ bound has a geometric explanation. At time $r$ form a unit vector with pairs of coordinates $\sqrt{w_i}(\cos(r\theta_i),\sin(r\theta_i))$. Its inner product with the vector at time $s$ is $f(|r-s|)$. Rankin's bound \cite{src57} allows at most $4m$ unit vectors in $2m$ dimensions with nonpositive pairwise inner products. I keep the size of the deductions in the following calculation.

Put $n=2m+q$ and define
\[
 Q(g)=n g(0)+2\sum_{d=1}^{n-1}(n-d)g(d).
\]
For $g(d)=\cos(dt)$ this is $|\sum_{r=0}^{n-1}e^{irt}|^2$, so $Q(f)\ge0$. Expanding $f^2$ by the cosine product formula gives a sum of nonnegative terms after applying $Q$. Just the differences $\theta_i-\theta_i$ give
\[
 \frac{n^2}{2m}\le\frac{n^2}{2}\sum_i w_i^2
       \le Q(f^2) \le Q(f^2)+cQ(f) \le n(1+c).
\]
The last inequality uses $f(d)(f(d)+c)\le0$ off zero. This proves the bound on $c$. Also, if $f(d)\le b$ for $1\le d<n$ and $0\le b\le1$, use $(b-f)(1+f)\ge0$ there. This gives
$n\le 2m(2(1-b)+bn)$.
Taking $n=4m+1$ shows that some $1\le d\le4m$ earns at least $1/(2m(4m-1))$. \proofref{moment-turn-rank}

Equality in the bound on $c$ forces $Q(f)=0$ and every one of the first $n-1$ scores after zero to be either $0$ or $-c$. For every positive weight the corresponding geometric sum must vanish. Taking real parts and averaging gives $\sum_{d=0}^{n-1}f(d)=0$. Exactly $1/c=2m/q$ terms must equal $-c$. This proves necessity of the divisibility condition. Equation~\eqref{eq:rotated} gives sufficiency. \proofref{moment-turn-iff}

For the longest delay take $q=2m$, $c=1$. Some $r$ between 1 and $2m$ has score $-1$. Otherwise all those scores would be zero and the same calculation with $c=0$ and $n=2m+1$ gives a contradiction. All the cosines with positive weight must equal $-1$ at $r$, so $f(d+r)=-f(d)$ and $f(2r)=1$. Thus $r=2m$. The values at $d$ and $d+2m$ for $0<d<2m$ must both be nonpositive, hence both zero. The sign change determines the entire sequence. \proofref{moment-turn-sharp}
\end{proof}

The theorem concerns the scores assigned to the bins. It says nothing about how often a composite actually lands in a bin that earns a point. For that we have to use the primes again.

\subsection{How many neighbors can have that many factors?}\label{sec:tailprice}
I change the screen in Section~\ref{sec:rough} to leave room for one more divisor in each progression. For the rest of this section use
\[
 K=8\lfloor4\log\log X\rfloor+16,\qquad z=Y^{1/K},\qquad D=\lfloor Y^{1/3}\rfloor ,
 \qquad Y=2X+2 .
\]
As before, $\mathcal R$ consists of primes $X<p\le2X$ for which $p+2$ has no prime factor at most $z$.

\begin{theorem}\label{thm:tailprice}
For all sufficiently large $X$, simultaneously for every integer $r\ge0$,
\begin{equation}\label{eq:tilttail}
 \#\{p\in\mathcal R:\Omega(p+2)\ge3r\}
 \le M\left(\frac{K^2}{2^r}+\frac{1}{\log X}\right).
\end{equation}
The second term accounts for repeated factors. It can be replaced by $o(M/(\log X)^j)$ in the count for every fixed integer $j\ge0$.
\end{theorem}
\begin{proof}
Let $A$ contain all odd primes up to $z$ and $Q=\prod_{a\in A}a$. Write $\sum_d^*$ for the sum over odd $d\le D$ coprime to $Q$. For any real coefficients $|u(d)|\le|\mu(d)|$ I claim
\begin{equation}\label{eq:jointprobe}
 \sum_{p\in\mathcal R}\ \sum^{*}_{d\mid p+2} u(d)
 =P W(z) \sum^{*}_d \frac{u(d)}{\varphi(d)}+o(M)
\end{equation}
uniformly in the coefficients. Apply the truncated expansion of Theorem~\ref{thm:rough} with $w_d=1$ and $r_0=1+\lfloor15(K/4)/32\rfloor$ in place of $r$. Each modulus $d\ell$ still occurs at most once per sum. On the boundary use $|u(d)|$ for $u(d)$. The same $2PJH$ bound applies to the model errors because the coefficient magnitudes are bounded by $|\mu(d)|$. The two applications of Bombieri--Vinogradov cost $8\sum_{v\le X^{0.49}}E_v$. Indeed $D z^{r_0}\le X^{0.49}$ eventually since $1/3+15/128<0.49$, and $3^{r_0}/(\log X)^4\to\infty$.

Use $u(d)=|\mu(d)|$. The left side counts small squarefree divisors with multiplicity across neighbors. By $JW(X)\le W(z)$ in Theorem~\ref{thm:rough}, the main term is at most $P W(z)^2/W(X)$. Dividing this by $K^2 M$ gives a limit of $e^{-\gamma}<1$. Thus for sufficiently large $X$ we have at most $K^2 M$ such incidences. \proofref{moment-turn-test}

If a neighbor has at least $3r$ distinct factors, take three disjoint groups of $r$ of them. One group has product at most $Y^{1/3}$. Its $2^r$ subproducts are distinct and are all counted in \eqref{eq:jointprobe}. This gives the first term in \eqref{eq:tilttail}.

Any repeated factor includes a square $a^2$ with $a>z$. Counting even the multiples that have no prime two places before them gives the upper bound
\[
 \sum_{\lfloor z\rfloor<a\le Y}\frac{Y}{a^2}
 \le Y\sum_{\lfloor z\rfloor<a\le Y}
          \left(\frac1{a-1}-\frac1a\right)\le\frac{Y}{\lfloor z\rfloor}.
\]
This is $o(M/(\log X)^j)$ since $\log z\sim(\log X)/(32\log\log X)$. \proofref{moment-turn-tail}
\end{proof}

\subsection{What does a shorter calculation give up?}\label{sec:turnprice}
For the $m$ readings in \eqref{eq:rotated} let $A_{m,q}=\sum_{p\in\mathcal R} f_q(d_p)$. Let $B_v$ count the composite neighbors in this sum with $v\mid d_p$. For all sufficiently large $X$ the screen retains every twin pair, and
\[
 A_{m,q}-T=B_H-\frac{q}{2m}(B_q-B_H),\qquad
 E(v)=\frac{K^2}{2^{\lfloor(v+1)/3\rfloor}}+\frac1{\log X}.
\]
The $B_H$ entries also occur in $B_q$ because $q\mid H$. Every entry in $B_v$ has at least $v+1$ factors. Applying Theorem~\ref{thm:tailprice} gives, simultaneously for all $m\ge1$ and $q\mid 2m$,
\begin{equation}\label{eq:turncost}
 \frac{A_{m,q}}M-E(H)\ \le\ \frac{T}M\ \le\
       \frac{A_{m,q}}M+\frac{q}{2m}E(q).
\end{equation}
We can drop the left-hand error entirely if $H+1\ge K$. No survivor has that many factors. A strictly positive left side on arbitrarily late intervals, even with different choices of $m$ and $q$, would imply the twin prime conjecture. \proofref{moment-turn-combine}

Consider the last column of the table, generalized to $q=2m$. We use the odd multiples of $\pi/(2m)$ between 0 and $\pi$ and average the $m$ cosine sums. We have no need for the total $R$. The two errors are $E(4m)$ for overcounting and $E(2m)$ for undercounting. The first is the only one that matters for a lower bound. \proofref{moment-turn-angle}

\begin{corollary}\label{cor:turnbudget}
Let $b\ge0$ be an integer and $u=\lceil\log_2(K^2 2^b)\rceil$. For an error allowance of $2^{-b}+1/\log X$ in units of $M$, the fewest readings meeting the power term of \eqref{eq:turncost} at $q=2m$ are
\[
 m_+=\left\lfloor\frac{3u+2}{4}\right\rfloor
 \quad\hbox{for a lower bound},\qquad
 m_{\pm}=\left\lfloor\frac{3u}{2}\right\rfloor
 \quad\hbox{for both bounds}.
\]
For example, at $K=2^{20}$ and $b=10$ the formula gives 38 and 75 readings. This is a calculation of the cost. There is no explicit starting interval in Theorem~\ref{thm:tailprice}.
\end{corollary}
\begin{proof}
We need $4m+1\ge3u$ for the first power term and $2m+1\ge3u$ for the second. Round up in each case. If we want an error tending to zero, we can instead take
\[
 m=\left\lfloor\frac32\left\lceil\log_2(K^3)\right\rceil\right\rfloor .
\]
The error in either direction is then at most $1/K+1/\log X$. Thus $O(\log\log\log X)$ readings suffice for error $o(M)$, compared with $O(\log\log X)$ for the exact inversion in Section~\ref{sec:cycle}. \proofref{moment-turn-price}
\end{proof}

The missing estimate can be quite small. For instance take $b=10$ and $m=m_+$ at each $X$. A lower bound of $1/500$ on $A_{m,2m}/M$ on arbitrarily late intervals would leave $131/128000-1/\log X$ after the deduction. I have proved the deduction. I have no proof of the $1/500$.

\subsection{Can I get away with three sums?}\label{sec:three-grid}

I can replace a growing list of sums by three fixed sums if I want a sufficient condition for finding twins. I have not established the condition.

Take $z=Y^{1/8}$. A surviving neighbor $p+2$ can have at most seven prime factors. Give a prime six points and subtract one for a composite. Divide the total by $7M$. This gives the score $S$ of Section~\ref{sec:cycle} with $m=3$. Write $F_j=F(2\pi j/7)$. Then
\begin{equation}\label{eq:seven-score}
  S=\frac{6T-(R-T)}{7M}
   =\frac{2(F_1+F_2+F_3)}{7M},
  \qquad \frac{T}{M}-S=\frac{R}{7M}.
\end{equation}
The first expression tells me what I am measuring. The second gives me three sums I could try to estimate without counting the twins.

\begin{theorem}\label{thm:three-grid}
For all sufficiently large $X$,
\[
              \frac{T}{M}> S+0.62777845 .
\]
In particular $S\ge-0.62$ would give $T>0.00777845\,M$. If $S\ge-0.62777845$ for arbitrarily large $X$, there are infinitely many twin primes.
\end{theorem}
\begin{proof}
For fixed $k\ge5$ let $R_k$ count the survivors at $z=Y^{1/k}$. Denote the lower and upper linear sieve functions of Jurkat and Richert by $f$ and $F_{\rm lin}$ \cite{src20,src21}. I use
\begin{equation}\label{eq:linear-eight}
 \liminf_{X\to\infty}\frac{R_k}{M}\ \ge\ e^{-\gamma}k f(k/2).
\end{equation}
Here are the details about the endpoint. Fix $2/k<a<1/2$. Use lower Rosser weights of level $\lfloor X^a\rfloor+1$ on the odd primes through $z$. The divisibility condition $d\mid p+2$ specifies the reduced residue $-2\bmod d$. The weights have modulus at most one and vanish above $X^a$. Thus the total error is $o(M)$ by the Bombieri--Vinogradov estimate in Section~\ref{sec:rough}. The sieve parameter is the log of the level divided by $\log(z+1)$. It tends to $ak$. The dimension-one estimate for the product of the $1-g(q)$ gives a main term at least $P W(z)(f(ak)+o(1))$. Now $P W(z)/M\to k e^{-\gamma}$. Let $a$ increase to $1/2$ and use continuity of $f$. The argument requires no distribution estimate at $a=1/2$. \proofref{moment-linear}

For $2\le u\le4$, $uf(u)=2e^\gamma\log(u-1)$. At $k=8$ the right side of \eqref{eq:linear-eight} is $4\log3$. Divide by seven in \eqref{eq:seven-score} and use $4\log3/7>0.62777845$. \proofref{moment-three}
\end{proof}

\paragraph{Why three?}
For the complete odd grids $h=2m+1$, $k=h+1$, $m\ge2$, I get a limiting allowance
\[
             B_m=\frac{e^{-\gamma}k f(k/2)}{k-1}.
\]
It has a unique maximum at $m=3$. Indeed $B_2=4\log2/5$, and for $m\ge4$ we have $f(k/2)\le1$ and $B_m<0.565(10/9)<0.62777845$. For the numerical bound on $e^{-\gamma}$ I use $\gamma>H_{95}-\log96>0.571$ and six terms beyond the constant in the series for $\exp(0.571)$. This comparison fixes the normalization. The sums and the sets they range over change with $m$. A larger allowance need not make the corresponding estimate easier to prove. \proofref{moment-optimal}

\paragraph{What would I need from the third sum?}
Suppose I had lower bounds of $-0.73M$ for each of $F_1$ and $F_2$ on the same intervals. The calculator gives
\[
 \frac{F_3}{M}\ \ge\ -\frac{4.39444915}{2}+2(0.73)
                   =-0.737224575
\]
as a sufficient remaining condition. Three bounds of $-0.73M$ would give $T>0.002M$ on those intervals once $X$ is large. None of the three proposed bounds is an observation. For this three-term calculation I subtract the supplied lower bounds from the required total. The result is a requirement on the \emph{sum} of the missing terms. \proofref{moment-partial}

\subsection{Can I drop the first sum?}\label{sec:two-grid}

Yes. The problem with using just $F_2$ and $F_3$ is that some composite neighbors earn points. I can bound the number that do. In this section $C$ counts the surviving $p+2$ with four or five prime factors, repetitions included. The cutoff throughout is $Y^{1/8}$.

\begin{theorem}\label{thm:two-grid}
Put $y=F_2/M$ and $z'=F_3/M$. For all sufficiently large $X$,
\begin{equation}\label{eq:two-grid}
 \frac{C}{M}<1.3113,\qquad
 \frac{T}{M}>\max\left\{
 \frac{y-0.131521}{1.22252},\
 \frac{y+0.445z'+1.23445}{2.06845}\right\}.
\end{equation}
Consequently, a proof that $y+0.445z'\ge-1.23445$ for arbitrarily large $X$ would prove the twin prime conjecture.
\end{theorem}

The example in the preceding section used three hypothetical lower bounds of $-0.73$. Just the last two would give $T>0.08682M$. I could lower both to $-0.854$ and still get $T>0.000203M$. The estimates for $y$ and $z'$ have to hold together. I do not know that they do.

\begin{proof}
\emph{Which composites earn points?}
Write $r=\Omega(p+2)$ and give a survivor the score
\[
 h_w(r)=\cos(4\pi(r-1)/7)+w\cos(6\pi(r-1)/7).
\]
I chose $w=0.445$ to give neighbors with two factors and those with three nearly the same deduction. The entries are upper bounds for a single survivor.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
$r$ & $1$ & $2,3,6,7$ & $4,5$\\
\midrule
$h_0(r)$ & $1$ & $-0.22252$ & $0.62349$\\
$h_{0.445}(r)$ & $1.445$ & $-0.62345$ & $0.52447$\\
\bottomrule
\end{tabular}
\end{center}
For the rounding, $c=\cos(2\pi/7)$ is the root of $8c^3+4c^2-4c-1=0$ in $[1/2,1]$. The polynomial is increasing there. Substitution gives $0.6234898\le c\le0.62348981$. Use $2c^2-1$ and $4c^3-3c$ for the other two cosines.

Write $-a,b$ for the last two entries of a row. Adding that row gives
\[
 F_2+wF_3 \le (1+w+a)T-aR+(a+b)C.
\]
Substitute $R>4.39444915 M$ from \eqref{eq:linear-eight}. Given the bound on $C$, the allowance $4.39444915a-1.3113(a+b)$ exceeds $-0.131521$ in the first row and $1.23445$ in the second. This proves the assertions about $T$. \proofref{moment-clump-two}

\emph{How many composites can earn points?}
I first count the squarefree ones. Indeed, the number with a repeated factor is at most $Y\sum_{n>Y^{1/8}}n^{-2}=o(M)$. For $j=3,4$, let $\mathcal B_j$ consist of squarefree $m\le Y^{7/8}$ with $j$ prime factors, each exceeding $Y^{1/8}$. Let $D_m$ count primes $q$ with $X+2<mq\le Y$ and $mq-2$ prime. I allow any such $q$, including small ones. Set
\[
 u_m=1-\frac{\log m}{\log X},\qquad
 V_j=\sum_{m\in\mathcal B_j}\frac1m.
\]
I claim that, eventually, for each $j$,
\begin{equation}\label{eq:clump-switch}
 \sum_{m\in\mathcal B_j}u_mD_m
       \le 4.0001\,M V_j + 10^{-6}M .
\end{equation}

Use Chen's switch \cite{src52,src24} as in Section~\ref{sec:signed}. Here the balanced range is $[(4X)^{1/9},(4X)^{8/9}]$. It contains both sets $\mathcal B_j$ for large $X$. Apply the upper sieve to $mq-2$ at prime cutoff $X^{0.249999}$ and level $\lfloor X^{0.499998}\rfloor+1$. Deleting the primes dividing $m$ costs at most a factor of $1.000001$ eventually, since there are at most four and they all exceed $Y^{1/8}$. Thus the upper sieve density is at most $4.00004(2C_2)/\log X$.

The mean value estimate \cite{src40,src21} applies to any subset of these $m$. Use the subset where $D_m$ exceeds the density times the number of eligible primes $q$ before sieving. The sum of the positive errors is then at most $10^{-6}M$ eventually. This pays for weighting the errors by any $0\le u_m\le1$. The prime number theorem bounds the number of eligible $q$ by $1.000005 X/(m\log(X/m))$ uniformly. Multiplication by $u_m$ cancels the varying logarithm in the denominator, giving \eqref{eq:clump-switch}. \proofref{moment-clump-switch}

Each squarefree $n=p+2$ counted by $C$ with $j+1$ factors occurs once for each choice of $q\mid n$ prime, with $m=n/q\in\mathcal B_j$. These occurrences have total weight
\[
 \sum_{\substack{q\mid n\\q\ {\rm prime}}}u_{n/q}
       =j+1-j\frac{\log n}{\log X}\ge 0.99996
\]
eventually, since $\log Y/\log X\to1$. The same pair $(m,q)$ cannot represent two different $p$. \proofref{moment-clump-weight}

\emph{The finite calculation.}
In units of $\log Y/800$, each factor has size greater than 100. For an integer $s\ge0$ use the interval $(100+s,101+s]$. If $x=100+s$, the sum of $1/q$ over primes in this interval of log sizes tends to $\log((x+1)/x)$ by Mertens' theorem \cite{src21}. This limit is at most $(2x+1)/(2x(x+1))$, by using $e^t\ge1+t+t^2/2$ at the latter value. With $D=10^9$, put
\[
 b_s=\left\lfloor\frac{D(2x+1)}{2x(x+1)}\right\rfloor+1,\qquad
 A_0(n)=1,\qquad A_{j+1}(n)=\sum_{s<n}b_s A_j(n-s).
\]
For all sufficiently large $X$ the reciprocal sums for all 400 intervals are at most $b_s/D$ simultaneously. Products of $j$ factors of total size at most $100j+n$ have interval indices summing to less than $n$. Count the $j!$ orderings of each squarefree product and allow repetitions in the upper sum. It follows that
\[
 V_3\le\frac{A_3(400)}{6D^3}\le0.300704,\qquad
 V_4\le\frac{A_4(300)}{24D^4}\le0.027083.
\]
This step accounts for every allowed product. \proofref{moment-clump-volume}

I used two integer powers to check these constants. For $B=10^{40}$, raise $\sum_{s<n}b_s B^s$ to the $j$th power. Take the remainder modulo $B^n$, then modulo $B-1$. The first operation discards degrees $n$ and higher. The second adds the remaining coefficients. Their sum is less than $B-1$ since even $(\sum_{s<n}b_s)^j<B-1$ in each case. Thus no carry changes the answer. This is a finite calculation of constants valid for all sufficiently large $X$. Combining the last display with \eqref{eq:clump-switch} gives
\[
 \frac{C}{M}\le\frac{4.0001(0.300704+0.027083)+2\cdot10^{-6}}{0.99996}
              +10^{-6}<1.3113
\]
eventually, where the last $10^{-6}$ covers the repeated factors. \proofref{moment-clump-encode}
\end{proof}

\paragraph{What did this settle about the original three sums?}
At least one of $F_1/M$ and $F_3/M$ exceeds $-0.6191$ for every sufficiently large $X$. Indeed the same cosine calculation gives
\[
 0.6431F_1+0.3569F_3\ge0.07941R-0.738241C>-0.6191M.
\]
Which sum is larger can depend on $X$. \proofref{moment-clump-combo}
By \eqref{eq:seven-score}, it would suffice to show
$0.3569F_1+F_2+0.6431F_3\ge-1.578124575M$
on arbitrarily late intervals. This also follows if $F_2$ and the smaller of $F_1,F_3$ are each at least $-0.789M$ there. Equation~\eqref{eq:two-grid} dispenses with $F_1$ altogether. \proofref{moment-clump-remain}

\subsection{How few hits would suffice?}\label{sec:slide}

The pair $(2381,2383)$ consists of two primes. The pair $(2399,2401)$ does not, since $2401=7^4$. I would like to give the same credit to both pairs. How can I tell when at least one point has to come from a twin pair?

Use the first applicable line for each prime $p$ and count prime factors with repetition. Is the following inequality true for arbitrarily large integers $X$?
\begin{equation}\label{eq:slide-sum}
\sum_{\substack{X<p\le2X\\p\ {\rm prime}}}
\left\{\begin{array}{r@{\quad}l}
 0 & \text{if }p+2\text{ has a prime factor }\le (2X+2)^{\textstyle 1/(4+1/\sqrt[4]{\log X})}\\[12pt]
 1-\dfrac{0.0556}{\sqrt{\log X}} & \text{otherwise, for one or four prime factors of }p+2\\[12pt]
 -\dfrac{0.0556}{\sqrt{\log X}} & \text{otherwise, for two or three prime factors of }p+2
\end{array}\right.
\ \ge 0
\end{equation}
For $X=2000$ the cutoff is about $6.0634$. Both pairs above earn a point, less a deduction of about $0.02017$. The pair $(2393,2395)$ contributes zero since $5\mid2395$. The pair $(2411,2413)$ incurs only the deduction since $2413=19\cdot127$.

I can prove that for all sufficiently large $X$ the sum is strictly less than the number of twin pairs starting in $(X,2X]$. Thus even equality in \eqref{eq:slide-sum} would force a twin pair in such an interval. I have yet to prove \eqref{eq:slide-sum} for arbitrarily large $X$. \proofref{moment-shape-formula}

\paragraph{Which other cutoffs work?}
Take $X<p\le2X$ with $p$ prime. Put $Y=2X+2$, $L=\log X$ and
\[
       z=Y^{1/(4+a)},\qquad 0<a=a(X)\le1,\qquad a^3L\longrightarrow\infty.
\]
Keep $p+2$ if every prime factor exceeds $z$. Let $R$ count the survivors. Five factors would have product greater than $Y$. Among the four remaining possibilities, give one point for one or four prime factors and zero for two or three. Count repeated factors. Equivalently, a hit has $\Omega(p+2)\equiv1\bmod 3$. Write $H$ for the number of hits and $C$ for the number of survivors with four factors. Every twin survives for $X\ge4$, so
\begin{equation}\label{eq:slide-id}
                          H=T+C.
\end{equation}
For fixed $a$, the proof of \eqref{eq:linear-eight} applies to the real exponent $4+a$ and gives $\liminf R/M\ge4\log(1+a/2)$. I also need to know what happens as $a$ tends to zero. \proofref{moment-slide-fixed}

\begin{theorem}\label{thm:slide}
Fix any function $a$ as above and any $\eta>0$. For all sufficiently large $X$,
\begin{equation}\label{eq:slide}
  \frac{R}{M}>4\log(1+a/2)-\eta a,\qquad
  \frac{C}{M}<0.11112\,a^3.
\end{equation}
If $a\to0$, then for each fixed $c>0.05556$ we eventually have
\begin{equation}\label{eq:slide-rate}
         \frac HR-ca^2<\frac TR\le\frac HR .
\end{equation}
\end{theorem}

Here is the connection with \eqref{eq:slide-sum}. Take $a=L^{-1/4}$. For $X\ge4$ the sum on the left is exactly $H-0.0556R/\sqrt L$. Since $R>0$ eventually, the outstanding estimate is
\begin{equation}\label{eq:slide-open}
                 \frac HR\ge\frac{0.0556}{\sqrt L}
          \qquad\text{for arbitrarily large }X .
\end{equation}
The right side goes to zero. The population on the left changes with $X$. I used $0.0556$ because \eqref{eq:slide-rate} allows any fixed coefficient greater than $0.05556$.

\begin{proof}
\emph{How many survive?}
Put $k=4+a$. Fix $0<\delta\le1/100$. I use lower Rosser weights at level
\[
 D=\lfloor X^{1/2-\delta a/10}\rfloor+1,\qquad s=\log D/\log(z+1).
\]
The weights are supported on $d<D$. For every fixed $B\ge0$ we have $a\sqrt L\to\infty$, so $B\log\log(4X)\le(\delta a/10)\log(4X)$ eventually. Thus the support lies within $(4X)^{1/2}/\log^B(4X)$. Also
\[
 2+(1/2-\delta)a\le s\le k/2.
\]
Indeed $L\le k\log(z+1)\le L+10+a$, and the difference between $\log D$ and $(1/2-\delta a/10)L$ is between zero and one. The inequalities follow once $\delta a L\ge100$. The correction of order $(\log D)^{-1/3}$ is $o(a)$ by the condition on $a^3L$. \proofref{moment-slide-support}

The dimension-one lower sieve \cite{src20,src21} and the distribution estimate used in Section~\ref{sec:rough} now give
\[
 R\ge P W(z)\{f(s)-e^\gamma\delta a\}-\delta a M,\qquad
 \frac{P W(z)}{kM}\longrightarrow e^{-\gamma}.
\]
Here $P$ counts the primes in the interval. For the error, use Bombieri--Vinogradov with the sum of errors $o(M/L)$. For the limit use $W(z)\log z\to 2C_2 e^{-\gamma}$ and $k\log z=\log Y$. \proofref{moment-slide-sieve}

Set $G=4\log(1+a/2)$. Since $s-1\ge1$ and $s\le k/2$,
\[
 \log(s-1)\ge\log(1+a/2)-\delta a,\qquad
 k\{f(s)-e^\gamma\delta a\}\ge e^\gamma(G-9\delta a).
\]
The second inequality uses $sf(s)=2e^\gamma\log(s-1)$ and $k\le5$. As $1.62186a<G\le2a$, we get
\[
 R/M\ge(1-\delta)(G-9\delta a)-\delta a\ge G-12\delta a.
\]
Choose $12\delta<\eta$.

\emph{Why a cube?}
Suppose $p+2$ is a product of four distinct primes. Set one of them aside and call the product of the other three $m$. For each of the three primes $q_i\mid m$ put
\[
    t_i=k\frac{\log q_i}{\log Y}-1.
\]
All three $t_i$ are positive. The fourth prime exceeds $z$, so $m\le Y^{(3+a)/k}$ and $t_1+t_2+t_3\le a$. The volume of this simplex is $a^3/6$. Each unordered triple has six orders. This suggests $a^3/36$ as an upper bound for the sum of $1/m$. Here are the rounding and error allowances. \proofref{moment-slide-region}

Put $v=\lceil10^6/a\rceil$, $N=1000002$ and $U=\lfloor Y^{8/k}/4\rfloor$. I use the eighth-root intervals of Section~\ref{sec:two-grid} at $Y'=2U+2$. We have $Y^{8/k}/2\le Y'\le Y^{8/k}$ eventually. Hence $z\ge(Y')^{1/8}$. Also
\[
 Y^{(3+a)/k}\le(Y')^{3/8+N/(8v)},
\]
since $N/v-a\ge a/1000001$ and $a\log Y\to\infty$. A prime $q$ in interval $i$ has $8v\log q/\log Y'-v\in(i,i+1]$. The three nonnegative indices sum to less than $N$. By Mertens' reciprocal prime estimate \cite{src21} the sum of $1/q$ over any one of these intervals is at most
\[
 \frac{1}{v+i}+O(1/\log Y')\le\frac{w}{1+ti},
 \qquad t=\frac{a}{10^6},\qquad w=t+\frac{a}{10^{12}} .
\]
Indeed $1/(v+i)\le t/(1+ti)$. The error is uniform since every endpoint is at least $(Y')^{1/8}$. Eventually the error is at most $a/(3\cdot10^{12})$ since $a\log Y'\to\infty$, and $1+ti\le3$ for $0\le i<N$. \proofref{moment-slide-uniform}

\emph{How much do I lose by using the same bound for every interval?}
Using $w$ in all three positions costs me the same for a large prime as for a small one. I can keep the three denominators. Sum over ordered triples of nonnegative integers $i,j,\ell$ with $i+j+\ell<N$. Put
\[
 A=(1+ti)(1+tj)(1+t\ell),\qquad
 D_0=\binom{N+2}{3},\qquad
 U_1=\sum(A-1),\qquad U_2=\sum A(A-1).
\]
There are $D_0$ triples. Since $1\le A\le27$ and some $A>1$, we have $U_2\ge U_1>0$. For every real $b$,
\[
 1-2b(A-1)+b^2 A(A-1)-\frac1A
       =\frac{A-1}{A}(1-bA)^2\ge0 .
\]
Use $b=U_1/U_2$ to minimize the sum of the quadratic upper bounds. Thus
\[
 \sum\frac1A\le D_0 F(a),\qquad
 F(a)=1-\frac{U_1^2}{D_0 U_2},\qquad
 \frac1{27}\le F(a)<1.
\]
The lower bound follows from $1/A\ge1/27$. Dividing by six for the orders of the three distinct primes gives
\[
 \sum_m\frac1m\le\frac{w^3}{6}\sum\frac1A
   \le\frac{w^3D_0}{6}F(a)\le0.02777812\,a^3 F(a).
\]
This bounds the full sum over the squarefree products in the stated region.
\proofref{moment-shape-saving} \proofref{moment-shape-weight}

\emph{Do I have to evaluate all $166\,668\,166\,671\,000\,004$ terms?}
I need just seven binomial coefficients. Write $[z^d]$ for the coefficient of $z^d$ and put
\[
 P(x,y)=\sum_{d=0}^6 \binom{N+2}{d+3}
                    [z^d](1+xz+yz^2)^3 .
\]
For nonnegative integers $u,v',s$ the sum of
$\binom iu\binom j{v'}\binom\ell s$ over the triples is
$\binom{N+2}{u+v'+s+3}$. To see this, multiply the three series
$\sum_{i\ge0}\binom iu z^i=z^u/(1-z)^{u+1}$ with the respective indices, include $1/(1-z)$ for the slack and take $[z^{N-1}]$.
Since $i^2=i+2\binom i2$,
\[
 \sum A=P(t,0),\qquad
 \sum A^2=P(2t+t^2,2t^2).
\]
Subtract $D_0$ from the first sum to get $U_1$, and the first sum from the second to get $U_2$. \proofref{moment-shape-moment}

Use the weights $u_m$ of \eqref{eq:clump-switch}. The mean value estimate \cite{src40,src21} bounds the total positive error on these rows by $O(X/L^3)=o(a^3M)$. Each squarefree four-factor survivor contributes at least $0.99996$ eventually. The number with a repeated factor is $o(a^3M)$ by the square divisor bound. Allow $10^{-9}a^3 M$ for each error. Using $F(a)\ge1/27$ gives \proofref{moment-slide-cost}
\begin{equation}\label{eq:slide-shape}
 \frac C M\le
   \left(\frac{4.0001(0.02777812)F(a)+10^{-9}}{0.99996}+10^{-9}\right)a^3
   <0.11112\,a^3 F(a).
\end{equation}
Dropping $F(a)$ gives the second inequality in \eqref{eq:slide}.

Finally, $G/a\to2$ as $a\to0$. The first inequality of \eqref{eq:slide} gives $\liminf R/(aM)\ge2$ in this case. Divide the second by $R/M$ and use \eqref{eq:slide-id}. This proves \eqref{eq:slide-rate}.
\end{proof}

\paragraph{What would the estimate buy?}
Take $a=L^{-r}$, $0<r<1/3$. If $H/R\ge c L^{-2r}$, $c>0.05556$, then on the same sufficiently large intervals
\[
             T>b M L^{-3r}\qquad (b<2c-0.11112\text{ fixed}).
\]
For \eqref{eq:slide-open} we can take $b=0.0000799$. Conversely, if there are only finitely many twins, $H/R<c L^{-2r}$ eventually for each such $c$. This gives a sufficient test. I have no converse giving this rate from the conjecture. \proofref{moment-slide-power}

\paragraph{What does the calculator evaluate?}
For fixed $a$ I use rational arithmetic. Put $y=a/(4+a)$ and
\[
 B(a)=\max\left\{1.62186a,\;
      8\sum_{j=0}^4\frac{y^{2j+1}}{2j+1}-10^{-7}a\right\}.
\]
The sum truncates the series for $G$. Both entries are eventual lower bounds for $R/M$, using $4\log(3/2)>1.6218601$ and concavity for the first. Using the same bound $w$ on every interval gives $T/M>hB(a)-0.11112\,a^3$ whenever $0\le h\le H/R$. \proofref{moment-slide-sheet} Retaining the denominators gives
\begin{equation}\label{eq:slide-calculator}
             \frac T M>hB(a)-0.11112\,a^3 F(a).
\end{equation}
The sufficient rate is $0.11112\,a^3 F(a)/B(a)$. Equality suffices by strictness. Within each row the two bounds use the same survivors. I round the sufficient rates up. \proofref{moment-shape-prices}

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Cutoff & Uniform bound & With $F(a)$ & Trial rate & Implied $T/M$\\
\midrule
$Y^{1/5}$ & $6.852\%$ & $3.71943\%$ & $4\%$ & $>0.00455$\\
$Y^{100/401}$ & $5.56988$ ppm & $5.52836$ ppm & $6$ ppm & $>9.409\cdot10^{-9}$\\
\bottomrule
\end{tabular*}
\end{center}

Here ppm means hits per million survivors. The first row uses $a=1$, the second $a=0.01$. In the first row the required rate falls by more than $45.7\%$ since $F(1)<0.5428709$. In the second it falls by less than $1\%$. Both twin-count conclusions require the trial rate on the same sufficiently large intervals. I have no proof that either rate holds arbitrarily far out.
\subsection{How slowly can the number of sums grow?}\label{sec:ladder}

The constant in Theorem~\ref{thm:circle} persists if I let $m$ grow arbitrarily slowly. To see why, I need control of the error when $k$ is much smaller than $\log\log X$. I use the Brun--Hooley idea of treating the primes in bands \cite[Sections 2 and 3]{src58}. The point of giving the constants is that I can also use the calculation at fixed $k$.

\begin{theorem}\label{thm:ladder}
Put $\beta=2.001$, $\ell=0.694$ and
\[
     D_r=\frac{\beta\,\ell^r}{r!}\,
         \frac{1}{1-\beta^2\ell/(r+1)}.
\]
For every $\epsilon>0$ and all sufficiently large $X$, simultaneously for integers $r\ge2$ and $25(r+1)\le6k$,
\begin{equation}\label{eq:band-price}
    |R_k-PW(Y^{1/k})|\le\epsilon M+D_r PW(Y^{1/k}).
\end{equation}
\end{theorem}

\begin{proof}
Write $P_k$ for the odd primes through $z_k=Y^{1/k}$, $Q_k$ for their product and $V_k=V(P_k)$. For a set $A$ of odd squarefree $d\le D$ coprime to $Q_k$, put
\[
 \begin{aligned}
 n_k(d)&=\#\{p\in\mathcal R_k:d\mid p+2\},& b_k(d)&=\frac{PV_k}{\varphi(d)},\\
 L_k(A)&=\sum_{d\in A}|n_k(d)-b_k(d)|,& B_k(A)&=\sum_{d\in A} b_k(d).
 \end{aligned}
\]
Here $\mathcal R_k$ is the set counted by $R_k$. It is useful to allow the choice of $A$ to depend on the errors. I will prove
\[
 L_k(A)\le\epsilon M+D_r B_k(A)
 \quad\text{if}\quad D z_k^{2(r+1)}\le X^{0.485}.
\]
Taking $D=1$, $A=\{1\}$ proves the theorem since $2(r+1)/k\le0.48$ and $\log Y/\log X\to1$. \proofref{moment-ladder}

\emph{One band.} Go from $k$ to $2k$. Put $H=P_k\setminus P_{2k}$ and $e_j=\sum_{J\subseteq H,\,|J|=j}\prod_{q\in J}g(q)$. Form $A'$ by multiplying each $d\in A$ by a product $f$ of at most $r$ distinct primes of $H$, allowing $f=1$. Then
\begin{equation}\label{eq:once}
 L_k(A)\le L_{2k}(A')+B_{2k}(A)e_r .
\end{equation}
To check the coefficient of $e_r$, hold $d$ fixed. At order $t$ the alternating sum for $n_k(d)$ using $n_{2k}(df)$ is an upper bound for even $t$ and a lower bound for odd $t$. This follows by applying the binomial identity for the partial sum to each neighbor. The same inequalities hold for $b_k(d)$ by inclusion and exclusion with independent probabilities $g(q)$. The two model sums at orders $r-1$ and $r$ differ in absolute value by $b_{2k}(d)e_r$. Pick the upper sum if the observed count is above its model and the lower sum otherwise. The distance from that model sum to $b_k(d)$ is at most the width of this one bracket. \proofref{moment-ladder-sign}

No two pairs $(d,f)$ give the same modulus. In fact $\gcd(df,Q_k)=f$. Summing thus proves \eqref{eq:once}, with no multiplier on the inherited errors. Also
\[
 B_{2k}(A)=\frac{B_k(A)}{V(H)},\qquad
 B_{2k}(A')\le B_{2k}(A)\prod_{q\in H}(1+g(q))
              \le \frac{B_k(A)}{V(H)^2}.
\]
In $(\sum_{q\in H}g(q))^r$ the terms on distinct primes contribute $r!e_r$. The sum before exponentiation is at most $\log(1/V(H))$. \proofref{moment-ladder-band}

\emph{Iteration.} Let $w=2\lfloor4\log\log X\rfloor+4$ and stop as soon as $k\ge128w$. Before stopping $1/V(H)\le\beta$ uniformly for large $X$, since $W(z)\log z$ has a positive limit and $Y^{1/(256w)}\to\infty$. Thus $e_r\le\ell^r/r!$ since $\log\beta<\ell$. Replace $(k,r,D)$ by $(2k,r+1,D\lfloor z_k\rfloor^r)$. The condition on $D$ survives because
\[
                z_k^r z_{2k}^{2(r+2)}=z_k^{2(r+1)}.
\]
At the last step use the bounded divisor test of Section~\ref{sec:tailprice} with coefficients the signs of the errors on $A$ and zero elsewhere. In that calculation truncate at $\lfloor15w/32\rfloor$, with the actual cutoff $z_k$. The largest modulus is at most $X^{0.485+0.49/128}\le X^{0.49}$, since $z_w^{\lfloor15w/32\rfloor+1}\le X^{0.49}$ eventually. This gives $L_k(A)\le\epsilon M$ there. Working backwards now costs at most $D_rB_k(A)$ in total, since
\[
         \beta\ell^r/r!+\beta^2D_{r+1}\le D_r .
\]
The last inequality follows by replacing $r+2$ by $r+1$ in the denominator of the correction at the next order. \proofref{moment-ladder-rate}
\end{proof}

\begin{corollary}
Let $m=m(X)$ tend to infinity at any rate with $2m+2\le256w$ eventually. Use $k=2m+2$, $h=k-1$ and the corresponding $S$. Then $T/M-S\to e^{-\gamma}$.
\end{corollary}
\begin{proof}
Choose $r=\lfloor6k/25\rfloor-1$. Then $D_r\to0$. Divide \eqref{eq:band-price} by $hM$. We have $z_k\to\infty$, $k/h\to1$ and $PW(z_k)/(hM)\to e^{-\gamma}$. Apply the exact identity of Theorem~\ref{thm:circle}. \proofref{moment-ladder-limit}
\end{proof}

At $m=12$ I get $k=26$, $r=5$, $D_5<0.005001$. Thus $T/M>S+0.5809$ eventually. The calculator compares $0.5614k(1-D_r)$, when $r\ge2$ and $D_r<1$, with a second lower bound for $R_k/M$. For $k=6$ that bound is $2.77258872$. For $k\ge8$ it is $4.39444915+0.5614(k-8)$, obtained by integrating $(uf(u))'=F_{\rm lin}(u-1)\ge1$ from 4 to $k/2$. It takes the larger guaranteed value and divides by $h$. This explains the twelve-sum example and the different choice of estimate for three sums.

\section{How many integers do we need to start with?}\label{sec:marks}

A different part of the calculator works backwards from a theorem about tuples. Suppose we have a theorem guaranteeing two prime hits among 34 shifts. For the tuple sieve we want, for each prime $q$, a residue for the translation that keeps all marked positions coprime to $q$. A finite set $H$ is \emph{admissible} if for each prime $q$ there is at least one residue modulo $q$ missing from $H$. Only primes at most $|H|$ need checking.

Following Araujo \cite{src26}, let $A(k)$ be the least $m$ such that every set of $m$ distinct integers contains an admissible $k$-element subset. Translation preserves this property, so we can take the integers to be nonnegative as in the Lean code. Araujo \cite[Proposition 12]{src26} gives $A(38)\le211$ and $A(50)\le297$. Ahmad \cite{src6} lowers the second bound to 295. I used Ahmad's method for 34 and 38. For 50 I allowed three simultaneous omissions and gave different weights to different moduli.

\begin{theorem}\label{thm:selection}
$167\le A(34)\le181$, $A(38)\le207$ and $A(50)\le291$.
\end{theorem}
\begin{proof}
For the upper bound, let $m$ entries remain and put $b_q=\lfloor m/q\rfloor$. Omitting a least populated class modulo $q$ costs at most $b_q$ entries. The gain comes from deciding which primes to use together \emph{after} looking at the surviving entries.

Here is Ahmad's overlap observation \cite[Lemma 4]{src6}. Set
\[
 v_q=b_q\big((b_q+1)q-m\big).
\]
If $\sum_{q\in J} v_q>m$ for a set of at least two primes, we can omit one class at each of two distinct primes $q,r\in J$ at a combined cost of at most $b_q+b_r-1$. If one class has fewer than $b_q$ entries we are done. Otherwise each $q$ has at least $(b_q+1)q-m$ classes of size $b_q$. Counting their members forces a common entry for two primes.

Start at 181. Omit classes at $2,3,7,5,11$, in that order. We can keep $91,61,53,43,40$ entries, discarding any surplus at each step. At 40 use $J=\{17,23,29\}$. The test is $22+6+18>40$.
\begin{itemize}
\item If 17 and one other prime are used, 38 remain. Omit classes at 13 and 19 to leave 36 and 35. Use the remaining prime from $J$ together with 31. The sum of their $v$'s is at least $11+27>35$, leaving 34.
\item If 23 and 29 are used, 39 remain. Use 17 and 31 together since $24+23>39$. This leaves 37. Using 13 and 19 then leaves 35 and 34.
\end{itemize}
All primes through 31 have been handled. The search for this short decision tree follows the deletion methods of Ahmad and Araujo \cite{src6,src26}. Our evaluation with only one prime at a time gives 187. Section~\ref{sec:repeat} describes that comparison. For 38 the same recursion gives the certificate \texttt{Selection38}. At a node with primes $U$ left, try a single omission for each $p\in U$, then sets $J\subseteq U$ with $\sum_{p\in J}v_p>m$. For each unordered pair in $J$ the certificate supplies a child requiring at most $m+1-b_p-b_q$ entries for the remaining primes. The leaves require only $k$ entries. Lean checks all branches, even when a pair could not have occurred. \proofref{sizes}

For 50 the proof uses a weighted version of the overlap test. Call an entry light at $p$ if its class has at most $b_p$ entries. At the new steps we first check that a class smaller than $b_p$ would by itself suffice as the next deletion. We may therefore suppose that at least $v_p$ entries are light at $p$. Give such an entry weight $w_p$. If
\[
               \sum_p w_p v_p>2m ,
\]
one entry has weight greater than two. Take an inclusion-minimal set $J$ of contributing moduli of weight greater than two at that entry. Since all their classes contain the entry, deleting them together costs at most
\[
                 1+\sum_{p\in J}(b_p-1).
\]
All the weights used are 1 or 2, so $J$ is a pair or a triple. We check the remaining problem for every such $J$.

The first six single deletions, at $2,3,11,7,5,13$, leave $146,98,90,78,63,59$ of the original 291 entries. The pair test at $17,23,37$ branches three ways. Here is one branch. Delete at 17 and 23, then at 19, leaving 53. The moduli left are $29,31,37,41,43,47$. Give the first two weight 2, the next three weight 1 and the last weight 0. Their contribution is at least
\[
             2(5+9)+21+29+33=111>106.
\]
Thus we can deal with either a pair involving 29 or 31, or the triple $37,41,43$, at a cost of just one entry. The complete certificate \texttt{Weighted50} checks the smaller-class alternatives and all remaining branches, using only integer arithmetic after the general omission lemmas. \proofref{overlap}

For the lower bound I give the entire counterexample in compressed form. Put $P=3\cdot5\cdots31=100280245065$, the product over the odd primes through 31. For $0\le i<83$ choose $0\le v_i<P$ congruent to $i$ modulo 3 and 5. Its other residues are column $i$ below, counting from zero and using base-31 digits with $\mathtt{a}=10,\ldots,\mathtt{u}=30$.
{\small\begin{verbatim}
 7 36666543343652200135612420115365323300064236053041134112461411204221505040524552456
11 9576a76629a0a26393115043114105220783a7547821467642148a70183256985a5940420508a893933
13 bb3465c8c95900180a7b0a934cc38a2966291248781a564bb38342030c5247791b567716524aa03c121
17 656b30289bbe8a94g02e851e837a04d42cga06da5b39559cg0gfd17764face47fd32312b98cecfd6117
19 fbg073h352a4i2id1h8h51h66035404cde12gb7afc7f8959ig0e2a4i98de38a19136b57406fbd6ccg2e
23 8cej0127h4e6255l19f8418b1085m2gamkjkagiai3c29b9736lihcbff940h3aelgmddd354cb7kd67j06
29 erjl6fcpgadib20mkh9333om5478connfks1dqa178i75qlkgmnjjl462oibaghe08sfc2r4h5d01e996pb
31 u3chgaildtn1nc6ob3c091ik588u47q5e1r7pe6a957shsje2obk649b2ftif8gmm0d0ldh4pgj3a2qkfrj
\end{verbatim}
}
The 166 integers are $v_i+(2i+e)P$ for $e=0,1$. They have distinct quotients upon division by $P$. Every admissible set lies in a single parity class. Each column supplies exactly one entry of each parity, with identical residues at every odd prime through 31. This is the parity doubling in \cite[Appendix A.1]{src26}.

Start with all 83 columns. In increasing order of the odd primes through 31 try each possible missing residue and delete the columns with that residue. Return as soon as 33 or fewer columns remain. Fail if more than 33 remain after the last prime. The numbers of calls by depth, including the initial call and the early returns, are
\[
 1,\ 3,\ 15,\ 105,\ 1155,\ 12623,\ 20128,\ 7372,\ 1840,\ 464,\ 155 .
\]
None fails. Any admissible 34 columns could have been kept by following their missing residues, so none exists. The Lean calculation tests the original integers, including both parities. \proofref{selection}
\end{proof}

The lower bound is about extracting an admissible set. An inadmissible set may still contain two integers whose difference occurs infinitely often between consecutive primes.

\subsection{Diameter is a different constraint}

Among admissible 34-element sets the minimum diameter is 156. Requiring all differences to be divisible by 6 raises the minimum to 324. The first witness below is Song and Yue's \cite[Corollary 3.1118]{src5}. In the second line multiply each coordinate by 6.
\begin{description}
\item[Width 156.] 0, 2, 6, 12, 14, 20, 24, 30, 32, 42, 44, 54, 56, 62, 66, 72, 74, 80, 84, 90, 96, 102, 104, 110, 116, 122, 126, 132, 140, 144, 146, 150, 152, 156.
\item[Width 324.] 0, 2, 4, 5, 7, 9, 10, 12, 15, 17, 18, 19, 22, 23, 24, 28, 29, 30, 32, 33, 35, 37, 38, 39, 40, 42, 43, 44, 45, 49, 50, 52, 53, 54.
\end{description}
For minimality translate the first mark to zero. From $\{0,\ldots,155\}$ remove one nonzero residue at each prime through 13. Over all $5760$ choices at most 33 marks survive. For the second test divide by 6 first and start with $\{0,\ldots,53\}$. The primes $5,7,11,13,17$ give $46080$ choices and again at most 33 survivors. Both searches may stop a branch once it has at most 33 elements. \proofref{widths}

Thus even a perfect search for a narrower admissible 34-tuple cannot get a gap of 154 by diameter alone. This says nothing about the possibility of using the two hits more carefully.

\section{Consecutive primes and the price of using the wrong count}\label{sec:gap}

\subsection{How many sizes recur after a long gap?}

I pick $M$ as large as I like. Can you find a gap of exactly $d$ between consecutive primes immediately after a gap longer than $M$?

Write $p_i$ for the $i$th prime and $g_i=p_{i+1}-p_i$. A hit at a mark $h$ means $n+h$ is prime. Put
\[
 P_-=\{d\ge1:\ \text{for every }M\text{ there is an }i\ge2
                    \text{ with }g_{i-1}>M,\ g_i=d\},
 \qquad G(L)=|P_-\cap[1,L]|.
\]
We count each size once. Ahmad's Theorem 2 \cite{src6} gives $G(10^6)\ge\lfloor 10^6/294\rfloor=3401$. With 50 marks I get 3509. Counting which positions a greedy choice rules out twice gives the first 3472. Theorem~\ref{thm:paired} gets the other 37 by asking what we can do with two copies of the same marks.

\begin{corollary}\label{cor:ford}
For any nonnegative integers $N,L$ with $6N\le L+2$,
\[
                  2403N\le115345\bigl(1+G(L)\bigr).
\]
In particular $G(10^6)\ge3472$. For $q=1,2,6$, respectively, at least $\lfloor L/r\rfloor$ integers $d\in[1,L]$ satisfy $qd\in P_-$, with $r=290,145,97$.
\end{corollary}
\begin{proof}
\emph{Why the primes are consecutive.}
We need a difference of each admissible set $H$ of 50 nonnegative integers to belong to $P_-$. Ahmad \cite[Proposition 5 and Lemma 6]{src6} uses Ford's result on linear forms \cite[Lemma 2 and Appendix A]{src41}. For the Lean proof I use an intermediate step of the 50-shift sieve \cite{src46,src47,src48,src49} that retains the residue of the translate.

Translate $H$ by $M$, calling the result $S$, and put $D=\max S$. Assign each unmarked $j\in[0,D]$ a different prime $p_j>D$. Set $t=\lfloor\log\log\log x\rfloor$ and $W_t=\prod_{p\le t}p$. For all sufficiently large integers $x$, choose $c\bmod W_t$ with $c+j\equiv0\bmod p_j$ for each assigned prime and $(c+h,W_t)=1$ at each mark $h\in S$. Indeed, $p_j$ cannot divide $h-j$. At the remaining primes use admissibility, then apply the Chinese remainder theorem.

For this fixed $S$ and all sufficiently large $x$, the sieve gives nonnegative weights $w(n)$ such that
\[
 \sum_{\substack{x<n\le2x\\n\equiv c\bmod W_t}}
 w(n)\bigl(\#\{h\in S:n+h\text{ is prime}\}-1\bigr)>0
\]
for every such $c$. This is the positivity assertion in \cite{src47}, using the proof of Bombieri--Vinogradov in \cite{src48,src49}. Take a translate with at least two hits. Every unmarked entry is composite since $n>p_j$ for all $j$. The first two hits are consecutive primes, and the prime before them is less than $n$. The first hit is at least $n+M$. As $M$ varies, one of the finitely many differences of $H$ must work for arbitrarily large $M$. \proofref{sieve50}

\emph{From 3401 to 3448.}
Skip the initial deletions in Theorem~\ref{thm:selection} for primes already dividing $q$. From $291,146,98$ nonnegative integers we can thus choose 50 whose multiples by $1,2,6$, respectively, are admissible. For $E=\{d\ge1:qd\in P_-\}$, any $r+1$ nonnegative integers therefore have a positive difference in $E$. Starting with $U=\varnothing$, repeatedly adjoin the least nonnegative integer outside $U+(E\cup\{0\})$. These choices increase and have no positive difference in $E$, so at most $r$ choices cover all nonnegative integers. Counting through $L$ gives $L+1\le r(1+|E\cap[1,L]|)$. Counting an interval $(b,b+L]$ in the difference set gives $r|E\cap(b,b+L]|\ge L-\max U$ by covering $(b+\max U,b+L]$. Taking $q=2$ and $L=500000$ gives 3448 sizes through a million. \proofref{ford}

\emph{From 3448 to 3471.}
For the original cutoff $L$ take $6N\le L+2$ and put
\[
 I=\{0,\ldots,3N-1\},\quad
 F=\{0\}\cup\{d\ge1:2d\le L,\ 2d\in P_-\},\quad T=|F|.
\]
On any subset of $I$ apply the same greedy rule with $F$. We say a chosen point $x$ covers $x+F$. On all of $I$ the rule selects at most 145 points, since $2(3N-1)\le L$. On any two residue classes modulo three it selects at most 97. Indeed, doubling these points supplies the omissions at both 2 and 3. Both limits apply to any set of points in $I$ with no positive difference in $F$.

If $N\le48T$ the claimed inequality follows. Otherwise covering $I$ requires all 145 choices. Deleting any one class leaves at most 97. Thus the three classes contain $49,48,48$ choices in some order. Write $F_i$ for the elements of $F$ congruent to $i$ modulo three. Counting representations in the three output classes gives the numbers $48T+|F_i|$ in some order. Each must be at least $N$. Consequently any translate of $F$ covers at most $49T-N$ points in any two classes. Covering those two classes gives $2N\le97(49T-N)$, or $99N\le4753T$. With $N=166667$ this gives $T\ge3472$. The artificial zero accounts for one of these sizes. \proofref{threeclasses}

\emph{From 3471 to 3472.}
Choose $r=1$ or $-1$ so that, writing $a=|F_0|$, $u=|F_r|$ and $v=|F_{-r}|$, we have $u\le v$. Run the rule on $Y=I\cap(3\mathbb Z)$ and $X=I\cap(r+3\mathbb Z)$ together. Let $b,c$ be the numbers chosen in $Y,X$, respectively. The first choice is zero. Then
\[
 b\ge1,\quad b+c\le97,\qquad
 N\le ba+cv,\quad N\le bu+ca,\quad N\le48T+u .
\]
Necessarily $c\ge49$. Otherwise if $a\le u$ then $ba+cv\le49a+48v\le48T$. If $a\ge u$ then $bu+ca\le49u+48a\le48T$. Either contradicts $N>48T$.

Suppose $b\ge2$. Increase $c$ to $97-b$ in the inequalities. Add $c$ copies of the first coverage inequality to $c-b$ copies of the second to eliminate $v$ via $T=a+u+v$. We get
\[
 (2c-b)N+(c^2-bc+b^2)u\le c^2T .
\]
Substitute $u\ge N-48T$. For $2\le b\le48$,
\begin{align*}
 c^2-48(2c-b)&=1+(b-2)(b-48)\le1,\\
 c^2-bc+b^2+2c-b&=2403+3(48-b)(50-b)\ge2403 .
\end{align*}
Hence $2403(N-48T)\le T$ as required.

It remains to rule out $b=1$. Let $S$ be the $c\le96$ choices in $X$, $z=\min S$, and $y=\min(Y\setminus F_0)$, which exists since $a<N$. We have
\[
 X\subseteq F_r\cup(S+F_0),\qquad Y\subseteq F_0\cup(S+F_{-r}).
\]
This time choose both $0$ and $y$ before filling in $X$. They rule out points in $F_r$ and $y+F_r$. They can also rule out earlier points
\[
 K=\{x\in X\setminus F_r:x\le y,\ y-x\in F_{-r}\}.
\]
How much does this last exclusion cost? Every $x\in K$ satisfies $x\ge z$ by the cover of $X$. For $x>z$, the point $z+(y-x)$ belongs to $S+F_{-r}$ and is in $Y$ below $y$. By minimality of $y$ it is also in $F_0$. These points are distinct. Allowing one exception at $x=z$ gives
\[
 |K|\le1+|F_0\cap(S+F_{-r})|\le1+a+cv-N .
\]
The greedy rule can now add at most 95 points from the remainder of $X$, each covering at most $a$ points there. Together the estimates imply
\[
 2N\le 2u+1+96a+cv\le96T-94u+1 .
\]
This contradicts $N>48T$. Since $T\le 1+G(L)$, we obtain the claimed bound. At $N=166667$ and $L=10^6$ it gives $T\ge3473$. Subtract one for zero. \proofref{mirror50}
\end{proof}

\begin{theorem}\label{thm:paired}
For every nonnegative integer $L$,
\[
 G(L)\ \ge\ \left\lfloor\frac{(500L-376000)_+}{142529}\right\rfloor,
 \qquad G(10^6)\ge3509 ,
\]
where $x_+=\max(x,0)$.
\end{theorem}
\begin{proof}
\emph{What if a particular size is missing?}
Keep $I,F,T$ from Corollary~\ref{cor:ford} with $N=\lfloor(L+2)/6\rfloor$.
Suppose $G(L)<m$. Then $T\le m$. Put
\[
 R=\lfloor L/2\rfloor-141m,\qquad S=\lfloor L/2\rfloor-138m
\]
and suppose $R\ge0$. Take $t>0$ with $3\nmid t$. If $t\notin F$, I can use two copies of a set of marks, one shifted by $t$. How much does the extra copy cost?

Consider $3A$ and $3A+t$. A distance $d\in F$ between points from distinct indices of $A$ can come from only one separation of those indices, namely
\[
 \rho_t(d)=
 \begin{cases}
 d/3&3\mid d,\\
 (d+t)/3&3\mid d+t,\\
 |d-t|/3&3\mid d-t .
 \end{cases}
\]
The three cases are disjoint. Points from the same index have distance $t$. Thus I need only avoid $\rho_t(F)$ in $A$. This set contains zero and has at most $m$ members. Choose greedily. The first $j$ choices cover at most $jm$ positions, so I can take 48 indices through $47m$, the first 47 through $46m$.

If $p\mid t$, a class omitted by $3A$ modulo $p$ is also omitted by its copy. The following table gives the primes used for deletions before copying and the counts retained. After copying, delete at the remaining primes through 13 other than 2 and 3.
\[
\begin{array}{cclcc}
\text{condition}&\text{primes before copying}&\text{indices left}&
\text{marks used}&\text{marks left}\\ \hline
77\mid t,\ t\le R&7,11&42,39&78&63,59\\
455\mid t,\ t\le R&5,7,13&39,34,32&64&59\\
715\mid t,\ t\le R&5,11,13&39,36,34&68&59\\
385\mid t,\ t\le S&7,11,5&42,39,32&63&59
\end{array}
\]
In the last row at most one copied mark exceeds $\lfloor L/2\rfloor$, so 63 suffice. The two copies miss a class modulo three. The selection calculation in Theorem~\ref{thm:selection} takes 59 to 50 at the primes from 17 through 47. Doubling supplies the omission modulo two. We have 50 admissible marks through $L$ with no difference in $P_-$, a contradiction. Hence each $t$ in the table with $3\nmid t$ belongs to $F$.

\emph{How many sizes does this force?}
In either nonzero class modulo three, the number of positive multiples of $d$ through $x$, for $3\nmid d$, lies between
\[
 \ell_d(x)=\left\lfloor\frac{\lfloor x/d\rfloor+1}{3}\right\rfloor,\qquad
 h_d(x)=\left\lfloor\frac{\lfloor x/d\rfloor+2}{3}\right\rfloor.
\]
The first three lists have the same pairwise intersection, the multiples of 5005 through $R$. Overlap with the last list is confined to multiples of 385 through $R$. Thus each nonzero class of $F$ has at least
\[
 s_0=\bigl(\ell_{77}(R)+\ell_{455}(R)+\ell_{715}(R)+\ell_{385}(S)
              -2h_{5005}(R)-h_{385}(R)\bigr)_+
\]
members. Let $s$ be any integer lower bound for both nonzero class sizes, with $0\le3s\le m$. The cover in Corollary~\ref{cor:ford} fails if
\begin{align}
 96m+1&<2N+94s,\nonumber\\
 9025m&<188N+8839s,\label{eq:paired-test}\\
 2401m&<50N+2353s.\nonumber
\end{align}
Indeed, $u\ge s$. If $c\le48$, the smaller of $ba+cv$ and $bu+ca$ is at most $48T-47u$, by considering $a\le u$ and $a\ge u$ separately. If $b=1$, the two initial choices $0,y$ used above give $2N\le96T-94u+1$. Here $y$ exists since the first inequality gives $N>m$. Both cases violate that inequality. Otherwise $2\le b\le48$. Increasing $c$ to $97-b$ gives
\[
 (2c-b)N+(c^2-bc+b^2)s-c^2m\le0 .
\]
The left side is concave in $b$ since $3s\le m$. The last two inequalities in \eqref{eq:paired-test} make it positive at both endpoints.

At $L=10^6$, taking $m=3507$ gives $(N,R,S,s_0)=(166667,5513,16034,37)$. With $s=37$ the three right sides exceed the left sides by $139,9764,104$, respectively.

\emph{When do two exclusions cost just one position?}
Take $m=3509$. Then $R=5231$ and $S=15758$. Counting the distinct integers in the four lists, excluding multiples of three, gives 36 in class one and 38 in class two. We need 39 in each. For instance, the lists contain both 308 and 10780. If $t=5236$ were missing, both would rule out the same separation, since
\[
 \rho_{5236}(308)=(308+5236)/3=(10780-5236)/3=\rho_{5236}(10780).
\]
With at most 3508 exclusions the copy fits, since $141\cdot3508+5236=499864$.

Here are all four shifts we need. In each row the $k$ disjoint pairs have equal images within each pair under $\rho_t$. All the entries of the pairs are in the original lists.
\[
\begin{array}{rrl}
 t& k&\text{pairs}\\\hline
 5236&1&(308,10780)\\
 5467&2&(154,10780),\ (1001,11935)\\
 5621&3&(77,11165),\ (1078,12320),\ (1232,10010)\\
 5698&4&(539,11935),\ (616,10780),\ (1694,13090),\ (1771,9625)
\end{array}
\]
Each $t$ is a multiple of 77, and $141(3509-k)+t\le500000$. Thus each $t$ belongs to $F$ by the first row of the deletion table with at most $3509-k$ distinct separations. Three shifts are in class one and one is in class two. With $s=39$ the margins in \eqref{eq:paired-test} are now $135,9392,8$, all positive. \proofref{collisions50}

For the general bound take $m$ equal to the displayed floor in the theorem. We need only consider $m>0$. Then $500L\ge142529m+376000$, so $R\ge0$. Rounding the seven terms defining $s_0$ outwards gives
\[
 68R+13S\le15015s_0+69974,\qquad
 81L\le30030s_0+22764m+140029.
\]
Use $s=\min(\lfloor m/3\rfloor,s_0)$. Substitution of $N\ge(L-3)/6$ and the two lower bounds $(m-2)/3$ and $(81L-22764m-140029)/30030$ for the respective arguments of the minimum verifies \eqref{eq:paired-test}. In each case the difference is positive at $L=(142529m+376000)/500$ and increases with $L$. \proofref{paired50}
\end{proof}

\paragraph{Can we specify a divisor of the gap?}
For each integer $a\ge1$, some $6aj$ with $1\le j\le85$ belongs to $P_-$. Multiply an admissible set of 50 multiples of six of diameter 510 by $a$. Dilation preserves admissibility. Ahmad \cite[Theorem 3]{src6} gives the optimal diameter. I checked the upper and lower bounds in Lean. For the lower bound, subtract the smallest mark. A shorter pattern must fit in $\{0,6,\ldots,504\}$. For each choice of a nonzero omitted class at each of $5,7,11,13,17,19$ the remaining set has at most 49 members. This also shows exactly what the difference property alone implies. The set of positive integers excluding $6,12,\ldots,504$ meets the differences of every admissible set of 50, so for $a=1$ that property alone cannot replace 85 by 84. \proofref{sixgrid50}

\paragraph{Why change to 34 marks?}
Consider the set of positive multiples of 210. Translate any admissible set so that its marks are coprime to $210=2\cdot3\cdot5\cdot7$. Only 48 residue classes remain. Any 49 or more marks therefore have a positive difference divisible by 210. The multiples pass every such test, but only 4761 are at most a million. Thus the property that every admissible 50-element set has a difference in $P_-$ cannot by itself give 5596. This places no upper bound on $G(10^6)$. \proofref{barrier50}

\begin{corollary}\label{cor:oneprogression}
Using the weighted mean of Song and Yue \cite[Definitions 3.1092--3.1093 and 3.1097, Lemma 3.1115]{src5}, at least 5596 distinct elements of $P_-$ are at most $10^6$. For each positive integer $a$ some $6aj$ with $1\le j\le54$ belongs to $P_-$. The same input suffices for the five smoothness comparisons in \linkrow{E11}--\linkrow{E15} with $d\in P_-$.
\end{corollary}
\begin{proof}
Fix an admissible set $H$ of 34 marks. As above, translate by $M$, call the new set $S$, and let $D=\max S$. Write $W_t=\prod_{p\le t}p$. For each $t$ choose the least nonnegative $c_t$ for which every $c_t+h$ with $h\in S$ is coprime to $W_t$. In making this choice impose the following additional conditions once $t$ reaches the largest assigned prime. Require $c_t+j\equiv0$ modulo the prime assigned to each unmarked $j\in[0,D]$. The Chinese remainder argument above shows that the choice exists.

For $t=\lfloor\log\log\log x\rfloor$ use the class $c_t$ in Definition 3.1092. Let $h_n$ count prime hits in $n+S$. The only analytic input needed here is a nonnegative weight on $x<n<2x$, $n\equiv c_t\bmod W_t$, with
\[
 \liminf_{x\to\infty}\frac{\sum_n w_x(n)h_n}{\sum_n w_x(n)}>1 .
\]
The cited preprint gives $>1.000006605$ with a fixed smooth cutoff, which we include in $w_x$. If there were at most one hit on each translate the mean would be at most one. Thus two hits occur, and the same assignment of primes as in Corollary~\ref{cor:ford} puts a difference of $H$ in $P_-$. The 181-element selection bound by itself gives $\lfloor10^6/180\rfloor=5555$. Apply the two-hit statement to the marks at multiples of $6a$ and the five smooth patterns for the other claims. There is no assertion here about the number of translates giving each difference. \proofref{onemean}

Here is how I get 32 more sizes. Write $G(L)=|P_-\cap[1,L]|$ and put $N=\lfloor(L+2)/14\rfloor$. I show that
\begin{equation}\label{eq:last}
 244N\ \le\ 3120\big(G(L)+1\big)+78.
\end{equation}
I keep every possible choice of the last mark in the greedy construction. If two choices could be used together, the list would be too long. This puts a restriction on their differences.

Use $I=[0,7N)\cap\mathbb Z$ and $D=\{0\}\cup\{d>0:2d\in P_-,\,2d\le L\}$. Put $T=|D|\le G(L)+1$. Let $A$ be the greedy set on $I$. Then $I\subseteq A+D$ and $|A|\le90$. If a set avoiding positive differences in $D$ misses a class modulo seven, 78 is the limit. Indeed, from 79 marks omit a class modulo three to leave 53. The selection rule for $5,11,13,17,19,23,29,31$ retains 34. Dilation by two supplies the omission modulo two. Run the greedy construction on the six nonzero classes. Enlarge the resulting set to a set $B$ of size 78, if necessary. Adding summands preserves the covering inequalities, the only property of $B$ used below. \proofref{skipseven}

For each set $X$ let $x_i$ count its members in class $i$ modulo seven. Write $a,b,f$ for the vectors of $A,B,D$, respectively, and $*$ for convolution on $\mathbb Z/7\mathbb Z$. We have
\[
 (a*f)_i\ge N,\qquad (b*f)_i\ge N\quad(i\ne0\text{ for the second inequality}).
\]
Suppose $3120T+78<244N$. Since $7N\le |A|T$ we must have $|A|=90$. Let $M=a_j$ be the largest entry of $a$. The term $M-a_j$ vanishes, so
\begin{align*}
 78N&\le (b*a*f)_j\\
 &=78MT-\sum_i(M-a_i)(b*f)_{j-i}\\
 &\le78MT-(7M-90)N.
\end{align*}
Thus $M(7N-78T)\le12N$. Our supposition gives $1092T<86N$, excluding $M\ge14$. At least one class in $A$ has fewer than 13 elements. The missing element would have contributed a whole translate of $f$, so every $f_i\le 13T-N$. Also, for some $t$,
\[
 f_t\le T-N/13,
\]
since the six inequalities for $b*f$ leave at most $78T-6N$ in class zero. \proofref{lastmax}

Remove the largest element of $A$, leaving $P$ of size 89. Put $C=I\setminus(P+D)$, with counts $p_i,c_i$ for $P,C$. Every member of $C$ lies at or beyond the removed mark. Thus it could be used in its place. If $u<v$ belong to $C$, then $v-u\in D$, as otherwise we could use both and obtain 91 marks avoiding $D$. \proofref{lastpick}

For two occupied classes $i+t,i$ in $C$, their signed differences take at least $c_{i+t}+c_i-1$ values. To see this, take the differences with the largest member of the second class, then those with the largest member of the first class. The two lists have one value in common. The positive differences lie in $D$ in class $t$. The negative differences change sign to give members of $D$ in class $-t$. Hence
\begin{equation}\label{eq:lastpair}
 c_{i+t}+c_i \le f_t+f_{-t}+1 \le 14T-14N/13+1.
\end{equation}
If one class is empty, the last bound still holds since a single class has size at most $f_0$. \proofref{lastslice}

Now $p*f+c\ge N$ in each class. At a full class $p_i=13$, repeat the convolution comparison with $|P|=89$. This gives
\[
  (b*c)_i \ge 80N-1014T.
\]
At least five classes are full because seven classes of size 13 would have 91 members. Thus some $i$ and $i+t$ are both full. Add their lower bounds and use \eqref{eq:lastpair} on each summand to obtain
\[
 2(80N-1014T) \le 78(14T-14N/13+1).
\]
This contradicts the supposition. At $L=10^6$, the two sides would have been at least $100{,}072$ and at most $99{,}996$, respectively, for $T\le5586$. Removing zero from the count gives $G(10^6)\ge5586$. \proofref{sevenclasses}

We can do better by tracking how the second greedy set is distributed. In fact
\begin{equation}\label{eq:focus}
 47N<600(G(L)+1)+e,\qquad
 e=\begin{cases}24,&N\le31200,\\0,&N>31200.\end{cases}
\end{equation}
Assume $N>0$ and $600T\le47N$, since otherwise this is immediate. We still have $89T<7N$ and $1092T<86N$, so the reasoning through \eqref{eq:lastpair} applies. In particular $600f_i\le11N$. Put $d_i=11N-600f_i$, $Z=b*f$ and choose $j$ so $h=b_j$ is maximal. The six nonzero classes require at least $N$ each. Hence
\[
 600Z_0\le66N,\qquad600(Z_0+Z_r)\le666N\quad(r\ne0).
\]
Now $(b*d)_0=858N-600Z_0\le h(77N-600T)$. If $h\le26$, substituting $Z_0\le78T-6N$ gives $2456N\le31200T\le2444N$. Thus $h\ge27$. \proofref{focusstart}

For $r\ne-j$ we have $h d_r\le(b*d)_{r+j}\le258N$. If $h\ge k$, this gives $600k f_r\ge(11k-258)N$ off $-j$. The $78-h$ terms in $Z_0$ away from $j$ therefore give
\[
 (78-h)(11k-258)\le66k .
\]
Starting at $k=27$ and substituting the new lower bound for $h$ each time gives $33,58,68,69$. In particular $600f_r\ge7N$ off $-j$. \proofref{focussteps}

Use this last estimate in $Z_0$, retaining the term $hf_{-j}$. Retain just $hf_r$ in $Z_{r+j}$. Thus for $r\ne-j$,
\[
 600h(f_{-j}+f_r)\le(666-7(78-h))N .
\]
It follows that $2400(f_{-j}+f_r)\le35N$ since $h\ge69$. For $r=-j$ this follows from $600hf_{-j}\le66N$. Consequently $2400(c_i+c_{i+j})\le35N+2400$ for every $i$, using $r=j$ for two occupied classes and $r=0$ if one is empty. \proofref{focuspair}

Choose $i,i+j$ full in $P$. The same residual bound as before now gives
\[
 2400(160N-2028T)\le78(35N+2400),
 \qquad 6N+8112(47N-600T)\le187200 .
\]
This proves \eqref{eq:focus}. At a million, $N=71428$ and $\lfloor47N/600\rfloor=5595$. \proofref{focusend}

\paragraph{Retaining both vacancies.}
At a million the last display still permits $G=5595$. I now exclude that case. We would have $N=71428$ and $T=5596$. Since $89T<7N$ and $1092T<86N$, we again have $|A|=90$ and $\max_i a_i\le13$. Every $f_i$ is at most $U=13T-N=1320$. Write $Z=b*f$ and choose $j$ with $h=b_j$ maximal. The six required classes give $Z_0\le7920$ and $Z_0+Z_r\le79348$ for $r\ne0$.

There are $7U-T=3644$ vacancies in the seven columns of $f$. Convolving them with $b$ gives $78U-Z_r$. At zero this is at least $95040$, so $3644h\ge95040$ and $h\ge27$. At $i+j\ne0$ it is at most $31532$. Hence
\[
  f_i\ge F=U-\lfloor31532/h\rfloor\quad(i\ne-j),\qquad
  (78-h)F+hf_{-j}\le7920 .
\]
If $h=27$, $F=153$ and $f_{-j}\le4$. For each $s\ne j$ the term $b_s(U-f_{-j})$ at $s-j$ forces $b_s\le25$. But then $95040\le25\cdot3644+2\cdot1320$, a contradiction. Starting at $h\ge28$ the two displayed inequalities give $h\ge38,62,69$ successively, using $F\ge194,491,812$. \proofref{lockpeak}

Now $F\ge864$. For $i\ne-j$, the two terms $hf_{-j}$ and $hf_i$ occur in $Z_0+Z_{i+j}$. The rest of $Z_0$ contributes at least $(78-h)864$. Thus
\[
   (78-h)864+h f_i\le79348,\qquad f_i\le1038.
\]
The latter bound holds at $-j$ as well by $Z_0\le7920$. Replace the upper cap 1320 in the convolution by 1038. This gives
\[
 f_i\ge1038-\lfloor(78\cdot1038-N)/h\rfloor\quad(i\ne-j).
\]
For $h$ in $[69,74]$, $[75,76]$, $[77,78]$ respectively we can use the lower bound $k=900,911,915$. In each case
\[
 (78-h)k+h(3k-2641)>7920,\qquad f_{-j}+2641<3k .
\]
\proofref{lockrates}

The vector $p$ has 89 marks in seven classes of capacity 13. Call the two empty slots $s,t$, allowing $s=t$. Since $(p*f)_r=13T-f_{r-s}-f_{r-t}$, the set of possible last marks satisfies
\[
     c_r+1320\ge f_{r-s}+f_{r-t}.
\]
If $j=0$, take $r$ outside $\{s,t\}$. Then $2k-1320\le c_r\le f_0<3k-2641$, which is impossible. Otherwise we may label the slots so that $t-s\notin\{2j,3j\}$, since reversing signs gives disjoint sets modulo seven. Therefore
\[
 c_{s+j}\ge f_j+k-1320,\qquad c_{s+2j}\ge 2k-1320.
\]
Both classes are occupied. Their signed differences force $c_{s+j}+c_{s+2j}\le f_j+f_{-j}+1$ by the first inequality in \eqref{eq:lastpair}. Cancelling $f_j$ gives $3k\le f_{-j}+2641$, the required contradiction. \proofref{lockvoids}
\end{proof}

\paragraph{Which pattern should we test next?}
The counting argument also gives a finite search. Give me a list $F$ of at most 5595 positive integers. I can return 34 admissible marks in $[0,10^6]$ \emph{none} of whose 561 positive differences is on the list. No assertion about primes is needed for this step.

Use $D=\{0\}\cup\{d>0:2d\in F,\,2d\le10^6\}$ in the two greedy searches. Stop the first at 91 marks, or the second at 79 marks. If neither gets that far, the first has 90 marks. Delete the last one. Among the positions still available there must be two whose positive difference is outside $D$. Otherwise the preceding two-vacancy argument excludes $T=5596$, and (\ref{eq:focus}) excludes every smaller $T$. Append these two positions. In each case apply the appropriate deletion rule and double the remaining 34 marks. \proofref{avoid}

For example, \path{calculator/next_pattern.py} on $F=\{2,4,\ldots,11188\}$ takes the second exit. The smallest and largest marks are 11192 and 705014. The program emits a proof for Lean to check. Bit $d$ of the input integer indicates membership of $d$ in $F$. This check concerns only the marks and the forbidden differences. \proofref{certify}

If a proof supplies a difference in $P_-$ for the returned pattern, that difference is new to the list. Starting with an empty list, 5596 successful steps suffice. An existence proof for a difference need not tell us which difference to enter next. In that case an argument by induction must cover all possible replies. \proofref{adaptive}

Let $P_{\log}$ consist of the $d$ for which there exist $b,c>0$ such that for arbitrarily large $x$ there are at least $bx/\log^{34}x$ occurrences
\[
        x<p_i\le 2x,\qquad g_i=d,\qquad g_{i-1}>c\log x.
\]
The constants and the sequence of $x$ may depend on $d$. Clearly $P_{\log}\subseteq P_-$. My analytic input here is the set of estimates in the December 14 version of the preprint of Song and Yue \cite{src5}. I have not independently verified that preprint. Its assertion that every fixed admissible 34-tuple has infinitely many translates with two hits would by itself give a recurring gap at most 156 using the first witness in Section~\ref{sec:marks}. The following result uses their estimates \emph{before} they pass to that conclusion.

\begin{proposition}\label{thm:frequent}
Given the progression and profile estimates of \cite{src5} specified below, every admissible 34-tuple has a positive difference in $P_{\log}$. In particular
\[
 |P_{\log}\cap[1,10^6]|\ge5596,\qquad
 P_{\log}\cap\{6a,12a,\ldots,324a\}\ne\varnothing\quad(a\ge1).
\]
Here $a$ is an integer.
\end{proposition}

\begin{proof}
Fix $H\subseteq[0,D]$ of size 34, admissible and with minimum zero. Put $w=\lfloor\log\log\log x\rfloor$, $W=\prod_{p\le w}p$, $\mathcal B=\phi(W)\log(x)/W$. Choose a nonnegative smooth function $\psi$ of integral one supported on a compact subset of $(1,1+1/m)$, $m$ a fixed positive integer. For each $w$ choose $a_w$ such that no $a_w+h$, $h\in H$, has a factor in common with $W$. On this class use
\[
 \rho_n=\frac{W\mathcal B^{34}}{x}\psi(n/x)\ind_{n\equiv a_w\bmod W}.
\]
Write $h_n$ for the hit count. Let $(y,z)$ and $(v,u)$ be the columns of \cite[Definition 3.1095]{src5}. They vary with $n$. Put $T=(y-v)^2-(z-u)^2$. Write $w_0$ for the original quadratic weight. We need
\begin{align}
 w_0&\ge\max(0,T),\nonumber\\
 \liminf\sum_n\rho_n h_nT_n&\ge .9553671275858655,\qquad
 \limsup\sum_n\rho_n w_{0,n}\le .95536081653125.\label{eq:published}
\end{align}
I checked the first inequality for the printed matrix $M$, including the factor $10^{-14}$. Here are details of the certificate. Write the vector as $(yb,zb,v,u)$, with $b$ the 48 probes and $b_1=1$ in this paragraph. In the second comparison subtract the form $T$ and the off-diagonal skew correction of \cite[Lemma 3.1098]{src5}. The latter contributes zero since $b^\top S b=0$. For each comparison, multiply the leading block by $10^{14}$ and subtract the two-coordinate form with matrix
\[
 \begin{pmatrix}1313748015995&-431575693772\\-431575693772&151058326153\end{pmatrix}
 \quad\text{or}\quad
 \begin{pmatrix}3781761672&51204396354\\51204396354&754561247393\end{pmatrix}
\]
respectively at positions 1 and 49. Let $A$ be the resulting block. A supplied integer matrix $L$ satisfies $|(A-3000I-10^{-16}LL^\top)_{ij}|\le5$ for every entry. The error in the quadratic form on a vector $q$ is at most $5(\sum |q_i|)^2\le480\|q\|^2$. Completing the square in the last two coordinates with the subtracted two-coordinate form restored leaves a nonnegative form in each case. This gives the stronger bound
\[
 w_0\ge\max(0,T)+2.52\cdot10^{-11}(y^2+z^2).
\]
At a prime mark, none of the inserted primes can divide that mark. Their factors therefore multiply to $1/\varphi(d)$ for the squarefree insertion $d$. The difference of squares in $T$ now gives $2[U,V]_\pi-[U,U]_\pi$ in the notation of \cite[Lemma 3.1100]{src5}. These steps are checked in Lean. The lower limit for this last sum and the upper limits $.95500437253125$ and $.000356444$ on the two parts of total weight are the analytic inputs \cite[Lemmas 3.1106--3.1107]{src5}. The class is free in Definitions 3.1092--3.1093. For fixed $H$ and $\psi$ the bounds hold uniformly over the class. Otherwise select counterexamples with strictly increasing $w$ and choose those classes at the corresponding $w$. \proofref{uniformclasses}

Equation~\eqref{eq:published} also implies the mean inequality of Corollary~\ref{cor:oneprogression}. The tags can avoid a fixed squarefree modulus by choosing fresh primes, so the argument works in any fixed compatible class modulo that modulus. \proofref{published}

For $P_-$ we can ask for less. For each translated pattern in Corollary~\ref{cor:oneprogression}, choose the prescribed residue classes there. Use a single integer $x$ with $\lfloor\log\log\log x\rfloor$ at least the largest assigned prime and $x$ at least two more than that prime. All sums below use this same $x$, function, pattern and class. Put
\begin{align*}
 C&=\sum_n\rho_n h_nT_n,\qquad B=\sum_n\rho_n w_{0,n},\\
 S&=\sum_n\rho_n\big(w_{0,n}-\max(0,T_n)\big)\ge0,\\
 \Delta_x&=(.9553671275858655-C)+(B-.95536081653125).
\end{align*}
It suffices to prove $\Delta_x<.0000063110546155+S$ once for each such pattern. Indeed, subtracting $\Delta_x$ from the right side gives $C-\sum_n\rho_n\max(0,T_n)$. This is nonpositive if every translate in the sum has at most one hit. Thus the errors can offset one another within an interval. The test still has to work for every pattern, including translations by arbitrarily large $M$. Lean verifies this implication and that the cited estimates suffice for the test. The test alone gives no frequency bound. \proofref{surplus34}

\smallskip\noindent\emph{Getting a count.}
Take $m=2$ and average $\rho$ over all eligible classes. Retain the notation $\rho$ for this average and write $\langle f\rangle=\sum_n\rho_n f_n$. Then $\rho_n\ll_H(\log x)^{34}/x$, with $\psi$ fixed. Indeed at a prime $p>34$ the eligible fraction is at least $1-34/p$, and the product of $(1-34/p)/(1-1/p)^{34}$ over those primes converges to a positive number. The other finitely many factors are positive by admissibility.

Set $S=\{n:\rho_n>0,\ h_n\ge2\}$. I claim
\begin{equation}\label{eq:outer}
 \langle\ind_S y^2\rangle>\delta,\qquad \delta=1.079\cdot10^{-7}
\end{equation}
for all large $x$. For this it suffices to show $34T-w_0\le58.484896y^2$. Indeed, $hT-w_0\le0$ if $h\le1$ or $T\le0$, and otherwise $h\le34$. Compare \eqref{eq:published} with $58.484896\delta$.

To check the quadratic inequality, set the last two coordinates of the original matrix to zero in the comparison of \cite[Lemma 3.1098]{src5}. The remaining block is at least $y^2-z^2$. Restore the last two coordinates. The seven entries in Table A.7 give
\[
 w_0\ge y^2-z^2+2(ayv+byu+czv+dzu)+ev^2+2fvu+gu^2,
\]
where, in units of $10^{-14}$,
\begin{align*}
 (a,b,c,d)&=(-96490309298025,-6543179491096,25423909239866,12347093720547),\\
 (e,f,g)&=(11327208098578846,-6411710442333879,11235408601007224).
\end{align*}
In this display each integer is to be multiplied by $10^{-14}$. For $k=34$ set $s=k-1$, $A=e-k-c^2/s$, $B=f-c(d-k)/s$, $C=g+k-(d-k)^2/s$. Completing the square first in $z$ and then in $(v,u)$ gives
\[
 kT-w_0\le\left(s+\frac{C(a+k)^2-2B(a+k)b+Ab^2}{AC-B^2}\right)y^2.
\]
Direct substitution gives $A>79$, $AC-B^2>4767$, and a coefficient below $58.484896$. \proofref{outer}

\smallskip\noindent\emph{Removing small factors.}
A few large values of $y$ could in principle account for \eqref{eq:outer}. Here the form of the weight matters. Put $Y=.2866$, $t_p=\log p/\log x$. In the notation of \cite[Definitions 3.953--3.955 and 3.1095]{src5}, $y=D(F_V)$, where
\[
 D(F)=\mathcal B^{-34}\sum_{\mathbf r}F(\log_x\mathbf r)
       \prod_{j=1}^{34}\prod_{p\mid r_j}
        \frac{1-p\ind_{p\mid n+h_j}}{p-1}.
\]
The product of the 34 coordinates $r_j$ is squarefree, at most $x^Y$, with primes in $(w,x^{.14825}]$. The vector logarithm is coordinatewise. The full profile $F_V$ is bounded and piecewise Lipschitz. Taper it to zero inside its two end cuts on the sum of lengths, $.0599995$ and $Y$, and extend by zero. For a fixed sufficiently thin taper the resulting Lipschitz function $F$ gives $f=D(F)$ with $\langle(y-f)^2\rangle\le\delta/8$ eventually.

The following finite bound makes the taper possible. Let $\mu$ assign mass $1/(\mathcal B^{34}\phi(r))$ to each tuple of product $r$. With $z>0$ and $u\ge0$, for all large $x$ we have
\[
 z\mu\{z\le\log_x r\le z+u\}\le35\cdot20^{35}(u+2/\log x).
\]
Indeed, write $\log r$ as a sum over its prime divisors, delete the distinguished prime and sum first over the possible reinsertions. For a fixed remainder the allowed interval for $\log p$ has length at most $u\log x$. The elementary Chebyshev bound gives $\sum_p\log p/(p-1)\le20(u\log x+2)$ there. Allow 35 labels, including the empty one, and use the product bound $\mu(\text{all tuples})\le20^{34}$ proved in Lemma~\ref{lem:bare} below. The same lemma compares the squared error with its $\mu$-integral up to $o(1)$. Taking the two strips sufficiently thin proves the assertion. \proofref{strip}

For clarity, no regularity test on the fitted numbers is needed here. Assign each prime in $(w,x]$ to one mark or to none. Retain total log length at most $Y$ and individual prime lengths at most $.14825$. Use the thirteen rows of \cite[Definitions 3.837--3.840 and 3.953--3.955]{src5}, with linear interpolation at $.0599995+.0021581j$, $0\le j\le105$, and zero below the first knot. Before the two end cuts each row is a product of a piecewise linear function and smooth functions of the coordinate lengths. Their denominators stay positive on the unit cube. On this compact set the sum is bounded and Lipschitz for every fixed real table. Deletion preserves the tuple restrictions. Inserting $p$ shifts total length and one coordinate by $t_p$, so away from the cuts the change in the profile is $O(t_p)$. \proofref{fulltable}

Let $B$ be the event that $p\mid n+h_i$ for some $i$ and some $w<p\le x^\beta$, with $0<\beta<1/2240$. Conditional on one such divisibility, group the summands according to their factors away from $p$. The new coefficient at lengths $\mathbf t$ is
\[
 F(\mathbf t)-F(\mathbf t+t_pe_i)+
       \frac1{p-1}\sum_{j\ne i}F(\mathbf t+t_pe_j).
\]
It is $O_F(t_p+1/(p-1))$. The same second moment calculation costs a further $1/p$ for the divisibility condition. The error per forced prime is uniform, since imposing its class introduces no factor in the bounded variation error. Thus
\[
 \langle\ind_B f^2\rangle\ll_F
 \sum_{w<p\le x^\beta}\left(\frac{t_p^2}{p}+\frac1{p(p-1)^2}\right)
 +x^{2Y+\beta-1+o(1)}\ll_F\beta^2+o(1).
\]
Here $\sum_{p\le N}(\log p)/p\le 2\log N$ follows by bounding $\sum_{p\le N}\lfloor N/p\rfloor\log p$ by $\log(N!)$. Choose $\beta$ after $F$ so that this loss is at most $\delta/16$ eventually.

On $S\setminus B$ at most $68/\beta$ primes above $x^\beta$ divide the marked integers, each at just one site. Specify the subset used at their dividing sites. Every remaining factor has absolute value $1/(p-1)$. Summing the residual roots independently in each coordinate costs $O(\mathcal B)$ per coordinate by Lemma 3.748. This cancels the normalization, so $|f|\ll_{F,\beta}1$. Consequently
\[
 \delta<\langle\ind_S y^2\rangle
 \le2\langle(y-f)^2\rangle+2\langle\ind_B f^2\rangle+
        2\langle\ind_{S\setminus B} f^2\rangle
 \le\delta/2+O\left(\frac{|S\setminus B|\log^{34}x}{x}\right).
\]
There are $\gg x/\log^{34}x$ such translates and all marked integers are free of prime factors up to $Z=\lfloor x^\beta\rfloor$. Here it is essential that $\rho_n>0$ on $S$, since this excludes the primes through $w$. \proofref{rough}

\smallskip\noindent\emph{Excluding intervening primes.}
I use the extra-site argument of Pintz \cite[Sections 3 and 6]{src27}. See also Aquila \cite[Lemmas 2 and 4]{src28} for neighboring intervals. Let $R=\lfloor c\log x\rfloor$, $M=Z^{280}$, $W_*=\max(140,D)$. For each $j\in[-R,D]\setminus H$ exclude translates with $n+j$ prime. For $W_*<p\le Z$ let $\nu_p$ count the residues occupied by $H\cup\{j\}$. Each translate to be excluded at $j$ avoids the negatives of all these residues since $n+j>Z$. It is therefore a survivor of this 35-site sieve. To see the price of this condition, take a function equal to $-1$ on the forbidden classes and $u_p=\nu_p/(p-\nu_p)$ elsewhere. Its mean is zero and its mean square is $u_p$.

Sum products of these functions over squarefree $d\le M$ supported on those primes, using one factor for each $p\mid d$. On survivors the sum is $A=\sum_{d\le M}\prod_{p\mid d}u_p$ with the same restrictions. On $L$ consecutive integers its squared sum is at most $LA+M^4$. Indeed each of at most $M^2$ terms after expansion has period at most $M^2$ and absolute value at most one. Distinct $d$ are orthogonal over a period. For the diagonal terms only the final incomplete period can cost extra. In the full product $V=\prod(1+u_p)$ the mean of $\log d$ is $\sum(\nu_p/p)\log p\le70\log Z$. Hence $A\ge V/2$ and the surviving count is at most $2L/V+4M^4$.

We have $\nu_p=35$ unless $p\mid j-h$ for some mark $h$, when $\nu_p=34$. Relative to $\prod(1-35/p)$ the correction to $1/V$ is at most
\[
 \prod_{h\in H}\prod_{\substack{p>W_*\\p\mid j-h}}\left(1+\frac1{p-35}\right)
 \le\sum_{h\in H} F_*(|j-h|),\qquad
 F_*(v)=\prod_{\substack{p>W_*\\p\mid v}}(1+70/p).
\]
Use the largest of the 34 inner products raised to the power 34 and $(1+1/(p-35))^{34}\le1+70/p$ for $p>140$. By divisor expansion $\sum_{1\le v\le N}F_*(v)\le N\exp(70\sum_{n>140}n^{-2})<2N$. Each distance occurs at most twice per mark. Thus the exclusions over all $j$ cost at most
\[
 272(3x)(D+R)\prod_{W_*<p\le Z}(1-1/p)^{35}
           +4(D+2R+1)Z^{1120}.
\]
The product is $O_D((\log Z)^{-35})$ by the Euler product bound for the harmonic sum. Suppose that before these exclusions we have at least $rx/(\log x)^{34}$ translates for arbitrarily large $x$. Fix $0<b<r/561$. Take $c>0$ sufficiently small after $\beta$ that the exclusions cost at most $(r-561b)x/(\log x)^{34}$. The first two remaining hits in each translate are consecutive with the preceding gap greater than $c\log x$. For a fixed pair of marks distinct translates give distinct prime starts. Among the $\binom{34}{2}=561$ choices one pair accounts for at least $bx/(\log x)^{34}$ starts along an unbounded sequence of $x$. This proves the assertion about $P_{\log}$. \proofref{frequent}

Apply the preceding seven-class cover with $P_{\log}$ in place of $P_-$. In that proof the only property of $P_-$ used is that every admissible 34-mark set supplies a difference. This gives 5596. Dilating the second witness of Section~\ref{sec:marks} by $a$ preserves admissibility and gives the multiple of $6a$.
\end{proof}

Ju compares differences of arbitrary primes, so separate three questions. For the first, write $K$ for the positive integers $d$ for which $p$ and $p+d$ are both prime for infinitely many $p$. Song and Yue \cite[Theorem 3.1116]{src5} assert that every admissible set of 34 has arbitrarily late translates with two prime hits. One of the finitely many differences then belongs to $K$. Consequently the count 5596, the bound $324a$ and all five smoothness bounds below follow for $K$ from their stated theorem. For the five smoothness bounds alone we need two hits only on the five specified patterns. This is the comparison with Ju \cite[Section 5]{src7}, and it depends on the preprint. \proofref{differences}

For $P_-$ use Corollary~\ref{cor:oneprogression}. For the third, replacing $P_-$ by $P_{\log}$ requires the quantitative argument above. For \linkrow{E11}--\linkrow{E15} the calculator tests $d\mid(r!)^2$ for each of the $\binom{34}{2}=561$ differences in an admissible pattern. In particular all prime factors of $d$ are at most $r$. Each pattern supplies a difference in the set corresponding to the input used. The first pattern is Ju's $T_{37}$ \cite[Section 5]{src7} with $1944,3240,3600$ deleted. For comparison Ju's $T_{35}$ has diameter 3240 and gives the common 31-smooth reference also valid at the four larger cutoffs. Those are comparisons with a specified construction. For the first cutoff, admissibility leaves at most 30 occupied classes modulo 31. At least four pairs of marks therefore have difference divisible by 31. \proofref{smooth}

\subsection{How much margin is there in the 34-mark calculation?}\label{sec:weights}

The score is the weighted mean number of prime hits in a translate. One part per million (ppm) above one means a score of $1+10^{-6}$. For the weight $w_i$ put $W_i=\langle w_i\rangle$, $P=\langle hT\rangle$. Here the brackets use the normalization of \eqref{eq:published}. If $w_i\ge\max(0,T)$ pointwise, its score is at least $P/W_i$ whenever $W_i>0$.

\begin{proposition}\label{thm:conservative}
Using the profile and matrix estimates of \cite{src5}, including the charged-prime comparison in Lemma 3.1105 and the original ordinary-mass allowance in Lemma 3.1107, the original weight has limiting lower score greater than $1+12.62378\cdot10^{-6}$. A change in four coordinates gives greater than $1+12.69045\cdot10^{-6}$.
\end{proposition}

\begin{proof}
Keep the two parts of Table A.4 separate. Discard first the roots failing Definition 3.971 and then the remaining failures of Definition 3.973. For each part write $v_i,u_i,f_i$ for upper bounds on the squared masses of the discarded profiles $T_V,T_U,T_V-T_U$, and $p_i,q_i$ for those of the two projections in Definition 3.976. The integrands are nonnegative, so bounds for the full second set cover the remaining failures. In millionths, outward bounds are
\[
\begin{array}{c|rrrrr}
i&v_i&u_i&f_i&p_i&q_i\\\hline
1&.01392079908&.01121541628&.05012641373&.26317547635&.15876768854\\
2&3.17918223682&1.11670305183&2.67705384540&28.08086947070&2.14817264094
\end{array}
\]
Add the printed radii and, for the second row, $10^{-10}$ in original units per entry before dividing its last two entries by $e$. The table includes that factor. Put $(V,U,F)=\sum_i(v_i,u_i,f_i)$. In Lemma 3.994 Cauchy--Schwarz on the two parts separately gives a linear loss in millionths at most
\[
 L=2\sum_{i=1}^2(\sqrt{34v_i p_i}+\sqrt{34u_i q_i})\le129.447796568.
\]

For the quadratic loss write $l=\Delta U$, $r=\Delta V$ for the two erased differences as in that lemma. Let $A,G$ be the charges of Definition 3.957. Put $\theta=.587$, $\lambda=.707$. Where $G>0$ the retained length exceeds $X_0=.2628609$, so $l=0$. Thus
\begin{align*}
 (r-l)^2+Al^2+(G-1)r^2
 &\le(\theta r-l)^2/\theta+(A+1-1/\theta)_+l^2\\
 &\quad +(G-\theta)_+(r-\lambda l)^2 .
\end{align*}
Here $z_+=\max(0,z)$. For the first square use Cauchy--Schwarz on insertions of length $t$ at retained length $s$ with weight $Y+\epsilon-s+33t$, $\epsilon>0$. The reciprocal mass is bounded by
\[
 \int_0^{Y-s}\frac{dt}{Y+\epsilon-s+33t}+o(1)
 \le\log(34)/33+o(1)
\]
uniformly in $s$ by Lemma 3.958, since the limiting density is at most one and its distribution function continuous. Restoring each deleted coordinate and summing the weights gives $34(Y+\epsilon)$. Let $\epsilon$ decrease to zero. The multiplier is at most $1.041293$.

For the remaining two squares the corresponding insertion masses are at most $X_0-s$ and $Y-s$, up to $o(1)$ on their supports. Table A.17 gives
\begin{align*}
 (A+1-1/\theta)_+(X_0-s)&\le.106504069s,\\
 (G-\theta)_+(Y-s)&\le.212758090s .
\end{align*}
For reproducibility, substitute each of the 889 nonzero integers divided by $10^{20}$ at $s=(j-1)Y/3477$, the left endpoint of interval $j$. This is the worst case on that interval. The largest two ratios to $s$ occur at indices 3180 and 3477. The retained lengths sum to 33 times the full length, at most $33X_0$ and $33Y$ respectively. Thus the multipliers are at most $.923859930$ and $2.012223464$.

Expand the squares on the full roots before applying upper bounds. The first has coefficients $(\theta-1,1/\theta-1,1)$ in the three squared profiles and the third has $(1-\lambda,\lambda^2-\lambda,\lambda)$. After multiplication and addition the coefficients are positive. The resulting quadratic loss in millionths is at most
\[
 .15952747V+1.23965617U+2.463935F\le8.627213629 .
\]
Use Lemma 3.1105 for the charged terms. In Lemma 3.1106 retain $.963611021798814822-.008094397060914398$ before the authors round down. Subtract $(L+8.627213629)10^{-6}$ and their full $.000005874$ to get $\liminf P\ge.95537267572770$. \proofref{projection}

For clarity, write $z_0=(y,z)^\top$, $t=(v,u)^\top$, $J=\operatorname{diag}(1,-1)$. The last two coordinates of the original matrix contribute $2z_0^\top R_0t+t^\top N_0t$ with
$R_0=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ and
$N_0=\left(\begin{smallmatrix}e&f\\f&g\end{smallmatrix}\right)$
as in the preceding proof. Replace these matrices by $R,N$ and add $z_0^\top D z_0$, where $10^{14}$ times the new entries are
\begin{align*}
 10^{14}D&=\begin{pmatrix}-23207485&-299065489\\-299065489&1020643568\end{pmatrix},\\
 10^{14}R&=\begin{pmatrix}-96457477361645&-6495518595152\\25183210018004&12726129342133\end{pmatrix},\\
 10^{14}N&=\begin{pmatrix}11297512396165612&-6363667133683568\\-6363667133683568&11132950908279616\end{pmatrix}.
\end{align*}
Call this weight $w_1$. For a matrix pair put $K_j(R,N)=(R+jJ)(N-jJ)^{-1}(R+jJ)^\top$. The original comparisons hold for every $t$, since the skew term in the proof of Lemma 3.1098 is independent of $t$. Minimize the original form minus $iT$ in $t$, for $i=0,1$. Complete the square in the new form in the same way. The checks required for $(i,j)=(0,0),(1,1),(1,2)$ are
\[
 D+(i-j)J+K_i(R_0,N_0)-K_j(R,N)+c_j E_{11}\succeq0,
 \qquad (c_0,c_1,c_2)=(-10^{-15},0,1.013366659).
\]
Here $E_{11}$ has a single one in its first entry. The denominators are positive definite. In each of the three comparisons both diagonal entries and the determinant are nonnegative by rational substitution. Thus $w_1\ge10^{-15}y^2$, $w_1\ge T$ and $2T-w_1\le c_2 y^2$. \proofref{border}

Write $j_0\le.95500437253125$ for the original ordinary mass before adding the last two coordinates. By Lemma 3.1003 and Theorem 3.1004, in the limiting integral the discarded profile agrees with the full one on the discarded set and vanishes elsewhere. The last two coordinates therefore contribute the form $N_i+R_i+R_i^\top$ on that set, where $R_1=R,N_1=N$. For the extra unrestricted form use Table A.19, rows 1, 5 and 6. Its mean is at most
\begin{align*}
 &\phantom{{}+{}}.00000399305105(.999999664309128073)\\[-2pt]
 &-.00001443156158(1.037118629661424094)\\[-2pt]
 &+.00001020643568(1.208745707839616191).
\end{align*}
In millionths this is less than $1.362793660387$. Hence, rounding coefficients up,
\begin{align*}
 10^6(\lim W_0-j_0)&\le47.413977674V+63.928297126U+48.672730759F,\\
 10^6(\lim W_1-j_0)&\le1.362793660387+47.596179992V+63.449794423U+48.134237248F.
\end{align*}
The two upper endpoints are $.95536061546476$ and $.95536055176828$. Both limits are positive by the lower comparison with $y^2$ and Lemma 3.1107. Cross multiplication, allowing $10^{-14}$ on each limiting input, proves the two strict bounds. \proofref{conserved}
\end{proof}

For the original weight let $G_*$ be the score before losses and $P'$ the limiting lower score after losses, as in \cite[Definition 3.1114]{src5}. From Lemmas 3.1111--3.1115, $0<G_*-1\le34(.4996)\log(34)/33-1<.815157$. Hence $(G_*-P')/(G_*-1)<.999984514$. This is the fraction of the available excess used up by losses. None of these improvements gives a second hit in a narrower interval by itself.

\subsection{Why even a millionfold saving can fail}

Suppose only finitely many consecutive prime gaps have length at most 154. Use the width-156 witness $H$ of Section~\ref{sec:marks}. For sufficiently large translates its only possible pair of hits is at the endpoints. This suggests estimating the mass concentrated on just those translates. In the calculator that mass is measured in units of the unrestricted outer square $y^2$, without dividing by the total weight of a modified trial.

To test a more ambitious numerical scenario, for a finite sample $S$ of translates, take $\rho_n\ge0$ and write $h_n$ for the hit count. Use the signed term $T_n$ of Song and Yue \cite[Definitions 3.1093--3.1097]{src5}, with $T=(y-v)^2-(z-u)^2$ in their coordinates. For either trial take $w_i\ge\max(0,T)$ pointwise. Define
\[
 P=\sum_S\rho_n h_n T_n,\qquad W_i=\sum_S\rho_n w_{i,n}>0,\qquad
 E_A(f)=\sum_{n\in A}\rho_n f_n^2.
\]
The weighted average of $h$ is at least $P/W_i$. I distinguish what I can calculate from what I would have to prove about $P$ and $W_i$ to use the calculation.

\paragraph{Five integrals.}
Keep the second row of the preceding loss table. For the first row use the following calculation. Start with Buchstab's function $\omega(u)=1/u$ on $[1,2]$ and $u\omega(u)=1+\int_1^{u-1}\omega(t)\,dt$ for $u\ge2$. At cutoff $y$ the two terms in the density, in units of $y$, are
\[
 e^{-15u},\qquad e^{-15u}\int_1^{\max(1,u)} e^{15t}\omega(t)\,dt .
\]
They correspond to the empty list and a nonempty list of factors above the cutoff in the proposed comparison. Set $u=t/y$ and integrate both against $R_i(t)^2\,dt$ on $[0,Y]$. Here $R_i(t)=P_i(t)\exp(12.950966720631120\,t/2)$ is the rational profile of \cite[Definitions 3.837--3.838]{src5}, unrelated to the matrix $R_i$ in the preceding calculation. The second term vanishes for $t\le y$. The code starts that integral at the lower endpoint of the band containing $y$, in units of $10^{-9}$. The data and the 107 cutoffs are specified in \texttt{GapGridCuts} and the formula in \texttt{RenewalIntegral}. Applying the two sums of squares in \texttt{IntegralScores} gives the following upper bounds, in millionths, for the five expressions in order.
\[
 (.00140741907,.00111962366,.00139660189,.06770427053,.04002914143).
\]
These are bounds on the five integral expressions. \proofref{fiveintegrals}

At a failure of the lower cutoff test in \cite[Definition 3.971]{src5}, some scale $z$ has $y\le z\le27y/25$, $z<.007$, and
\[
 C(z)+1.5z>\max(s',.239258),
\]
where $s'$ is the total of the 33 retained lengths and $C(z)$ sums the ones at least $z$. The outer test has a larger constant, so the same inequality holds there. Thus $s'>.228758$ and the sum $u$ of lengths below $y$ is at most $1.62y$. I use both pieces of information. On this event
\[
 1\le e^{21.3375839}\exp(12.95s'-15u/y).
\]
The positive exponential cancels against part of the decay in the squared profiles. We may also start the bound on the difference of two profiles at knot 78, since $.0599995+78(.0021581)<.228758$. For the cutoff $y$ take $.007(25/27)^i$, $1\le i\le107$.

For the single-coordinate comparison of \cite[Lemmas 3.977--3.981]{src5}, let $\rho\le1$ be the density for the factors below $y$ and $v$ the density of the sum for nonempty lists above $y$. The argument works for any nonnegative locally integrable $v$ satisfying
\[
 tv(t)\le1+\int_y^{\max(y,t-y)}v(r)\,dr,\qquad t\ge y .
\]
Comparison on successive intervals of length $y$ gives $v(t)\le\omega(t/y)/y$. The first interval follows from $tv(t)\le1$. On each later interval the integral uses only points in the earlier ones. The empty list contributes a separate atom. \proofref{density}

On a coordinate omitted by a projection there may be no profile decay to absorb $\exp(12.95t)$. The nonempty-list term above is at most $1/15$ and, for $t\ge2y$, at most $.582/15$. For the latter, split the integral in the residual length $(t-r)/y$ at $1/4$ and use $\omega\le4/7$ on $[7/4,\infty)$ and $e^{-15/4}\le.024$. The bound on $\omega$ follows on $[7/4,3]$ from its initial formula and the tangent bound for $\log$ at $7/4$, then by the same interval induction. With $B(t)=(e^{12.95t}-1)/12.95$ the price of the missing coordinate, including the atom, is at most
\[
 \frac{y}{15-12.95y}+\frac{.418B(2y)+.582B(.2866)}{15}\le .121 .
\]
This explains the additional coefficient on the 32-coordinate term. To use all five numbers above, the discarded profiles and their projections must obey the corresponding sums of squared norms. \proofref{omitted}

\paragraph{Ordinary term and truncation.}
For the ordinary term I used the four rounded totals of \cite[Lemma 3.1079]{src5}. In units of $10^{-6}$ the allowance is
\[
 954960.14+1.00000101(30.61+.99+.48)
       +1.53+1.25(.001+.110+.510+1.43+.031+.000025).
\]
The factor covers relative errors of $10^{-6}$ on the positive terms. This gives $j\le.954996352563651$ provided those error estimates apply. For the truncation term set $t_j=.2866j/3477$ and $C(s,c)=(s+34c)\log(1+(s-t_{2874})/c)$. Use the parameter in \cite[Theorem 3.836]{src5}, with Lemmas 3.813, 3.833--3.835, 3.843 and 3.849, for the profile $V$ through index 3190 as in the proof of Lemma 3.1105. Take
\begin{align*}
 a&=.171572C(.2628609,.010008),\qquad b=.242983C(.2866,.005308),\\
 c&=34(.2628609-t_{3184}).00038235,\qquad z=44.156 .
\end{align*}
Then
\[
 .000000417b+(1+z)(\sqrt{.000000417a}+\sqrt{.000064498c})^2
                 +.00047232b/z\le .000005852295.
\]
Here the change is to the Cauchy parameters. This last inequality is independent of the use of the estimate on the original sums. \proofref{truncation}

\paragraph{Numerical result.}
Let $j$ be the ordinary allowance above divided by $10^6$. Use the exact coefficients in $N_i+R_i+R_i^\top$, before rounding, for the two discarded contributions. With $\varepsilon=10^{-14}$, write $p_*,b_0,b_1$ for the three expressions \texttt{adjusted}, \texttt{value0}, \texttt{value1} of \texttt{CoarseScores} evaluated at \texttt{integralLoss}. Their bounds are
\begin{align*}
 p_* &\ge .95551662473790042-(128.4417320594+8.492635000393)10^{-6}\\
     &\qquad-.000005852295-\varepsilon\ge.95537383807583,\\
 0<b_0&\le j+352.6324045385\cdot10^{-6}+\varepsilon\le.95534898496820,\\
 0<b_1&\le j+(351.234705986893+1.362793660387)10^{-6}+\varepsilon
                 \le.95534895006331 .
\end{align*}
Direct division gives
\[
 10^6(p_*/b_0-1)>26.01468994,\qquad 10^6(p_*/b_1-1)>26.05122716 .
\]
For $1<G_*\le34(.4996)\log(34)/33$, $(G_*-p_*/b_0)/(G_*-1)<.99996808629$. Lean checks these inequalities on the integral expressions without a hypothesis about primes. The application below requires $P\ge p_*$ and $W_i\le b_i$ for the actual prime sums. \proofref{scoresfromdata}

There are two ways to use this calculation for \linkrow{E10}. With the joint inputs below the original and revised lower bounds on $\langle\ind_S y^2\rangle$ are $4.24949163\cdot10^{-7}$ and $4.25179275\cdot10^{-7}$. For the latter use the revised quadratic comparison. But even the two separate limits in \eqref{eq:published} are more than we need. We can use the smaller of the two valid weights at each $n$. Write it as $w_{\min,n}$. It suffices for each admissible $H$ that
\[
 \limsup_{x\to\infty}\langle h_nT_n-w_{\min,n}\rangle>0 .
\]
Indeed, retain a sequence on which this average exceeds a fixed positive constant. Use the larger of the two quadratic upper coefficients on $\ind_S y^2$ and proceed as in Proposition~\ref{thm:frequent}. This is a sufficient condition on a single sum. It still requires an estimate for primes. \proofref{net}

\paragraph{How many residue classes have to work?}
In taking the last average we charged the classes on which the estimate failed against the classes on which it worked. That is unnecessary. Let $I_x$ index the eligible classes and write $\langle\,\cdot\,\rangle_i$ for the original sum on class $i$, before averaging over classes. Put
\[
 g_i=\langle h_nT_n-w_{\min,n}\rangle_i,\qquad
 U_H(x)=\frac{1}{|I_x|}\sum_{i\in I_x}\max(0,g_i)
       =\max_{J\subseteq I_x}\frac{\sum_{i\in J}g_i}{|I_x|}.
\]
Keep the denominator fixed. For the equality take $J=\{i:g_i>0\}$. Taking the positive part after summing on a class costs at most the sum of the positive parts, since the sampling weights are nonnegative. The pointwise estimate used for Proposition~\ref{thm:frequent} therefore gives
\[
 \langle h_nT_n-w_{\min,n}\rangle\le U_H(x)
 \le 58.535337766\,\langle\ind_S y^2\rangle .
\]
Consequently $\limsup U_H(x)>0$ suffices to obtain a difference of $H$ in $P_{\log}$ under the same support and regularity conditions. \proofref{selective}

For example, suppose a fixed fraction $r>0$ of classes pass either of two tests along an unbounded sequence of $x$. For the first use the two bounds in \eqref{eq:published} at $x$ with an allowance of $10^{-14}$ on each side. For the second use the joint estimates for the revised weight below. The respective lower bounds on $g_i$ are $.00000631105459$ and $.00002488801252$. Thus $U_H(x)\ge r\cdot.00000631105459$ even if the remaining classes give no useful bound. Which test succeeds can depend on $i$ and $x$. What is missing is a proof that such a fraction of classes passes. \proofref{portions}

\paragraph{Changing the auxiliary weights.}
For fixed $H,x$ and first column $V$, let $o$ range over secondary columns, discarded sets and probes whose first entry is 1. All choices give the same $y_n$. Let $w_{o,n}$ be the smaller of the two costs for choice $o$. By applying the preceding pointwise inequality before averaging,
\[
 U_H(x)\ \le\ M_H(x):=
 \Big\langle\sup_o\max(0,h_nT_{o,n}-w_{o,n})\Big\rangle
 \ \le\ 58.535337766\,\langle\ind_S y^2\rangle .
\]
The left inequality holds for every original choice. No factor counting the trials occurs, even when the choices vary with $n$. In particular one can establish the two mean inequalities separately on each successful class with a different auxiliary column on each class. Only the first column has to stay fixed. This gives a test for an estimate. It does not compute the mean without information about primes. \proofref{pertrial}

For \linkrow{E8} at the rate of \linkrow{E10} one can vary the pattern as well. For each list $F$ above let $\mathcal H_F$ consist of the admissible 34-mark patterns in the box avoiding $F$. Fix the first coefficient table separately for each $H$. It suffices that for each $F$,
\[
 \limsup_{x\to\infty}\ \max_{H\in\mathcal H_F} M_H(x)>0 .
\]
Indeed, the maximum is over a nonempty finite set. Some fixed pattern attains a positive lower bound along a subsequence. Conversely, if there are fewer than 5596 sizes in $P_{\log}$ through a million, take those sizes for $F$. For this same $F$ and any such choice of inputs, the maximum tends to zero. This last statement concerns the consequence of a failed target. It does not assert that the target fails. \proofref{moving} \proofref{bankfamily}

I checked the transfer to the two actual weighted means as follows. On the same root tuples let $F_V,F_U$ be the full profiles, $T_i=\ind_R F_i$ the discarded profiles for the common mask $R$. Write $\langle f,g\rangle_0$ for the root sum with mass $1/(\mathcal B^{34}\phi(r))$ at product $r$. If
\[
 \big|\langle D(f)D(g)\rangle-\langle f,g\rangle_0\big|\le e
 \qquad (f,g\in\{F_V,F_U,T_V,T_U\}),
\]
both mixed terms between retained and discarded roots have absolute value at most $8e$. Indeed, $\langle F_i,T_j\rangle_0=\langle T_i,T_j\rangle_0$ term by term. Each of the four differences after replacing the root sums by the averages is therefore bounded by $2e$. Substitution in each of the two rectangular blocks, collecting equal terms before taking absolute values, gives $8e$. The following calculation gives $e=o(1)$ simultaneously for both weights. \proofref{mixedterms}

\begin{lemma}[A uniform version of the bare product comparison]\label{lem:bare}
Consider any list of distinct tuples on 34 fixed shifts. Require the product $r$ of each tuple to be squarefree, coprime to $W$ and at most $x^{1/3}$. Let $|f|,|g|\le K$ on this list. For sufficiently large $x$, one can take
\[
 e=K^2\left(2L\,20^{544}\frac{(\log x)^{545}}{x^{1/3}}
      +20^{34}\left[(1+1/w)^{3675}-1\right]\right),
\]
where $L$ is a Lipschitz constant of $\psi$ on $[1,2]$. In particular the estimate applies to $Y=.2866$. The constants here are for a limit.
\end{lemma}

\begin{proof}
I follow the local expansion in \cite[Lemma 3.1003]{src5}. For a single class modulo $m$, subtract $1/m$ from its indicator. The result is the first difference of a function with values in $[0,1]$, obtained by dividing the shifted residue by $m$. Summation by parts costs at most $L/x$ in the sum with weights $\psi(n/x)/x$. Replacing the complete mesh by the integral costs at most another $L/x$. Both end values vanish.

Put $P=\{p:w<p\le x\}$, with $p$ prime. We use
\[
 \prod_{p\in P}\frac{p}{p-1}\le20\mathcal B.
\]
Indeed, counting prime divisors of $1,\ldots,x$ gives $\sum_{p\le x}(\log p)/p\le2\log x$ since $\lfloor x/p\rfloor\ge x/(2p)$. Expand $\prod_{p\le x}(1+1/p)$ into terms $1/d$. With those weights the average of $\log d$ is at most $2\log x$. At least half the weight is at $d\le x^4$, where the sum is bounded by $1+4\log x$. To pass to $p/(p-1)$ multiply by $\prod_{p\le x}p^2/(p^2-1)\le2$ by telescoping over all integers starting at 2. Removing the primes through $w$ gives the assertion for $\log x\ge1$.

At each prime used by either tuple, the product of local factors expands into a constant and at most two divisibility indicators. The absolute coefficients sum to at most eight. The Chinese remainder theorem combines the classes. Writing $\omega(r)$ for the number of distinct prime factors of $r$, sum over the tuples using
\[
 \sum_{\mathbf r}8^{\omega(r)}
 \le x^{1/3}\prod_{p\in P}(1+272/p)
 \le x^{1/3}(20\mathcal B)^{272}.
\]
The first inequality inserts $x^{1/3}/r\ge1$ and allows all 34 assignments per prime. Squaring the bound and multiplying by $2LW/(x\mathcal B^{34})$ gives at most the first error term before multiplying by $K^2$, since eventually $W\le\exp(w^2)\le\log x$ and $1\le\mathcal B\le\log x$.

For the main term a prime used only once has mean zero. Equal assignments give $1/(p-1)$ and unequal ones give $-1/(p-1)^2$. Equal assignments at every prime give the root sum. For all other pairs bound the absolute weights by allowing all assignments. Subtract the contribution from equal assignments on this enlarged set. The product for equal assignments is at most $(20\mathcal B)^{34}$. The ratio of the two products is at most
\[
 \prod_{p\in P}\left(1+\frac{35^2}{(p-1)^2}\right)
 \le\prod_{p\in P}\left(\frac{p^2}{p^2-1}\right)^{3675}
 \le(1+1/w)^{3675}.
\]
Here $35$ includes the unused position. The middle bound uses $(p+1)/(p-1)\le3$. Divide by $\mathcal B^{34}$. Both errors tend to zero independently of the list. \proofref{bareproduct}
\end{proof}

For clarity, the additional hypotheses on the scores are as follows. The six diagonal sums are the three second moments of the full profiles from Table A.19 and the three squared norms of $T_V,T_U,T_V-T_U$ bounded by the two loss rows. Use the indicated directions of the inequalities for the full profiles. Require also the ordinary estimate above and the lower estimate $p_*$ for the signed sum over prime hits, with the same loss rows. The latter uses the two products of erased profiles in Lemma 3.1100. With the product estimate just proved these hypotheses imply limiting margins above $26.01468994$ and $26.05122716$ ppm. The corresponding loss fraction is below $.99996808629$ under the bound on $G_*$. Here Lean works with integer translates and the prime indicators. It proves the transfer and leaves the indicated estimates exposed. \proofref{triallimits}

For trial one use the pointwise comparison $2T-w_1\le1.013366659y^2$. With at most one hit, $hT-w_1\le0$. With at most finitely many small gaps and all translates sufficiently large, there are at most two hits. The signed excess $P-W_1$ therefore forces mass on the two-hit translates. We need this mass to survive two deletions.

Let $B_0$ contain every translate failing the small-factor test on a mark through $Z$. Let $D'$ consist of the remaining translates with an unmarked prime in $[n-R,n+156+R]$. Write $A$ for the translates in $S$ having all marks free of prime factors through $Z$, prime endpoints and no other prime in the extended window. This set may meet $B_0$ and contains the two-hit translates outside both exceptional sets. For an approximation $g$ to $y$ assume
\[
 E_S(y-g)\le\tau,\quad E_{B_0}(g)\le\tau,\quad E_{D'}(g)\le\tau,
 \qquad\tau=7\cdot10^{-14}.
\]
Since $y^2\le2(y-g)^2+2g^2$, at most $6\tau$ is lost. We obtain
\begin{equation}\label{eq:mass}
 E_A(y)\ge(P-W_1)/1.013366659-6\tau>.00002455973 .
\end{equation}
For comparison the original estimates \eqref{eq:published} and the preceding square calculation with $k=2$, giving a coefficient below $1.013365524$, force more than $6.227816$ ppm after the same two deletions. This compares the same square $y^2$ in the two calculations. \proofref{retained}

For these isolated endpoint pairs seek a count $C\ge|A|$ and an upper bound $V\ge0$ on $\rho_i g_i^2$ for $i\in A\setminus B_0$. We can charge the approximation error just once. Let $D$ be all two-hit translates. Since $D\setminus(B_0\cup D')\subseteq A\setminus B_0$, we have $E_D(g)\le 2\tau+VC$. Applying the square inequality below to $D$ gives
\begin{equation}\label{eq:cap}
 \frac{P-W_1}{1.013366659}\le E_D(y)\le (1+1/18730)(2\tau+VC)+18731\tau .
\end{equation}
Consequently $VC\ge\frac{18730}{18731}(p_*-b_1)/1.013366659-18732\tau>.00002455710854$. An upper bound $VC\le.00002455710854$ on arbitrarily late samples satisfying these hypotheses would contradict eventual separation by 156. We do not have that upper bound. \proofref{pairbudget}

\begin{proposition}[Cost of counting all surviving placements]\label{thm:cap}
Assume the bounds on $E_S(y-g)$ and $E_{B_0}(g)$ above. Suppose $E_S(y)\ge.99999965$ and $U_*\ge0$ bounds $\rho_i g_i^2$ on \emph{all} of $S\setminus B_0$. If $C$ counts at least $|S\setminus B_0|$, then $U_*C>.999999$. In fact, to have $U_*C\le.00002455710854$ one needs
\[
 C<\frac{|S\setminus B_0|}{40721}.
\]
\end{proposition}
\begin{proof}
For any $m>0$ the nonnegative square $((m+1)g_i-my_i)^2$ gives
\[
 E_S(y)\le(1+1/m)E_S(g)+(m+1)E_S(y-g).
\]
Set $m=4000000$ and use $E_S(g)\le\tau+U_*|S\setminus B_0|$. Substitution gives $U_*|S\setminus B_0|>.999999$. Both conclusions follow by multiplication. The same calculation with $m=18730$ on $D$ gives \eqref{eq:cap}. \proofref{shared}
\end{proof}

The normalization in the proposition is motivated by the limiting second moment in the proof of Song and Yue \cite[Lemma 3.1107]{src5}. It is an explicit hypothesis. Both upper counts \linkrow{I13} and \linkrow{I20} cover the entire retained sample because each retained mark is free of the small prime factors being tested. The second count removes additional residue classes at 24 primes. It cuts the coefficient of the leading term by a factor greater than 1150392, with boundary terms still to pay. Even the smaller of the two counts fails with the shared cap. One can instead bound the square just on the isolated endpoint pairs in \eqref{eq:cap}. That estimate is missing.

To reproduce the count comparison use the first width-156 pattern $H$, $S\subset(x,2x]$ in one class modulo $Q=73\cdot31\#$, and $Z\ge156$, $M\ge Z^{280}$. Here $31\#$ is the product of the primes through 31. Set
\[
 u=\prod_{156<q\le Z}(1-1/q),\quad L(d)=\lceil x/d\rceil,\quad
 W=\prod_{\substack{31<q\le151\\q\ne73}}q,\quad
 A_W=\prod_{q\mid W}(q-\nu_q(H))
\]
with prime $q$ and $\nu_q$ counting occupied residues. The upper counts for the retained sample are
\[
 2L(Q)u^{34}+4M^4,\qquad
 A_W\min\big\{L(QW),2L(QW)u^{34}+4M^4\big\}.
\]
The second applies the first in each allowed class modulo $QW$, also taking the trivial count. Direct multiplication gives $W/A_W=1150392.82\ldots$. For the orders in the table take $Z=\lfloor x^\beta\rfloor$, $0<\beta<1/2240$ fixed and $M=Z^{280}$. When $R\ge156$, isolated starts are at least $157+R$ apart. A later start inside the first window would have to be $n+156$, whose companion $n+312$ is prohibited. \proofref{wheel}

One other comparison, \linkrow{I12}, concerns an auxiliary square motivated by Kapila \cite[Section 8]{src16}. Suppose 34 vectors satisfy $\|F\|^2=I\le.999999664309128073$, $\langle F,v_i\rangle=J/34$, $J\ge1.004420411563409463$, $\|v_i\|^2=BJ/34$, $B\le.23602687$, and $\langle v_i,v_j\rangle=R'$ for $i\ne j$. For $\alpha=1.00442075$, expanding $\|\sum v_i-\alpha F\|^2$ gives $34\cdot33 R'\ge(2\alpha-B)J-\alpha^2 I$. If the auxiliary profile $K$ must satisfy $\langle K,u\rangle=R'$ and $\|u\|^2\le R'/8$, Cauchy--Schwarz forces $\|K\|^2\ge8R'>.00550296253$. This exceeds the allowance in \eqref{eq:mass} by a factor above 224. The conclusion depends on preserving these inner products. \proofref{trace}

\subsection{What the other gap counts measure}

The internal comparisons in Table~\ref{tab:internal} use several additional tests under the same supposition of finitely many gaps at most 154. For \linkrow{I2} the two-hit statement suffices. The interval and residue counts use the progression argument following \eqref{eq:published}. Each pattern gives a set of possible differences. A proposed list of recurrent gap sizes must intersect every such set. Branching on a member of the first missed set shows that five sizes cannot hit all 22 sets used for \linkrow{I2}. In \linkrow{I4} the analogous test is applied in blocks of 105 even sizes. For \linkrow{I2} keep differences at least 156. Since $208<312$ there can be no intervening prime. For \linkrow{I3}, the intersection of the reductions of four patterns is $\{0,10\}$ modulo 73, so there are 71 compatible starts. The blocks in \linkrow{I4} start at $b=254+210z$, $0\le z<4760$. They use 33 close marks $U\subseteq[0,154]$, at most one of which can be prime, and one distant mark $154+b+2h$, $0\le h\le27$. The 18 patterns in \texttt{GapStencils} give at least three distinct sizes per block by testing $b$ modulo $11\cdot13\cdot17$. Including the first six gives $6+3\cdot4760=14286$.

For \linkrow{I5} sum $\prod_{p\in\{17,19,23,29,31,73\}}(p-\nu_p(H))$ over 20 distinct tags modulo $30030$ in \texttt{GapRoster}. The compatible extensions give 75276 classes for gap 156. For the 33-mark patterns replace $\nu_p(H)$ by $\nu_p(U)$. The 44 tags of \texttt{GapBlockRoster} give 191760 extensions for \linkrow{I6}. There a label is $(i,(q-D_i)\bmod Q)$ for the right prime $q$ and a block of 78 even sizes ending at $D_i=312+156i$, $0\le i<6409$. Each extension has at least 3084 compatible indices in the finite residue test \texttt{GapIndexSieve}. Thus $N=191760\cdot3084=591387840$ labels require distinct occurrences, even when gap sizes coincide.

For each fixed $K$, use $K$ disjoint subintervals in the middle of $(x,2x]$. The progression argument gives $NK$ starts of gaps in $[158,10^6]$. By excluding unmarked sites we can force the $NK$ distinct immediate predecessors to have following gap above $10^6$. These predecessors exceed $x$ for large $x$ by the prime number theorem. All but at most one of the 75276 classes for gap 156 lie outside any one chosen class. We can therefore deduct $75275+2NK$ from the total of prime starts when bounding starts of gap 156 in that class. From the total with following gap at most $10^6$ the deduction is $75275+NK$. These are counts of starts, not counts of gap sizes. \proofref{labels}

\section{If I could recognize the composites, would that help?}\label{sec:screen}

Here I switch from the interval $(X,2X]$ to all primes $p\le x$. The cutoffs $x,y\ge2$ and the multiplier $m\ge1$ in the window test are integers. Write $H(x)=2C_2x/\log^2 x$. Among these primes $p$ let $\Count(x)$ count those with $p+2$ prime, $L(x)$ those with $\Omega(p+2)\le2$, and $A_b(x)$ those with $p+2=rq$, $q$ prime, and $r=1$ or a prime satisfying $r\le q^b$. Here $\Omega$ counts factors with multiplicity. Throughout $0<b<1$ and $\Count\le A_b\le L$. Bounds on the coefficients below mean upper limits or lower limits after division by $H(x)$.

\subsection{The price of changing a region of summation}

The following is a conditional experiment. Its purpose is to see which analytic estimates would have to change together to make a shorter interval accessible. It is important to specify the exact inputs. A bound on a signed sum over prime $d$ does not by itself give a bound on the sum of absolute errors over odd $d$. For instance, the estimate stated by K.~W. Zhu \cite[Lemma 6.1]{src8} concerns prime $d\asymp x^t$, $2/7\le t\le3/10-\epsilon$, and a common well-factorable weight of level $x^{1-5t/2-\epsilon}$. To bound $\sum_{d\le2x^{2/7},\,d\ {\rm odd}}|E_d|$ by duality we would need the corresponding bound on $\sum_d a_dE_d$ over that same larger set, uniformly in $|a_d|\le1$. For complex errors take $a_d=|E_d|/E_d$ when $E_d\ne0$ and zero otherwise. The argument in Zhu for the stated input is deferred. \proofref{dual}

Use Wei's delayed greedy coefficient \cite{src17}
\[
 K=3929839217556685433665497/2^{80}.
\]
Ibarra \cite[Section 10]{src9} obtains $3.187026454$ for the upper bound, with the factor two included in the twin constant. Here is the expression I tested for a revised upper bound. Set $R(t)=\min((1-t)/2,1-5t/2)$, $I_0=[.24589,.264]$, and put
\begin{align*}
 I&=\int_{I_0}\frac{\log((R(t)-.163)/.163)}{tR(t)}\,dt,\\
 J&=\int_{I_0}\int_{.12313}^{.163}\frac{.0175\,du\,dt}{tu(R(t)-u)},\\
 a_*&=\frac{27.4829+.016609302}{5e^\gamma}+\frac{.195422655864K}{5}\\
 &\quad-\frac25(.02495757+I+.008069424+J)+10^{-10}.
\end{align*}
I replace $5.81637e^{-\gamma}$ on the term of mass $.195422655864$ by $K$ and subtract the extra $2J/5$. Both changes require analytic justification. Split $I_0$ at $1/4$ and divide each resulting rectangle into a $4$ by $4$ grid. At the center $(h,k)$ of a cell put $l=R(h)-k$. By the arithmetic--geometric mean inequality,
\[
 \frac{hkl}{tu(R(t)-u)}
 \ \ge\ 4-\frac th-\frac uk-\frac{R(t)-u}{l}.
\]
The right side is affine and has mean one on that cell. Thus summing $.0175$ times area divided by $hkl$, rounding down to a multiple of $10^{-23}$ for each of the 32 cells, gives a rational lower bound on $J$. For $I$, on each branch $R(t)=A-Bt$ set $w=1-.326/R(t)$ and reverse the endpoints. The integrand becomes $\log((1+w)/(1-w))/(A-.326-Aw)$. Replace the numerator by $2(w+w^3/3+w^5/5+w^7/7)$, then truncate the product with the geometric series for the reciprocal denominator at degrees 18 and 12 on the left and right branches. All coefficients are nonnegative. Integration gives at least $.011800059+.0266325538=.0384326128$. For $e^\gamma>1.781072415$ use the lower bound $\sum_{i=1}^{16}1/i-\log16-1/32+1/(12\cdot16^2)-1/(120\cdot16^4)$ on $\gamma$ and the exponential series. Together these give
\[
 J\ge .00159551748790439539514,\qquad a_*<a=3.185801583783774282.
\]
Here is what it would take to apply that calculation to primes. For $p\le x$ prime, divide the distinct prime factors of $p+2$ into four half-open bands with successive endpoints $x$ raised to
\[
 .12313,\quad .163,\quad .211,\quad t,\quad .275.
\]
On integers with no factor below the first endpoint, write $i,j,k,l$ for the counts in the bands and $v=i+j$. The signed weight of \cite[Proposition 8.2]{src9} is
\[
 U_t=4+\ind_{i=0}-3v-2k-l+\binom v2+ik+(v-1)\ind_{i>0}.
\]
Give all other integers weight zero. Use $t_0=.24589$, $t_1=.264$. Let $d$ count the factors that moved from the fourth band to the third, with $d=0$ off the support. Substitution gives the exact identity $U_{t_1}-U_{t_0}=-d+id$. Each twin with $p+2\ge x^{.275}$ contributes five to $(U_{t_1})_+$. Put $N_0=\int_{I_0}\log((R(t)-.12313)/.12313)\,dt/(tR(t))$.

The following four estimates would suffice. Sums run over the same primes $p\le x$. The first two terms of $A_0$ retain the original signed estimate and corrections from the calculation in \cite[Section 10]{src9}.
\begin{align*}
 A_0&=e^{-\gamma}(27.4829+.016609302)-2(.02495757+.008069424)+5\cdot10^{-10},\\
 \limsup H^{-1}\sum U_{t_0}&\le A_0,\qquad
 \liminf H^{-1}\sum d\ge 2N_0,\\
 \limsup H^{-1}\sum id&\le 2(N_0-I-J),\qquad
 \limsup H^{-1}\sum(-U_{t_1})_+\le .195422655864K.
\end{align*}
Adding the terms with their signs and dividing by five gives $\limsup\Count/H\le a_*$. The omitted initial segment has at most $\lceil x^{.275}\rceil=o(H)$ starts. This proves the implication. I have not verified the four analytic inputs in Lean. In particular the third needs the additional rectangle and the fourth needs the product estimate. \proofref{grid}

I use three changes in the calculation of $L$. Each reduces the contribution charged to a different kind of prime product. The first two concern the triple and six-prime terms. The third concerns counting a single prescribed prime. I do not need the estimate for odd $d$ discussed in \linkrow{E19}.

Write $Q$ for the number of products $p+2=rsq$ with $r<s<q$ prime, counted with the following weights. Put $(t,u)=(\log_x r,\log_x s)$. The regions and weights are
\begin{equation}\label{eq:triplereg}
\begin{array}{c|c|c}
  \text{range of }t &\text{least }u&\text{weight}\\ \hline
  [1/12,1/3) & 1/3 & 1\\
  {[5/36,2/7)} & 2/7 & 1\\
  {[2/7,1/3)} & t & 2 .
\end{array}
\end{equation}
A product can occur in more than one row. The unsifted integral for each row, with endpoints $\alpha,\beta$ and lower limit $v$, is
\[
 M(\alpha,\beta,v)=
 \int_\alpha^\beta\frac{\log((1-t-v)/v)}{t(1-t)}\,dt .
\]
Let $M$ be the weighted total of these integrals.

\subsection{Letting different factors of the same number cancel}

Here is one part of the calculation which I can do without a distribution estimate. Apply Ibarra's decomposition \cite[Section 7.1]{src9} on the set of primes $p$ with $p+2\le x$ squarefree and all prime factors of $p+2$ at least $x^{1/12}$. Call the base-$x$ logarithm of a prime factor its size. Let $k,l,j$ count the factors in
\[
 [1/12,5/36),\qquad[5/36,2/7),\qquad[2/7,1/3),
\]
respectively. For a factor $q$ in the middle interval let $n_q$ be the number of factors in the first interval whose sizes, added to that of $q$, give less than $17/42$. Assign the product weight
\[
 w=3+\ind_{k=0}-2(k+l)+\binom{k}{2}+\sum_q n_q
            -\binom{(k-2)_+}{2}.
\]
For $k\ge2$, $w=\sum_q(n_q-2)$. We shall already have allowed $j$. The smallest nonnegative charge needed to cover the rest of $w$ is therefore
\[
 z=\left(\sum_q(n_q-2)-j\right)_+ .
\]
Use this definition of $z$ for every $k$. If $a=\sum_q(n_q-2)_+$ and $b=\sum_q(2-n_q)_+$, the saving over $a$ is exactly $\min(a,j+b)$. For example, take
\[
 p=7204993361,\qquad x=p+2=17\cdot19\cdot23\cdot29\cdot53\cdot631.
\]
Here $p$ is prime. The three middle factors give $n_q=3,3,0$ and $j=0$. Charging only the positive terms gives two. Adding first gives zero. This example proves strictness at a finite cutoff. It gives no estimate for the frequency of such products. \proofref{finitewitness}

Let $Z=\sum z$ and $D_0=\sum w$ on this set. Let $S$ count all the single factors in the third interval as specified below.
\begin{lemma}\label{thm:productcharge}
For every integer $x\ge2$,
\[
 D_0\le 4L+Q+S+Z .
\]
\end{lemma}
\begin{proof}
The preceding identity handles $k\ge2$. For $k=0$ or $1$ the weight is at most $4-2l$ or $1-l$, respectively. At most two factors cost at most four. If there are $m\ge4$ factors their sizes add to at least $m/3-k/4-7l/36-j/21$. This exceeds one if $k=0$ and $2l+j\le3$, or if $k=1$ and $l+j=0$. Thus $j$ suffices when $m\ge4$.

With three factors let $t<u<v$ be their sizes. Then $t<1/3$. When $k=1$ we only need to consider $u\ge1/3$, covered by the first row of \eqref{eq:triplereg}. When $k=0$ and $t<2/7$, two middle factors suffice. Otherwise $u\ge2/7$ gives the second row and either $j\ge1$ or the first row. For $t\ge2/7$ we have the last row with weight two and the factor $t$ counted by $j$. The fourth unit comes from $u<1/3$ or the first row. Summing gives the assertion. \proofref{signedcount}
\end{proof}

\subsection{Three integrals in the product estimate}

\begin{lemma}\label{thm:exactmass}
$M<1.213997009798503$. In particular $3.26566M<3.964501475019$.
\end{lemma}
\begin{proof}
For $z=t/(1-t)$ we have $dz/z=dt/(t(1-t))$. In the first two rows let $c=(1-v)/v$. The numerator is $\log c+\log(1-z/c)-\log(1+z)$. In the last row it is $\log(1-z)-\log z$. For even $n$ put
\[
 P_n(z)=-\sum_{j=1}^n z^j/j,
 \qquad J_n(z)=-\sum_{j=1}^n z^j/j^2 .
\]
The derivative of $P_n(z)-\log(1-z)$ is $z^n/(1-z)$. The difference vanishes at zero. Thus a primitive of an upper bound for the transformed integrand is
\[
 \begin{cases}
 \log c\log z+J_n(z/c)-J_n(-z) & (v\text{ constant}),\\
 J_n(z)-\tfrac12\log^2 z & (v=t).
 \end{cases}
\]
Subtract endpoint values at $n=56$. To enclose each remaining $\log y$ with $y\ge1$ put $w=(y-1)/(y+1)$ and use $2\sum_{j=0}^{55}w^{2j+1}/(2j+1)$ with an upper allowance of $2w^{113}/(1-w^2)$. The rational upper sum is less than $1213997009798503/10^{15}$. \proofref{exactmass}
\end{proof}

For the three-prime terms use the single-prime levels
\[
 d(v)=\min(1-v,(2+3v)/5),\qquad
 \widehat d(v)=\min(1-v-5/24,(2+3(v+1/5))/5).
\]
Take $d_*$ to be the largest $d$ and $D_*$ the largest of all six levels evaluated at $t,u,1-t-u$. I test a change to Ibarra's box calculation \cite[Lemma 7.1]{src9}. Replace the initial price $g=3.26566$ by $K$. For the second deduction to apply, that price would have to bound each triple box with $n-2$ free of prime factors below $x^{1/5}$ before the Buchstab subtraction. An estimate restricted to prime $n-2$ would not suffice. The two deductions are
\[
 \max\{0,K-2/d_*\},
 \qquad \frac{5z^2}{(3+z)(2+z)(1+z)},\quad z=\max(0,5D_*-3).
\]
At every point take the larger deduction, using $3.2506868<K$ in the first. Integrate the result against $dt\,du/(tu(1-t-u))$ over the three regions in \eqref{eq:triplereg}, in each case imposing $t<u<1-t-u$ and keeping the listed weight. I obtain at least $.0100926829804$.

Here is the rounding rule. Put $N=5040$ and $k=N-i-j$. Retain the open squares indexed by $i,j$ with $j>i$, $i+2j+3\le N$ and satisfying the bounds in \eqref{eq:triplereg}. In units of $1/N$ the three intervals for the exponents are $[i,i+1],[j,j+1],[k-2,k]$. For each level take the smaller of the two affine lower bounds on the corresponding interval, then maximize over the three intervals. The second deduction is increasing on $0\le z\le1/8$. Round the larger deduction down to units of $10^{-9}$, divide by the product of the three upper endpoints and multiply by $1/N^2$. Round this credit down to units of $10^{-13}$. The three sums over $396{,}270$, $402{,}930$, and $42{,}960$ squares are $53934153208$, $36336758568$, and $5327959014$ in those units. The last is counted twice. \proofref{triplegrid}

For the six-prime term I remove just one marking of a product that has already earned an offset in the count of Ibarra \cite[Section 7.1]{src9}. Use the actual base-$x$ logarithms $r,s,t,d,y,z$ of the six factors to choose the markings. Only in the limiting integral do I put $z=1-r-s-t-d-y$. Use
\[
 1/12<r<s<t<5/36<d<2/7<z<1/3,\qquad t+d<17/42,
\]
and either $5/36<y<d$ or $s<y<t$. Sorting recovers the marking uniquely. Put $P=r+s+t+d$ and $V=P+1.078s$. In each line require $V$ to exceed every entry on the right.
\[
\begin{array}{l|l}
 d<1/4<s+t & 19/32,\ (1+d)/2,\ 1-3(s+t)/2\\
 d<1/4,\ s+t<1/4<s+d &19/32,\ (1+d)/2,\ (1+s+t)/2,\ 1-3(s+d)/2\\
 d>1/4 &1-3d/2 .
\end{array}
\]
The purpose of the three cuts is to bound the level $D$ in Li \cite[(48)]{src39} by $V$. For the level comparison use \cite[(5.7)--(5.8)]{src38} and, when $d>1/4$, \cite[Section 7.1]{src9}. Since $P<2\cdot5/36+17/42$ and $s<5/36$, $(1-P)/s>2$. Where $D>P$, Li's formula \cite[(49)]{src39} and the Buchstab bound in \cite[Lemma 2.10]{src40} give a switched coefficient at most $3.26566\cdot .567144/s$, below $2/(D-P)$. This selects the switched term even when both estimates apply. The six regions contain 667 open simplices with disjoint interiors. For each I multiply its volume by $16/(5rstdyz)$ at the centroid and round down to a multiple of $10^{-14}$. The tangent plane lies below the integrand by the same product inequality used for $J$, now with six factors, and has the same mean as its value at the centroid. The sum gives a lower bound of $.01670483142510$ for this integral. Both the volume and the disjointness are checked in Lean. Dividing by $16/5$ gives the bound on the unscaled integral. I make no assumption that a sieve coefficient exceeds $16/5$. \proofref{sixgrid}

\subsection{When a product has paid for its own deduction}

I can get a second saving from products on which the preceding rule saves nothing. There are two ways this happens. A large middle factor can fail to link to all but one of the small factors. Or the fourth small factor can be too large to link to the only middle factor. In either case one of the positive marks is unnecessary.

To make the accounting exact, call a small factor linked to a middle factor $q$ when their sizes sum to less than $17/42$. On any product define two indicators.
\begin{enumerate}
\item $U=1$ if $j\ge1$ and some middle factor links to all $k$ small factors, with $k\ge3$.
\item $V'=1$ if either $j=0$ and there are middle factors with at least three links and at most one link, respectively, or $j\ge1$, $k=4$ and the unique middle factor has exactly three links.
\end{enumerate}
Set the indicators to zero otherwise. In the first alternative for $V'$ the third band is empty. In the second, the unique middle factor misses a small factor. Thus $U$ and $V'$ cannot both be one. Each indicator implies $a\ge1$ and $b+j\ge1$. The identity $a-z=\min(a,b+j)$ proves
\[
                 z+U+V'\le a .
\]
This is an inequality on the factors of each individual $p+2$. It remains true after summing. I use the indicator once, even if several factors meet its test. \proofref{addedcharge}

Here are the extra integration regions. In all three keep $1/12<r<s<t<5/36<d<2/7$, $t+d<17/42$ and the three level cuts above. In this display $z$ again denotes the sixth size. Each row specifies the additional restrictions.
\[
\begin{array}{c|c|c|l}
 k&\text{position of }y&\text{position of }z&\text{failed link}\\ \hline
 3&5/36<y<d &d<z<2/7 &s+z>17/42\\
 4&t<y<5/36 &d<z<2/7 &s+z>17/42\\
 4&t<y<5/36 &2/7<z<1/3 &y+d>17/42
\end{array}
\]
The first two rows have $j=0$. Only $r$ can link to $z$, whereas $r,s,t$ all link to $d$. The last has $j=1$ and only $y$ fails to link to $d$. The order in each row identifies all six primes, so there is no choice of a second marking. In the last row $d>17/42-5/36>1/4$. The seven nonempty pieces give 241 more open simplices. The same level comparison selects the switched term. The sum at the reference scale $16/5$ is at least $.00076663600782$. This is a geometric estimate. To use it we still have to bound the sum on the products \emph{left over} after removing those marks. \proofref{addedcells}

The extra room lets us drop the second deduction in the triple estimate. On the same mesh, using only $\max(0,3.2506868-2/d_*)$, I get the integers $47015017337$, $28359999183$ and $4881132978$. Twice the last plus the first two gives $85137282476$ units of $10^{-13}$. Thus the direct integral is at least $.0085137282476$. At this price the estimate at $K$ need only apply when the product minus two is prime. \proofref{directgrid}

\subsection{An integral that can be checked separately}

The count $S$ sums the number of prime divisors of $p+2$ in $[x^{2/7},x^{1/3})$ for each $p\le x$ prime for which every prime divisor of $p+2$ is at least $x^{1/12}$. To reduce the charge for $S$, keep the original level $D=11/20$ of \cite[Section 7.3]{src9}. At $s=i/320$, $833\le i\le959$, choose $r$ from the accompanying table, where $3\le r\le4$ and $r(1-1/s)\ge2$. The deduction from \cite[(5.1)]{src9}, with $K_*=6.54$ and $\phi_0=2$, is
\begin{align*}
 B(s,r)={}&-\int_2^{r-1}\frac{\log(w-1)}w\,dw
    +\frac12\int_{1-1/s}^{1-1/r}\frac{\log(rw-1)}{w(1-w)}\,dw\\
 &-\frac{6.54}{14}\{(r+s)\log(r/s)-2(r-s)\}.
\end{align*}
Define $h(x)$ as the largest of zero and the values $B(s,r)$ for which $1\le x\le s$.

\begin{lemma}\label{thm:stepintegral}
At the same level the integral in \cite[(7.3)]{src9} with this choice of $h$ satisfies
\[
 W=2\int_{.29}^{1/3}\frac{h(12(D-t))}{t(D-t)}\,dt>.0039684926 .
\]
\end{lemma}
\begin{proof}
On $1/r\le u\le1/s$, $u/(2-2u-1/s)\le4/7$. Write $a=\log(ru)$, $b=\log(su)$. Differentiating $(ab+a+b+2)/u$ gives $-ab/u^2$, which evaluates the last integral in (5.1) exactly.

Divide each remaining interval into 16 equal parts. On a part $[l,v]$ with midpoint $m$ the first integrand lies below its tangent at $m$. For the second integral use the chord of $\log(rw-1)$ and the tangent to $1/(w(1-w))$. The product of the slopes is nonnegative. Dropping the quadratic term in $w-m$ leaves an affine lower bound with mean
\[
  \frac{\log(rl-1)+\log(rv-1)}{2m(1-m)} .
\]
Use the first four terms of the preceding logarithm series with the same geometric remainder. For each resulting lower bound $b_i$ rounded down in units of $10^{-8}$ use the interval $(2112-i)/3840\le t\le(2113-i)/3840$. There $t(D-t)$ takes its largest value at the left endpoint. Thus $W\ge\sum_i7680b_i/(i(2112-i))>.0039684926$. \proofref{stepintegral}
\end{proof}

\subsection{A second way to pay for the twin estimate}

For \linkrow{E20} I can dispense with the proposed product coefficient $K$. I keep Li's price $g=5.81637 e^{-\gamma}$ and ask for a larger saving from the positive pairs instead. This trade is specific to the twin calculation.

In \cite[(9.3)]{src9} the inner integral runs from $\max(1,R(t)/.12313-1)$ to 3 against $ds/s$. On $.21\le t\le .275$ the lower endpoint lies between 1 and 2.3. Above 2.3 use the larger of the old step function and the new one, keeping the old function elsewhere and in (9.4). For $760\le i\le959$ let $s_i=i/320$ and set $s_{759}=2.3$. Extend the preceding table down to $s_{760}=19/8$, the point at which the bound $4/7$ used above becomes tight. Write $r_i$ for its second parameter. The old and candidate integrals on $[2.3,3]$ satisfy
\begin{align*}
 H_0&=\sum_{j=23}^{28} h_j\log((j+1)/j)<.002184152,\\
 H_1&=\sum_{i=760}^{959} B(s_i,r_i)\log(s_i/s_{i-1})>.00251905,
\end{align*}
where $10^5(h_{23},\ldots,h_{28})=(1680,1445,1105,730,372,100)$. The candidate vanishes above $s_{959}$.

Let $d\nu=dt/(tR(t))$. For the three original occurrences of this integral and the extension of the third, put
\begin{align*}
 C_0&=\sum_{b\in\{.275,.211,.24589\}}\int_{.21}^b d\nu\ge1.1508353,
 & C_1&=\int_{I_0}d\nu\ge.1965519,\\
 F&=.0175\int_{I_0}\log\frac{.283199}{R(t)-.12313}\,d\nu>.0005895 .
\end{align*}
Here $F$ is the part below 2.3 on the added interval. Integrate $d\nu$ on a branch $R(t)=A-Bt$ from $l$ to $v$ as $A^{-1}\log(vR(l)/(lR(v)))$. For $F$ split $I_0$ at $.247945,.25,.257$. On each part use the largest $tR(t)$ and the tangent to the logarithm of the ratio at the midpoint. Its slope term integrates to zero. Thus
\[
 C_0(H_1-H_0)+C_1H_1+F>.00147003 .
\]
Here is a way to check that the extra pairs are counted exactly once. The uncorrected price on the added rectangle is $N_0-I$. Indeed, an antiderivative in $u$ of $1/(tu(R(t)-u))$ is $\log(u/(R(t)-u))/(tR(t))$. Evaluating at the two endpoints gives the difference. The discrete count on the same rectangle is $\sum id$, by choosing one divisor from each of two disjoint bands. \proofref{paircharge}

Let $\Delta$ be the saving in the preceding display. Two estimates suffice, with all sums over $p\le x$ prime,
\begin{align*}
 \limsup H^{-1}\sum \big(U_{t_0}-d+(-U_{t_1})_+\big)
  &\le A_0-2(N_0+\Delta)+.195422655864g,\\
 \limsup H^{-1}\sum id&\le 2(N_0-I-J).
\end{align*}
For the first it would suffice to deduct $2C_0(H_1-H_0)$ from the bound on $\sum U_{t_0}/H$, add $2(C_1H_1+F)$ to the lower bound on $\sum d/H$ and pay $g$ in the switched term. The pooled version also allows errors of opposite signs to cancel at the same $x$. Adding the two inequalities cancels $N_0$. It gives
\[
 \limsup\Count/H\le 3.186386651492895-2\Delta/5.
\]
The initial target $3.1858547324$ needs only $\Delta=.001329797732238$. At $.00147003$ the new upper coefficient is $3.185798639492895$. Lean verifies the integral identity, the counting identity and these implications. The two displayed estimates for prime sums remain to be proved. \proofref{reprice}

\subsection{Using two of the four primes as one variable}\label{sec:groups}

Here is a way of reaching the original target in \linkrow{E20} without assuming $K$ for the product or asking for the extra $\Delta$. There is a different estimate to prove. In the four-prime part of the switched sum I would like to choose which primes to group \emph{after} finding their sizes.

Let $a<b<c<d$ be positive with $a+b+c+d=1$. Use the four bands at $t_1$ and add a fifth band $(.275,1)$. A string such as $02101$ says how many of $a,b,c,d$ lie in each band, in order. Ignore the walls in these integrals. Use the same nonnegative multiplicity $m=(-U_{t_1})_+$ as in \cite[(9.1)]{src9}. The variables are already ordered, so there is no factorial divisor. Below, $\int_* f$ means the sum of the integrals of $mf/(abcd)$ against $da\,db\,dc$ for
\[
 02101,\ 11101,\ 10201,\ 01201,\ 03001,\ 10111,\ 02011,\ 11011,\ 01111.
\]
The candidate short variables have exponents $w\in\{d,a+b,a+c,b+c\}$. Following the direct part of \cite[Lemma 7.1]{src9}, put
\[
 D(w)=\min(1-w,(2+3w)/5),\quad
 T(w)=\min(48w-17,31-80w),\quad
 G=\frac{131}{2000}\max_w T(w)_+ .
\]

\begin{lemma}\label{lem:grouped}
If $f$ is an integrable price with $f\le g$ and $f\le2/D(w)$ whenever $T(w)>0$, then
\[
  \int_* f\ \le\ g\int_*1-.00331179270298 .
\]
\end{lemma}
\begin{proof}
Where $T>0$ we have $17/48<w<31/80$, $49/80<D\le5/8$ and $T=80D-49$. Since $g>3.2655$, multiplying by $D$ and checking the resulting concave quadratic at both endpoints gives $(131/2000)T\le g-2/D$. Thus $f+G\le g$. For the three size inequalities of Section~\ref{sec:packing}, write $u$ for the actual exponent in $[w,w+\zeta/2]$. Capacities $w-\zeta,D-w-3\zeta,0$ allow the square-prefix test at level $D-4\zeta$. They also leave room to add an exponent at most $\zeta/2$ to the third capacity at margin $\zeta/40$. \proofref{togetherprice}

To integrate $G$ from below, split each chamber by planes and use open tetrahedra. Within one tetrahedron choose one $w$. The affine interpolation of $T(w)$ from its four vertex values lies below $T(w)$ since $T$ is concave. Use only nonnegative vertex values. If $\alpha a+\beta b+\chi c+\delta d\le h$ at the vertices, with positive coefficients, then throughout the cell
\[
 (abcd)^{-1}\ge256\alpha\beta\chi\delta/h^4 .
\]
Multiply this lower bound by the volume and by $131/2000$ times the mean of the four values of $T$. Rounding each result down to units of $10^{-14}$ before applying the multiplicity gives $331179270298$ units. Lean checks the determinants, the separating planes and all 453 cells. Coverage of a whole chamber is unnecessary since $G$ is nonnegative. \proofref{togethercell}
\end{proof}

What has to be checked before using a product of two primes? Suppose an interval of primes $r$ in $(V/2,V]$ has discrepancy at most $CV/\log^A V$ on every subinterval for a fixed modulus $q$, uniformly in the reduced residue. Here discrepancy means the absolute difference between the count in that residue and the count coprime to $q$ divided by $\phi(q)$, after requiring coprimality to an auxiliary integer $h$. Take primes $p\in(U/2,U]$ with $p<r$, $N/2<pr\le N$ and $UV\le4N$. Fixing $p$ leaves an interval in $r$. If $(p,qh)>1$ the two terms are both zero. Otherwise multiply the residue by $p^{-1}\bmod q$. Sum over at most $U$ choices of $p$. Unique factorization counts each product once. With any pair present, $N\le V^3$, so the product discrepancy is bounded by $4\cdot3^A CN/\log^A N$. This verifies the passage from the one-prime estimate to the two-prime estimate needed for \cite[Definition 4.3]{src38}. \proofref{togetherSW}

Let $M_0$ be the mass left over outside these chambers. The required estimates on the product side are
\[
 M_0+\int_*1\le .195422655864,\qquad
 \limsup H^{-1}\sum(-U_{t_1})_+\le gM_0+\int_* f .
\]
Retain the estimate for $\sum id$. With the original two signed estimates the upper coefficient is at most $3.185724292952299$. With the extra $\Delta$ it is at most $3.185136280952299$. Indeed, the saving in Lemma~\ref{lem:grouped} is divided by five in the upper bound. The integrals alone do not give the second estimate. It requires the sieve on the chosen product ranges and control of the total error, including the cost of separating the ranges. \proofref{togetherbound}

\subsection{Three conclusions from one set of estimates}\label{sec:products}

The finite assertion in Lemma~\ref{thm:productcharge} leaves the distribution estimates to be supplied. Here is precisely what I used. In the order $1,\ind_{k=0},\binom{k}{2},\sum n_q,k+l,\binom{(k-2)_+}{2}$, require the following coefficients for the sums over the specified support.
\[
\begin{array}{c|rrrr}
 \text{lower} &6.737438&4.01209883&.875193&2.200036\\
 \text{upper, last two only} &8.336202&.031710&&
\end{array}
\]
These are the component values and rounding allowances in \cite[Sections 7.1--7.2]{src9}. They give $\liminf D_0/H\ge10.59552783$ by substitution with multipliers $3,1,1,1,-2,-1$. I used the weaker subtotal $10.59552483$ in an earlier calculation. Keeping the last $.000003$ raises each of the three lower bounds by $.00000075$. \proofref{exactpool}

Use the same $g=5.81637 e^{-\gamma}$ as in \linkrow{E20} to price the removed regions only. Write $V_0$ for the sum of the unscaled integrals over the original and additional regions. Thus $(16/5)V_0\ge.01670483142510+.00076663600782$. Take $J_* = .0085137282476$ for the direct calculation and $.0100926829804$ for both deductions. Put $\bar M=1.213997009798503$ and $B_*=9.0727893226$. In addition to the six component estimates require, up to $o(1)$,
\begin{align*}
 S/H&\le .111039+1.169696-W,\qquad Z/H\le .245969-gV_0,\\
 Q/H&\le KM-J_* .
\end{align*}
The last line follows if each of the three prime-product sums admits its own integral deduction above. The bound on $Z$ concerns the remaining charge on \emph{all} cofactor types. An integral over the six-factor region does not prove it.

For \linkrow{E21} the last two charges need only satisfy a single bound. If $(Z+Q)/H\le .245969+KM-z+o(1)$, then
\[
  4\liminf L/H\ge B_*+.000003 - K\bar M+z .
\]
Even without the last $.000003$, $z=.02619746520456$ suffices for the initial target $1.2881656798$. With both deductions the remaining saving required is at most $.01610478222416$. \proofref{jointprice}

I get $3.26565567<g<3.26565611$. For the lower bound on $g$ put $T(t)=t/2-t^2/12$. The derivative of $\log(1+t)-t/(1+t)-T(t)+T(t/(1+t))$ is $t^4/(6(1+t)^3)$. Summing at $t=1/j$, $j\ge16$, gives $\gamma\le\sum_{j=1}^{16}1/j-\log16-T(1/16)$. This yields $\gamma<.577215793$ and $e^\gamma<1.781072647$. The other direction uses the earlier lower bound for $e^\gamma$. Consequently $g V_0\ge .01782993646422$. \proofref{common}

For \linkrow{E22} and \linkrow{E23} require in addition $(L-A_b)/H\le K\log(1/b)+o(1)$ at the respective cutoffs. Substituting $z=.01782993646422+J_*$ and subtracting gives the following lower bounds on the three limit inferiors.
\[
\begin{array}{l|ccc}
 \text{triple estimate}& L/H&A_{.75}/H&A_{.6744}/H\\ \hline
 \text{direct}&1.288202979676815&.353038660935258&.007653837892488\\
 \text{both deductions}&1.288597718360015&.353433399618458&.008048576575688
\end{array}
\]
The direct calculation already exceeds the original target in each column. The second row uses a stronger estimate on triple products. Both rows require the bound on $Z$. \proofref{addedprices}
The excluded products have the two-prime form treated in \cite[Sections 6--7]{src17}. Applying $K$ to the three-prime products in $Q$ takes an additional argument. The reference entries in \linkrow{E22} and \linkrow{E23} round the expressions in \cite[Sections 10.2--10.3]{src10} upwards. \proofref{supply}

\subsection{Where the two product estimates meet}\label{sec:packing}

Can we use Wei's price $K$ on both sides of the calculation? Wei \cite[Sections 3--6]{src17} works with two primes. For the three-prime count I can put the two larger ones in a single variable $m=sq$. The map $(s,q)\mapsto m$ is injective on $s<q$ by unique factorization. Thus the indicator of \emph{any} set of these pairs gives a coefficient at most one on $m$. This works on a product of independent ranges for $r$ and $(s,q)$. A condition involving $r$ as well must still be separated. \proofref{paircolumn}

In every row of \eqref{eq:triplereg} the first prime has size in $[1/12,1/3)$. On the twin side, $(-U_{t_1})_+$ vanishes if $i+j+k+l\le2$, by substitution. Wherever it is positive the least prime divisor has size in $[.12313,.275)$. We can make these choices \emph{before} testing whether the product minus two is prime. In particular both calculations have the medium prime variable in Wei's argument. \proofref{shortprime}

Here is the part of the distribution argument concerning sizes. Use logarithms to base $X$ on a product interval of size $X$. Let $u$ be the exponent of the upper endpoint for the short prime and let $0<\zeta\le10^{-5}$, $2\zeta\le u\le1/3+\zeta/2$. It suffices that the exponent for the interval be between the size just obtained in base $x$ and that size plus $\zeta/2$. Write $a,b,c$ for exponents of the three modulus factors in Pascadi \cite[Proposition 4.4, (4.15)]{src38}. We need
\[
 a\le u-\epsilon,\qquad 2u+b+2c\le1-15\epsilon,\qquad
 2u+5b+2c\le2-40\epsilon .
\]

\begin{lemma}\label{lem:packing}
Write $F(D)$ for the test $\sum_{i<j}t_i+2t_j\le D$ at every position of a list of nonnegative exponents. Each of the following lists can be partitioned among the three groups with $\epsilon=\zeta/40$, even after adjoining one more exponent in $[0,\zeta/2]$.
\begin{enumerate}
\item At most two entries, each at most $1/5-\zeta$.
\item A list satisfying $F(1/2-2\zeta)$.
\item A list satisfying $F(D)$, where $D=\ell-2\zeta$, $1/2\le\ell\le5/8$. A selected sublist has sum at most $b\in[2\ell-1,(2-2\ell)/3]$ and its complement satisfies $F(D-b)$.
\item A list satisfying the same $F(D)$, with first entry at most $b_-=2\ell-1$. A prefix of the remaining list satisfies $F(1-\ell-2\zeta)$. The entries after that prefix are at most $t$, where $t\ge0$ and $8\ell+3t\le5$.
\end{enumerate}
\end{lemma}
\begin{proof}
I use Wei's greedy packing \cite[Section 3]{src17}. Two groups whose capacities sum to $D$ suffice for $F(D)$. At a failure both remaining capacities would be smaller than the current entry. In case 1 put the entries in groups two and three for $u\le1/5$, and in one and two otherwise. In case 2 use one and three with first capacity $a=u-\zeta$. In all cases before the final attachment the last two inequalities hold with $2\zeta$ in place of both losses.

In case 3 take $a=u-\zeta$ and $c=D-a-b$. If $c\ge0$ put the selected entries in the second group and use the two-group rule on the complement. The two expressions to bound are $2D+2\zeta-b$ and $2D+2\zeta+3b$. If $c<0$, use the full list and capacities $a,D-a,0$. The second expression decreases. The first becomes $2u+D-a\le23/24-\zeta/2$.

In case 4 start with $b=b_-$. Use the same repair if $c<0$. Otherwise assign the first entry to group two and the prescribed prefix to groups one and three. Then fill all three greedily. If an entry $s$ does not fit, write $A,B,C$ for the remaining capacities. Since $2s\le A+B+C$ and $A<s$, we may transfer $s-B$ from the third group to the second. Put $s$ there and finish with groups one and three. The rest satisfies the two-group rule. The increase in $b$ was at most $t\le(2-2\ell)/3-b_-$. Finally put the extra exponent in the third group. This increases both expressions by at most $\zeta$. \proofref{packing}
\end{proof}

\paragraph{What is left to prove.}
For $d=d_1d_2d_3$ odd, let $R$ count the terms in a box with $rm\equiv2\bmod d$, using the chosen weights on $m,d_1,d_2,d_3$. Write $R_0$ for the same sum with the indicator replaced by $\ind_{(rm,d)=1}/\phi(d)$. We use the prime-indicator case of the convolution estimate in \cite[Proposition 4.4]{src38} as an external input. On dyadic ranges require the stated support, roughness and size conditions, $rm\asymp X$, and coefficients bounded by one in absolute value. For fixed $\epsilon>0$ and any fixed $B$ we require $|R-R_0|\le X/\log^B X$ for all sufficiently large $X$. The constant can be absorbed by increasing the exponent first. \proofref{residue}

For each of the four counts use a nonnegative linear combination of such boxes with multipliers $\lambda_i$, allowing signed coefficients inside the boxes. For a given $x$ it suffices to cover the charge at each integer $n=rm-2$ surviving a test for odd divisors up to some $b$ with $b^3\le x$, allowing all $n\le b$ and an explicit remainder $E(n)$. Then the count is at most
\[
 \sum_n E(n)+\sum_i\lambda_i R_{0,i}
       +\sum_i\lambda_i X_i/\log^B X_i .
\]
Indeed, every prime survives. Sum the pointwise inequalities and apply the estimate term by term. The last sum must be small even when the number of terms grows. The finite identities and the implication for limits are checked in Lean. \proofref{ledger}

What I have not done is exhibit these covers at the required costs. For each $\delta>0$, choose a fixed margin and $B$, then require boxes at arbitrarily high minimum scale for all sufficiently large $x$. The last sum must be at most $\delta H$. The first two sums together must be at most $(c+\delta)H$, where $c=.195422655864K$ for the twin charge and $c=KM_i-J_i$ for each triple row, with $J_i$ its integral deduction. This includes the cost of separating boundaries. Lemma~\ref{lem:packing} alone gives no estimate for those sums.

If these four tests succeed we may combine the two changes to \linkrow{E20}, retaining the other hypotheses on the signed and pair sums. This gives
\[
 \limsup\Count/H\le a_*-\tfrac25(.00147003)
       <3.185213571783774282 .
\]
Here $a_*$ already uses the additional rectangle. Neither that rectangle nor the new saving has been subtracted twice. The three other tests supply the triple bound used for \linkrow{E21}. \proofref{combined}

\subsection{What if I charge only the shortfall?}\label{sec:unpaid}

The preceding calculation pays for separate events which can occur at the same $p$. This can cost too much even after the cancellation in Lemma~\ref{thm:productcharge}. I tried adding the terms first.

\begin{proposition}
In the calculation of \linkrow{E20} the two nonnegative charges $id+(-U_{t_1})_+$ can be replaced by
\[
 C_{20}=(d-U_{t_0})_+ .
\]
In \linkrow{E21} the entire charge $Q+S+Z$ can be replaced by $\sum C_{21}$, where $C_{21}=w_+$ on the support of $w$ with at least three distinct prime factors of $p+2$, and is zero elsewhere. Neither change increases the charge at any prime. Each decreases the total strictly for some $x$.
\end{proposition}
\begin{proof}
For the upper bound retain $U_{t_0}-d$ and raise it to zero whenever it is negative. A twin above the initial cutoff still contributes five. The difference between the old and new charges is
\[
 id+(-U_{t_1})_+-(d-U_{t_0})_+=\min\{id,(U_{t_1})_+\},
\]
since $U_{t_1}=U_{t_0}-d+id$. For the lower bound, a product on the support with at most two prime factors contributes at most four to $D_0$ and is counted by $L$. For any other product we need only cover $w$, which costs $w_+$ at most. The earlier charges are nonnegative and already cover $w$ at each such product. Thus
\[
 \begin{aligned}
 5\Count(x)&\le5\lceil x^{.275}\rceil+\sum_{p\le x}(U_{t_0}-d)+\sum_{p\le x} C_{20},\\
 D_0&\le4L+\sum_{p\le x} C_{21}.
 \end{aligned}
\]
For $p=1596202367$, $x=p+2=17\cdot19\cdot23\cdot29\cdot31\cdot239$, we have $i=5$, $d=1$, $U_{t_0}=2$. A charge of five becomes zero. For $p=5003$, $x=p+2=5\cdot7\cdot11\cdot13$, we have $j=1$ and $w\le-2$. The single-factor charge alone costs one and $C_{21}=0$. Both starts are prime. \proofref{clipfees}\proofref{clipsamples}
\end{proof}

The examples give no positive lower bound on the asymptotic saving. They do give alternative targets for an estimate. For \linkrow{E20} it suffices to bound the two sums divided by $H$, in the limit superior, by $A_0-2(N_0+\Delta)$ and $2(N_0-I-J)+.195422655864K$, respectively. For \linkrow{E21} keep the lower bound $10.59552783$ for $D_0/H$. The upper bound needed for $\limsup\sum C_{21}/H$ is strictly less than
\[
  10.59552783-4(1.288597718360015)=5.441136956559940 .
\]
The three costs with both deductions and the enlarged region suffice. \proofref{clipprices}

Here is how I check a proposed set of boxes for either charge. Write $C(n)$ for the charge before testing the primality of $n$, with $C(n)=0$ outside $[1,x]$. For every nonzero charge the least prime factor of $n+2$ has size in $[1/12,1/3)$. For $C_{20}$ this follows from the support of the old charge. For $C_{21}$ three distinct prime factors already give the strict upper bound. Thus the same packing lemma applies. \proofref{cliprange}

Let $F(n)$ be the indicator of survival in the odd-divisor test above and let $R_i(n)$ denote box $i$ restricted to $rm-2=n$. Allow real multipliers of either sign. The smallest nonnegative remainder at $n$ is
\[
 E(n)=\left(C(n)F(n)-\sum_i\lambda_i R_i(n)\right)_+ .
\]
Sum over $[1,x]$ and the supports of all the boxes, counting each $n$ once. This includes any negative contributions outside the target interval. Hence
\[
 \sum_{p\le x}C(p)\le
 \sum_n E(n)+\sum_i\lambda_i R_{0,i}+\sum_i|\lambda_i|\,|R_i-R_{0,i}|.
\]
This is a finite inequality. \proofref{clipplan}

For fixed positive margin and $B$ the distribution input above gives, for all sufficiently large $x$, the simultaneous bound $|R_i-R_{0,i}|\le(x+X_i)/\log^B x$ at every admissible scale. If $X_i^4\ge x$, use exponent $B+1$ and $\log X_i\ge(\log x)/4$. Otherwise the three modulus inequalities give $d_1d_2d_3$ on scales with product at most $X_i^{5/8}$. Counting the terms gives $|R_i-R_{0,i}|\le4X_i^2\le4\sqrt{x}$. \proofref{allscales}

Consequently it suffices, for each $\delta>0$, to find plans of fixed positive margin and some fixed $j\ge0$ with
\[
 \sum_n E(n)+\sum_i\lambda_i R_{0,i}\le(c+\delta)H,\qquad
 \sum_i|\lambda_i|(x+X_i)\le x\log^j x
\]
for all sufficiently large $x$. Take $B=j+3$. The error is $o(H)$. The two plans may differ. I have proved the reduction and have not obtained plans attaining the two prices. \proofref{bothplans}

\subsection{When a sieve drops a prime from the calculation}\label{sec:tree}

The preceding test pays for any failure to cover an integer. Here is a version in which the covering inequality is automatic. Its other two costs are still to be estimated. I use Wei's first-exit argument \cite[Section 2]{src17} and allow the two sieves in Ibarra's subtraction \cite[Lemma 7.1]{src9} to use different cutoffs.

Fix a candidate $n$. Test distinct odd primes less than $n$ in decreasing order. Divide the list into three successive parts $A,B,C$. Start the upper sieve on $C$. Use $A$ for the primes whose contribution we will subtract. The middle part $B$ contains the primes between the two cutoffs.

For a list $S$ put $P_g(S)=\prod_{\ell\in S}(1-g_\ell)$, where $0\le g_\ell\le1$. Expand the product recursively, taking the branch with coefficient one and the branch with coefficient $-g_\ell$. To get an upper sum $U_g$, allow the omission of negative branches. To get a lower sum $L_g$, allow the omission of positive branches after the root. Decide which branches to omit independently of $g$. Each omitted branch contributes the product of the selected $g_\ell$ times $P_g$ on the unvisited tail, with its original sign. Consequently $U_g-P_g$ and $P_g-L_g$ are sums of nonnegative terms. The rule can vary with the selected prefix.

For each $\ell\in A$ let $S_\ell$ contain all subsequent primes, including $B$ and $C$. Choose a lower rule for each $\ell$ and put
\[
 D_g=U_g(C)-\sum_{\ell\in A}g_\ell L_{\ell,g}(S_\ell).
\]
\begin{lemma}\label{lem:branch}
For $m=n+2$, put $g_\ell=1/(\ell-1)$ and $g'_\ell=0$ when $\ell\mid m$, $g'_\ell=g_\ell$ otherwise. If every prime divisor of $m$ is at least $r>1$ and $m$ has at most $k$ distinct prime divisors, then
\[
  (1-k/(r-1))D_{g'}\le
   D_{g'}\prod_{\substack{\ell\in A\cup B\cup C\\\ell\mid m}}(1-g_\ell)
   \le D_g .
\]
For $h_\ell=\ind_{\ell\mid n}$ we have $\ind_{n\ {\rm prime}}\le D_h$.
\end{lemma}
\begin{proof}
By the first prime in $A$ to divide the integer, taken in increasing order, or just by expanding products,
\begin{align*}
 D_g={}&P_g(A\cup B\cup C)+(U_g(C)-P_g(C))\\
       &+P_g(C)(1-P_g(B))
         +\sum_{\ell\in A}g_\ell(P_g(S_\ell)-L_{\ell,g}(S_\ell)).
\end{align*}
Every term is nonnegative. In particular $D_h$ covers a prime because none of the tested primes divides it. Dropping $B$ from the lower tests can invalidate this identity. \proofref{exits}

Expand $1-P_g(B)$ by the same first-divisor identity. Every resulting term is a product of factors $g_\ell$ or $1-g_\ell$, using each prime at most once. On changing $g$ to $g'$, a term either vanishes or loses some factors $1-g_\ell$. Multiplying by the displayed product restores at least the factors that were lost, so the result cannot exceed the original term. Finally $\prod(1-g_\ell)\ge1-\sum g_\ell$ on the omitted primes. \proofref{mask}
\end{proof}

For either clipped charge, and for each of the four original product counts, $0\le n\le x$ and every prime divisor of $m$ is at least $x^{1/12}$ on the support. For $x$ large, thirteen such primes have product exceeding $x+2$. Thus we can use $k=12$. For each $\epsilon>0$, $D_{g'}\le(1+\epsilon)D_g$ for all sufficiently large $x$, uniformly in all the branch decisions. One may take $x>(j+1)^{12}$ where $j$ is a positive integer with $12(1+\epsilon)\le j\epsilon$. \proofref{driftbranch}

To see which distribution error is left, apply the same expansion to a function of a modulus, replacing a selected prime by the operation $f(d)\mapsto f(\ell d)$. Start at $d=1$. Denote the resulting linear functional by $\mathcal D_n$. Distinct selected primes are coprime. Multiplicativity of $\phi$ therefore gives
\[
 D_h-D_{g'}=\mathcal D_n\left(d\mapsto
 \ind_{d\mid n}-\frac{\ind_{(n+2,d)=1}}{\phi(d)}\right).
\]
In particular this uses exactly the residue $2$ in Section~\ref{sec:packing}. \proofref{compiled}

Let $w(n)$ denote the charge before requiring $n$ to be prime. Use one tree for each $n$. For fixed positive margin, the same box estimate as above and $\sum_i|\lambda_i|(x+X_i)\le x\log^j x$, it suffices to bound
\[
 \sum_n w(n)D_g+
 \left(\sum_n w(n)(D_h-D_{g'})-\sum_i\lambda_i(R_i-R_{0,i})\right)_+
 \ \le\ (c+\delta)H
\]
for each fixed $\delta>0$ and all sufficiently large $x$. Indeed the first sum is nonnegative, so multiplying the right side by $1+\epsilon$ absorbs the replacement of $D_{g'}$. Let $\epsilon,\delta$ tend to zero. The second term vanishes if the boxes expand the same linear functional on every test function of the product and the modulus. This proves a transfer of upper bounds. It leaves the density and the error in the representation by boxes to be bounded at the prices required for \linkrow{E20} and \linkrow{E21}. \proofref{centred}

\subsection{What happens when a test rejects more numbers?}

For $A_{.75}$, pass $n=p+2$ at a base $a_0$ if $n\mid a_0$ or $a_0^{n-1}\equiv1\pmod n$. The first clause keeps a prime that divides the base. Let $R_B$ count rejections by a list $B$ of bases and let $E_B$ count composite numbers passing all of them. Fermat's little theorem gives the exact identity
\begin{equation}\label{eq:test}
 \Count=A_{.75}-R_B-E_B.
\end{equation}
For any fixed $x$, reducing $E_B$ by testing more bases increases $R_B$ by exactly the same amount. We need an independent upper bound on the rejections to get any benefit.

For example, take $B=\{2,3\}$, $N=x+2$, $j=\lceil(\log_2 N)/21\rceil\ge15$. On this population the finite estimate is
\[
 E_B(x)\le\frac{5\,2^{13j}}{16j}.
\]
The order $O(N^{13/21}/\log N)$ already follows by restricting the calculation of Pineda Montoya et al.\ \cite[Section 3.3, (5)]{src11}. On $Q<q\le2Q$ sum $O(Q^{1/3}\min(Q^{3/4},N/Q)/\log Q)$ over dyadic $Q$, splitting at $N^{4/7}$. Below $N^{1/4}$ a smaller power suffices, and on either side of the split the remaining sums are geometric. The finite calculation improves my earlier coefficient $26/(4j)$ by a factor of $20.8$. 

To see the finite coefficient, put $U=2^j$. A false positive has $r\le U^9$. For $q>3$, $m_q=\lcm(\ord_q 2,\ord_q 3)$ divides $r-1$ by reduction modulo $q$. For integer $t\ge1$ and $2^L>3$ we have
\[
 \sum_{2^L\le q\le t^3}1/m_q\le11t/(5L)
\]
over primes. Indeed, $W=\{2^i3^k:0\le i<2t,\ 0\le k<t\}$ occupies at most $m_q$ residues. By Cauchy--Schwarz, two independent uniform elements agree modulo $q$ with probability at least $1/m_q$. Summed over $q$, the diagonal contributes at most $2t^3/(L|W|)=t/L$ by the elementary prime bound used below. Off the diagonal cancel common factors. At most $(|\Delta i|+(8/5)|\Delta k|)/L$ such primes divide the remaining difference since $3^5<2^8$. The mean absolute difference on $n$ consecutive integers is $(n^2-1)/(3n)$, giving at most $6t/(5L)$.

For $q<U^6$ count at most $U^{12}$ integers. For $U^6\le q<U^{11}$ take $L=6j$, $t=U^4/32$, so $t^3\ge U^{11}$ and the count is at most $11U^{13}/(960j)$. For $q\ge U^{11}$ it is at most
\[
 \sum_{q\ge U^{11}}\frac{U^{21}}{m_q\max(U^{12},q)}
 =3U^{21}\int_{U^4}^\infty\frac{1}{v^4}
                \sum_{U^{11}\le q\le v^3}\frac1{m_q}\,dv
 \le\frac{U^{13}}j\left(\frac3{10}+\frac1{5U^4}\right)
\]
using $t=\lceil v\rceil$, $L=11j$. Add the three bounds and use $U\ge2048j$.

For the first $k=7\lceil(\log_2 N)/7\rceil$ prime bases use the $2^k$ squarefree products of the bases as $W$ and let $L=k/7$. There are at most $2^{2L}$ small products with $q\le2^L$. For $q>2^L$ and $N$ sufficiently large, all bases are below $q$. The corresponding collision sum through $N$ has diagonal at most $2N/(L2^k)$ and off-diagonal at most $(\sum_{i\le k}\log_2 p_i)/L=O(\log k)$, where $p_i$ is the $i$th prime. Each $q$ allows at most $N^{3/7}/m_q$ choices of $r$ with $m_q$ now the joint period. This proves the stated population has at most $O(N^{3/7}\log\log N)$ errors for this longer test. \proofref{screen}

Return to $B=\{2,3\}$. Given the two proposed inputs $a,c$, how many pairs can we force in $(y,my]$? For fixed integer $m\ge2$ we have
\[
 \frac{H(my)}{H(y)}=m\left(\frac{\log y}{\log y+\log m}\right)^2\longrightarrow m .
\]
Suppose $R_B(my)\le rH(y)$ along an unbounded sequence. Subtract the upper bound on $\Count(y)$ from \eqref{eq:test} at $my$. The screen errors are $o(H(y))$. Along that sequence,
\[
 \Count(my)-\Count(y)\ge (mc-a-r-o(1))H(y).
\]
Thus any $r<mc-a$ suffices. \proofref{windowtest} I can now compare the deductions in one calculation. Use $a=3.185136280952299$ from Section~\ref{sec:groups}. With the direct estimate for $Q$, the shortfall at nine before rejections is $.007788332534977$. With both deductions it is $.004235684386177$. At ten the respective allowances are $.345250328400281$ and $.349197715232281$. If $a$ falls by $u$ and $c$ rises by $v$ from the latter values, the condition at nine becomes
\[
             u+9v>.004235684386177+r .
\]
For $v=r=0$ it would take nine decrements of $.0005$ in $a$. The conservative test using $H(my)/H(y)\ge m(1024/1025)^2$ for $m\le16$, $y\ge2^{4096}$ and an allowance $.00001$ takes 21. With the same $a$ and only the original six-factor region, the corresponding counts were 12 and 25. This comparison supplies neither the decrements nor a bound on the rejections. \proofref{togetherwindow}\proofref{addedwindow}

For infinitude alone $R_B(x)\le rH(x)$ with $r<c$ on an unbounded sequence would suffice, without any upper bound on $\Count$.

There is a reason to doubt this last approach. For each fixed odd prime $\ell$ consider primes $q>\ell$ for which $p=\ell q-2$ is prime. Eventually $\ell\le q^{.75}$. Passing base two would imply $q\mid2^{\ell-1}-1$, so apart from finitely many exceptions these entries are rejected. The prime-pair prediction \cite[Conjecture 1.4]{src29} for these two forms gives a contribution
\[
 \left(\frac{\ell-1}{\ell(\ell-2)}+o(1)\right)H(x).
\]
The factor at $\ell$ changes because only one residue is forbidden there. The range for $q$ ends at $(x+2)/\ell$. The case $\ell=3$ alone predicts a coefficient $2/3$. For a screen containing base two the rejected families for any fixed finite list of primes $\ell$ are disjoint. Since $\sum_{\ell\ {\rm prime}}1/\ell$ diverges, taking a lower limit first and then enlarging the list predicts $R_B(x)/H(x)\to\infty$. This diagnostic uses an unproved conjecture. The rejection for $\ell=3$ is elementary. \proofref{diagnostic}

\subsection{An unconditional comparison for all composites}

How much of this problem is due to the particular shape of $p+2$? It is useful to have a bound which drops the shape restriction entirely. Following Li and Pomerance \cite{src14}, let $P_A(x)$ count all composite $n\le x$ satisfying $A^n\equiv A\pmod n$, including those sharing a factor with $A$. The following explicit variant of their argument and Pomerance's earlier one \cite{src13} retains a lower order term in the exponent. Li and Pomerance give $P_A(x)\le x^{1-v/(2u)}$ eventually for $2\le A\le x$ in the notation below. Pomerance's strict comparison concerns the odd base-two subset. The starting point for my comparison is extremely large.

\begin{theorem}\label{thm:wide}
For $x\ge3$ put $Y=\log x$, $u=\log Y$ and $v=\log u$. If $v\ge4096$, put $s=v+\log(v/1024)-1/4$. Then for every integer $2\le A\le\exp((Y/20)^2)$,
\[
 25Y^2P_A(x)<x^{1-s/(2u)}.
\]
\end{theorem}
\begin{proof}
First take $x=N$ integral. Put $z=s+1/4$, $q=z/u$, $r=q/2$, $H_0=\lfloor e^{Yq}\rfloor$ and $j=\lceil2(Y/20)^2\rceil$. We have $A,N\le2^j$, $j\le Y^2$ and $e^{Yq}/2\le H_0\le N$. We use $v\le z\le2v$, $0<q\le1/8$, $64z^2\le u$, $e^z=uv/1024$, and $qe^{z/2}\le1/1024$. The last follows by squaring and using $e^v\ge65536v^3$.

For $0<t\le1$, integration and partial summation, respectively, give
\[
 \sum_{k\le D}k^{t-1}\le D^t/t,\qquad
 \sum_{\ell\le D,\ \ell\ {\rm prime}}(\log\ell)\ell^{t-1}\le3D^t/t.
\]
For the second use the elementary bound $\prod_{\ell\le D}\ell\le4^D$ over primes. For $t\le1/2$ the sum of $n^{t-1}$ over the integers supported on a finite prime set $S$ is bounded by $\exp(4\sum_{\ell\in S}\ell^{t-1})$. Expand the Euler product and use $-\log(1-a)\le4a$ for $0\le a\le3/4$.

For $1\le m\le N$ we need $\sum_{\ell\mid m}\ell^{q-1}\le u/32$, with $\ell$ prime. Split by $t=\log\ell$. The costs on the four ranges are
\[
\begin{array}{c|c|c|c|c}
 t &[0,1024)&[1024,u/2]&(u/2,u]&(u,\infty)\\
 \hline
 \text{upper bound}&e^{1024}&3e^{1/2}u/512&6e^z/(uq)&e^z/u .
\end{array}
\]
In the second range $e^{qt}\le1+qte^{qt}\le t/512$, so apply the weighted prime estimate with exponent $1/u$. In the third use exponent $q$. In the last use $\sum_{\ell\mid m}\log\ell\le Y$. The sum of these four bounds is below $u/32$.

Here is how I let the base grow. Write $N_0=\lceil Y^2/556\rceil$. For every integer $d\ge1$,
\[
 \sum_{\substack{\ell\mid A,\ \ell\le d\\\ell\ {\rm prime}}}\log\ell
 \le\min(1.39d,\log A)\le1.39\min(d,N_0).
\]
Multiply each term by $\ell^{-1/2}$ and use partial summation. Since the weights decrease, the largest permitted sum is bounded by putting $1.39$ at every integer through $N_0$. This gives $2.78\sqrt{N_0}\le2.78Y/23.5$. Thus on the primes with $\log\ell\ge39u/20$ we have $\sum_{\ell\mid A}\ell^{-1/2}\le Y/(16.4u)$. On the smaller primes even summing over all the integers gives at most $2e^{39u/40}\le Y/(8192u)$. In the Euler product use $-\log(1-a)\le1.001a$ on the large primes, where $a=\ell^{-1/2}\le 1/1001$, and $4a$ on the others. Since $4/8192+1.001/16.4<1/16$,
\[
 \sum_{g\mid A}g^{-1/2}\le e^{Y/(16u)} .
\]
\proofref{saturated}

Write $o(d)$ for the multiplicative order of $A$ modulo $d$ when $(d,A)=1$. The primes of order $k$ divide $A^k-1$. There are at most $jk$ of them, of the form $1+kh$ with distinct $h$. Their total weight with exponent $r-1$ is at most $k^{r-1}(jk)^r/r$. For $o(d)=m$ every prime dividing $d$ has order dividing $m$. Applying the Euler product twice gives
\[
 \sum_{\substack{d\le N\\ o(d)=m}}d^{r-1}
 \le\exp\left(\frac{4j^r}{r}\sum_{k\mid m} k^{q-1}\right)
 \le\exp\left(\frac{4j^r}{r}e^{u/8}\right)
 \le e^{Y/(16u)} .
\]
Here $j^r\le e^{u/8}$ and $8u e^{u/4}\le Y/(16u)$.

For each composite counted write $g=(n,A)$ and $h=n/g$. Cancellation gives $A^{n-1}\equiv1\pmod h$. If $h\le N/H_0$, there are at most
$\sum_{g\mid A}\min(N/H_0,N/g)\le Ne^{Y/(16u)}/\sqrt{H_0}$ choices.
If a prime $\ell\mid h$ exceeds or equals $H_0^3$ and $o(\ell)\le H_0$, there are at most $jH_0^2$ possible primes, costing at most $jN/H_0$ multiples. For $o(\ell)>H_0$, the quotient $n/\ell$ exceeds one and is one modulo $o(\ell)$. Summing $N/(\ell H_0)$ costs at most $N(1+Y)/H_0$.

In the remaining case the largest divisor $d\mid h$ with $d\le N/H_0$ exceeds $N/H_0^4$. Otherwise we could multiply by a prime dividing $h/d$. The conditions $d\mid n$ and $o(d)\mid n-1$ force $(d,o(d))=1$ and hence give at most one class modulo $d\,o(d)$. The contribution is at most
\begin{align*}
 \frac{N}{H_0}+N\sum_{m\le N}\frac1m
             \sum_{\substack{N/H_0^4<d\le N/H_0\\o(d)=m}}\frac1d
 &\le\frac{N}{H_0}+N(1+Y)e^{Y(-q/2+2q^2)+Y/(16u)} .
\end{align*}
Indeed $d^{-r}\le e^{Y(-q/2+2q^2)}$. Adding the cases yields
$P_A(N)\le19Y^2N e^{Y(-q/2+2q^2)+Y/(16u)}$. Now $2q^2\le1/(32u)$ and $\log(1000Y^4)<Y/(32u)$ give $50Y^2P_A(N)<N^{1-s/(2u)}$. For real $x$ use $N=\lceil x\rceil<2x$. The base endpoint, $(\log x)^2$ and $(\log x)s/u$ all increase. Dividing by two proves the assertion. Relative to the printed bound, the saving is a factor $25Y^2 x^{(s-v)/(2u)}$. \proofref{fermat}
\end{proof}

This still allows $P_2(x)=x^{1-o(1)}$. In fact the reported growth of the number of Carmichael numbers \cite{src15,src18} implies that assertion by inclusion, since those numbers are odd. Neither result counts how many occur two after a prime.

At a more modest, though still impractical, scale $N=2^{4096}$ the finite calculation \linkrow{I17} counts errors through $N+154$. It assumes a screen that keeps primes and whose accepted candidates above three are coprime to six and pass base two. The upper bound on the number of errors divided by $N$ falls from $6/2^{42}$ to $4/(5\cdot2^{64})$. Let $E$ count the individual accepted composites $3<n\le N+154$. Suppose the statistic for any window $[n,n+156]$, $n>3$, $n+156\le N+154$, changes by at most $D$ when primality is replaced by the screen. An error enters at most 157 windows. For disjoint windows it enters at most one. This reduces the allowance from $157ED$ to $ED$. In the weighted calculation these savings reduce the error term alone. \proofref{packed}

\section{A check using Brun's constant}\label{sec:brun}

The previous calculations ask how many twins there must be. Here I start with reported counts and ask how much an error in the counts would cost. Write
\[
 B(X)=\sum_{\substack{c<X\\ c-1,\,c+1\ {\rm prime}}}
       \left(\frac{1}{c-1}+\frac{1}{c+1}\right),\qquad B=\lim_{X\to\infty}B(X).
\]
The prime 5 occurs twice. Brun proved convergence \cite{src30}. I use three empirical inputs.
\begin{enumerate}
\item $1.834700669441\le B(10^{17})\le1.834700669442$. Sorenson and Webster \cite[Section 4.1]{src31} report $1.8347006694414$ using compensated floating-point summation. I assume the stated enclosure around their value.
\item Chaffin's corrected counts \cite{src4,src32} for the larger prime in each block $[a,b)$, with even endpoints. They also count the centers in that block. In \cite{src32} read \path{verification/certificates/chaffin-twin-blocks.txt.xz} in the Lean archive. Each record ends in $a,w,n$ with $b=a+w$ and count $n$. Skip 40068 rows through $10^{17}$. The next decades have 360003 and 3600004 rows. The $4{,}000{,}075$ blocks through $10^{19}$ add to $7{,}237{,}518{,}093{,}734{,}545$ pairs, in agreement with \cite{src33}.
\item The sum of $2c$ over each of $[10^{17},10^{18})$ and $[10^{18},10^{19})$, by differencing successive totals in \cite{src34}. The differences are
\[
779010647593488390019678136214888,\quad
69828573374827967288819717333222604.
\] No pair straddles one of these three cutoffs since $10^k-1$ is divisible by nine.
\end{enumerate}

Gu \cite{src35} uses the first moment over a decade. Wright \cite{src1} constrains the mean in each block and also gives a variance correction. I use five local bounds on the space occupied by the centers. The following calculation uses no variance correction.

\begin{proposition}\label{thm:occupancy}
Under the three data assumptions,
\begin{align*}
 1.841801697048966723398140312167 &\le B(10^{19})\\
 &\le1.841801728583884083884851725930 .
\end{align*}
\end{proposition}
\begin{proof}
All the centers in the last two decades are multiples of six and avoid both $1$ and $-1$ modulo every prime from 5 through 397. Put $D_0=10^{12}$. Keep upper and lower bounds $Rw/(D_0d)+E$ and $rw/(D_0d)-e$ for the count remaining on any progression of step $d$ coprime to the sieving primes in an interval of length $w$. Start with $(R,E)=(r,e)=(D_0,1)$.
Process the primes in increasing order. At prime $\ell$, take $d$ coprime to $\ell$ and to all previous primes. Then $d\ell$ is also coprime to all previous primes. At this step the two excluded classes are progressions of step $d\ell$. An upper line and a lower line from the preceding stage therefore give the new upper line
\[
 \big(R-2\lfloor r/\ell\rfloor,E+2e\big).
\]
One can also keep the old upper line. The new lower line is $(r-2\lceil R/\ell\rceil,e+2E)$, or use zero. These assertions follow by subtraction, with no assumption about independence.

Here is the selection rule used to reproduce the calculation. Keep 35 copies indexed by $0\le i\le34$. To update line $i$ use the opposite line at index $\max(0,i-\lfloor(1+\lfloor\log_2(\ell^2)\rfloor)/2\rfloor)$, using integer division. Update the upper line if $2^i\lfloor r/\ell\rfloor>D_0e$. Keep a new lower line $(r',e')$ only if $2^ir'>D_0e'$, using zero otherwise. All updates read the preceding stage. The last five upper lines and the numbers of blocks in which each supplies the best bound are
\[
\begin{array}{rrr}
 R&E&\text{blocks}\\ \hline
94605261916&6386907&1\\
90757122990&12018139&3\\
86979313432&23292529&4\\
83517415066&44456649&3937121\\
80587606526&79824171&22878
\end{array}
\]
Ties go to the larger index. For $n>0$ centers in $[a,b)$ the mean belongs to $[a+z,b-z]$, where
\[
 z=\max\left(0,\max_{(R,E)}
        \left\lfloor\frac{3D_0(n-2E)}{R}\right\rfloor-1\right).
\]
Indeed, apply each line at $d=6$ to $[a,c+1)$ and $[c,b)$ for each center $c$. Both sums of ranks are $n(n+1)/2\ge n^2/2$. For example, the block starting at $10^{17}$ has length $2{,}500{,}000{,}000{,}000$, contains $2{,}154{,}215{,}215$ centers and gives $z=74{,}250{,}878{,}973$.

Let $f(c)=1/(c-1)+1/(c+1)$. For positive $u$, convexity and $f(c)\ge2/c$ give
\[
 \sum_c(u^2f(c)+2c)\ \ge\ 2n(u^2/h+h),
\]
where $h$ is the closest point of $[a+z,b-z]$ to $u$. For the upper estimate use the chord of $2/(c-1)$ on $[a,b]$. With $d'=(a-1)(b-1)$ this gives
\[
 \sum_c(v^2f(c)+2c)\ \le\ 2n\left(v^2\frac{a+b-1-h}{d'}+h\right)
\]
with $h=a+z$ if $v^2\ge d'$ and $h=b-z$ otherwise. Each sum here is over one block. Empty blocks contribute zero. The two choices of $(u,v)$, in increasing order of decade, are
\[
\begin{array}{rr}
540004191519586658&540003749998553249\\
5404775917458601877&5404776249999855450 .
\end{array}
\]
Multiply by $10^{30}$ and round each block outwards. Add within the decade, subtract the scaled first moment once, divide by $u^2$ or $v^2$, and round outwards again. Adding the two resulting intervals to the first input gives the stated bounds. \proofref{brun}
\end{proof}

A check on the calculator caught an impossible trial. Its first search shrank the width to zero by moving the upper endpoint onto the fixed lower decimal. For any integer $X>4$, the sum $B(X)$ contains $1/3$ exactly once. All the other denominators are prime to 3. Thus $B(X)=1/3+a/d$ with $3\nmid d$. Since $d+3a$ is prime to 3, no terminating decimal can equal this sum. This rules out the endpoint. It gives no positive percentage by which one can safely shrink the interval. \proofref{decimal}

The lower endpoint improves Wright's by $3.21062292067807212167\cdot10^{-10}$ on the same data. In fact we can take the floating-point prefix out of the comparison altogether. For $B(10^{19})-B(10^{17})$ the two lower bounds are
\begin{align*}
 &.0071010272869044313303331 &&\text{Wright \cite{src1}},\\
 &.007101027607966723398140312167 &&\text{this calculation}.
\end{align*}
The second exceeds the first before adding any estimate of $B(10^{17})$. The comparison uses the December 21 snapshot of the submissions to problem 81a \cite{src37}. \proofref{increment}

 How much did the displacement $z$ matter? Keeping the data and the two sets of prices fixed, using $z=0$ gives width $3.3436154089611301147720\cdot10^{-8}$. The five lines reduce this by $5.686\%$. Comparing directly to Sergaev \cite{src3} would give a much larger factor, $475.68$. Of his width $.00001500053013$, the prefix from Platt and Trudgian \cite{src36} already contributes $.000015$. That factor measures mostly a change of input.

\subsection{Counting the overlap once}

Gu \cite{src35} uses $s(p)=\max(0,\min(1,(\log p-43.399)/.35))$ and $R(p)=s(p)^2(3-2s(p))$. Suppose, in addition, that the weighted series obtained by replacing $1/p$ by $R(p)/p$ for both members of each twin pair is at most $.2344526767$, as in Tiruviluamala's second certificate \cite{src2}. The bound adds $.2294688980$ for the pole and $.0049837787$ for the zeros. I take the series bound as an external premise, including the unrefereed estimate of the zero contribution. $R$ reaches one below $X=10^{19}$. Part of the finite sum in Proposition~\ref{thm:occupancy} therefore occurs again in this series.
For each block $[a,b)$ use a credit of zero below $a=7\cdot10^{18}$ and a lower bound on $2nR(a-1)/b$ thereafter. With $p=a-1$ and $t=(X-p)/(X+p)$ use
\[
 \log p\ge43.7491167594-2\left(t+\frac{t^3}3+\frac{t^5}5+\frac{t^7}7+
                        \frac{t^9}{1-t^2}\right).
\]
This follows by summing the geometric bound on the tail of the series for the inverse hyperbolic tangent. Substitute the lower endpoint in the clipped expression for $s$, apply the increasing cubic, and round the credit down to a multiple of $10^{-30}$. Write $T$ for the weighted series. The $3{,}960{,}007$ individual credits sum to $.000242767641135786986578131721$. Consequently
\[
 B-T\le1.841558960942748296898273594209 .
\]
This reduces Gu's finite upper estimate by $.000029888730067292638656405791$ at \emph{every} value of $T$. For $T\le .2344526767$ it gives $B<2.07601163765$, compared with $2.0760415264$ in \cite{src2}. At this stage the entire gain is due to \linkrow{E3}. In Section~\ref{sec:pole} I also change the estimate of $T$ in \linkrow{E2}. \proofref{directcredit}

What if I do not trust the sums of the primes? Replace the upper estimate of each block by $2n/(a-1)$, rounded up by taking the next multiple of $10^{-30}$. This gives $.007101063728081996838078457921$ before the credit. On subtracting it,
\[
 B-T\le B(10^{17})+.006858296086946209851500326200 .
\]
The same series and starting interval now give $B<2.07601164223$. \proofref{direct}

\subsection{How accurate do the counts have to be?}\label{sec:drift}

If a pair is listed one block too soon and the next block corrects the error, should we keep paying for the error in every subsequent block? I used a running count that restarts at each of $A_1=10^{17}$ and $A_2=10^{18}$. At a block boundary $z$ in $[A_i,10A_i]$, let $e(z)$ be the true number of centers in $[A_i,z)$ less the number reported there. Use separate functions in the two decades, so that each starts at zero. Choose $D_i,J_i\ge0$ with
\[
 |e(z)|\le D_i,\qquad e(10A_i)\ge-J_i,\qquad
 D=10D_1+D_2,\quad J=10J_1+J_2.
\]
In particular $J_i=D_i$ always works. We can set $J_i=0$ if the total agrees at the end of that decade.

\begin{proposition}\label{thm:drift}
Assume the starting interval and use the two reported sums of positions only as upper bounds on the corresponding actual sums. If
\[
 1.473D+.886J\le6723.398 ,
\]
then $B>1.84180169704896$. For the upper bound, assume only the upper starting value and $T\le.2344526767$. It suffices that $e(z)\le D_i$ at all boundaries, with
\[
 \begin{array}{rl}
 D\le526{,}895 &\Longrightarrow B<2.07601164223,\\
 D\le1{,}485{,}526{,}895 &\Longrightarrow B<2.0760116452.
 \end{array}
\]
In particular both of the tighter tests pass for $D\le2{,}850$, or $D\le4{,}564$ if the totals at the ends of the decades agree.
\end{proposition}

\begin{proof}
For the upper bound the contribution to $B-T$ of a pair with center $c\ge a$ is at most
\[
 g(a)=2(1-R(a-1))/(a-1).
\]
This decreases with $a$, and $ng(a)$ is no greater than the block price after the credit. If the true count in $[a,b)$ is $m$, then $m-n=e(b)-e(a)$. Consequently
\[
 m g(a)+(D_i-e(b))g(b)\le n g(a)+(D_i-e(a))g(a).
\]
The interior terms cancel on summation. The extra cost over the two decades is at most $2D_1/(10^{17}-1)+2D_2/(10^{18}-1)$. Adding this to the estimate without position sums gives the two assertions. \proofref{runninghigh}

For the lower bound fix a decade, write $A=A_i$, and use its value of $u$ from Proposition~\ref{thm:occupancy}. Split the price of a center into a decreasing and an increasing part,
\begin{align*}
 F(x)&=2(x+u^2/x),\\
 L(x)&=F(\min(x,u)),&
 G(x)&=F(\max(x,u))-4u,\qquad F=L+G.
\end{align*}
Here $F(c)\le u^2 f(c)+2c$. Let $P$ be the rounded lower price in the block with reported count $n$, in unscaled units before subtracting the position sum. Let $S$ be the sum of $u^2 f(c)+2c$ over the $m$ actual centers. I claim
\[
 \begin{array}{ll}
 P-S\le(n-m)(L(a)+G(b)) & (m\le n),\\
 S-P\ge(m-n)(L(b)+G(a)) & (m\ge n).
 \end{array}
\]
For $m\ge n$ use any $n$ actual centers in the occupancy proof and charge the others at least $L(b)+G(a)$ apiece.

For $m<n$ put $k=n-m$. The inset $z(n)$ given by the five lines satisfies $z(n)\le38n$ and $z(n)\le z(m)+38k$. Each follows by taking a maximum after the corresponding integer inequalities for the five slopes. The records satisfy $160n\le b-a$. Increase the sum of the $m$ centers by $k(a+76n)$. The resulting mean lies in $[a+z(n),b-z(n)]$ since
\[
 nz(n)-mz(m)\le 76nk .
\]
The supporting line used for the original lower price can now be summed on these $n$ positions. For each auxiliary position $x=a+76n$, the two numbers $x-1,x+1$ lie in the block. Its charge $u^2 f(x)+2x$ equals the average of $F(x-1)$ and $F(x+1)$ and so is at most $L(a)+G(b)$. No primality assertion is made about either number. \proofref{repair}

Put $V(z)=(D_i+e(z))L(z)-(D_i-e(z))G(z)$. Both cases give $P+V(b)\le S+V(a)$ by monotonicity. All interior terms again cancel. Direct substitution of the two values of $u$ gives
\[
 \frac{V(A)-V(10A)}{u^2}
 \le \frac{1.473D_i+.886J_i}{A}.
\]
It follows that the lower bound for $B(10^{19})-B(10^{17})$ can decrease by at most $(1.473D+.886J)10^{-18}$. Compare this with the available difference $6.723398140312167\cdot10^{-15}$ above the target. \proofref{runninglow}
\end{proof}

\paragraph{The starting value.}
How much of this allowance depends on rounding? Sorenson and Webster \cite[Section 4.1]{src31} describe Kahan summation in $10{,}000$ buckets per process, followed by compensated addition across processes. I checked the following model of that procedure. Each exact pair contribution occurs once. Each conversion, reciprocal, addition and subtraction has absolute error at most $1.2\cdot10^{-16}$ times the absolute value of its exact result. A sum has at most $10^{16}$ nonnegative operands, and a reported decimal differs from the final accumulator by at most $10^{-13}$. These are assumptions on the computation. The printed decimal alone cannot certify them.

Write $\operatorname{fl}$ for rounding. With accumulator $s$, compensation $c$, and input $x$, use
\[
 y=\operatorname{fl}(x-c),\quad s'=\operatorname{fl}(s+y),\quad
 v=\operatorname{fl}(s'-s),\quad c'=\operatorname{fl}(v-y).
\]
The following bounds give an elementary error check for this instance of compensated summation \cite{src42}. Start at $s=c=0$. If $A$ is the exact sum of the first $j$ operands, induction gives
\[
 |c|\le10^{-15}A,\qquad
 |s-c-A|\le(10^{-15}+j\,10^{-30})A .
\]
Indeed these imply $|s|\le 2A$. Substituting the four rounding errors gives $|c'|\le10^{-15}(A+x)$ and
$|s'-c'-(s-c+x)|\le10^{-15}x+10^{-30}A$, which closes the induction. Thus $|s-A|\le12\cdot10^{-15}A$. Forming each pair contributes at most $10^{-15}$ in relative error. After $k\le8$ levels of summation the relative error is at most $(1+13k)10^{-15}$ by summing the absolute errors before the next level. In particular for $k\le4$, the reported $1.8347006694414$ implies $B(10^{17})>1.83470066944120276$. Then the allowance $6723.398$ in Proposition~\ref{thm:drift} increases to $209483.398$. We may take $D\le88{,}801$ in general and $D\le142{,}215$ with agreeing totals. These are sufficient tolerances. They do not estimate the number of errors in the census. \proofref{rounding}

\paragraph{What one more error costs.}
The four integer cutoffs for the lower test are sharp for the displayed calculation. Set $J=D$ or $J=0$ and use the stated lower starting value. Solve
\[
 s+.007101027607966723398140312167-(1.473D+.886J)10^{-18}
 >1.84180169704896
\]
for integral $D\ge0$. Raising any of the four cutoffs by one reverses the inequality. For the two upper tests the extra cost lies between $2D/(10^{18}-1)$ and $2D/(10^{18}-10)$. Both extremes give exactly the cutoffs in Proposition~\ref{thm:drift}. These tests determine when this calculation stops giving the desired bounds. They cannot tell us which counts, if any, were wrong. \proofref{driftcuts}

\subsection{Replacing the sums of positions by an extra count}\label{sec:extra}

The block file tells me how many twins are in a block. Suppose I know nothing else about their locations. What would I have to count to recover the lower bound in Proposition~\ref{thm:drift}?

Let $X=10^{19}$, $X'=X+6\cdot10^{13}$, and let $n'$ count centers in $[X,X')$. On the original file put
\[
 H=10^{-30}\sum_{[a,b)}\left\lfloor\frac{2\cdot10^{30} n}{b}\right\rfloor
 =.007101023021782953990807654414 .
\]
Lean computes the two decade subtotals separately. Each pair contributes at least $2/b$, even if we put its center as far to the right as possible. At consecutive endpoints the weight $2/z$ decreases. For $m$ actual centers and $n$ reported centers in $[a,b)$,
\[
 \frac{2m}{b}-\frac{2n}{b}
 \ge \frac{2(e(b)+D_i)}{b}-\frac{2(e(a)+D_i)}{a}
\]
provided only that $e(a)\ge-D_i$. Summing through each decade and using $e(10A_i)\ge-D_i$ gives
\[
 B\ge B(10^{17})+H+\frac{2n'}{X'}-\frac{2D}{10^{18}} .
\]
This argument needs a limit on overcounts. The upper bound in Proposition~\ref{thm:drift} needs a limit on undercounts. \proofref{rightsum}

Using $1.834700669441$ as the starting value, the right side exceeds $1.84180169704896$ exactly when
\[
 n'>22931022815.35734200370036758+10.00006D.
\]
For exact block counts this takes $22{,}931{,}022{,}816$ more pairs. To tolerate $D=1{,}485{,}526{,}895$ it takes $37{,}786{,}380{,}897$. The threshold is exact for the displayed inequality. It says nothing about how many pairs a more efficient argument would require. \proofref{rightex}

\paragraph{Counting beyond the file.}
I split $[X,X')$ into twenty blocks of length $3\cdot10^{12}$ and used \emph{primesieve} 13.0 \cite{src44} to count pairs in each. The last endpoint is $10{,}000{,}060{,}000{,}000{,}000{,}000$. Each endpoint is $4\bmod 6$, so no endpoint is a twin center. An inclusive count of pairs inside each block agrees with the half-open convention for centers. Let $n'_j$ be the reported counts and $b_j$ the right endpoints. I obtain
\[
 \sum_{j=1}^{20}n'_j=41{,}389{,}777{,}370,\qquad
 10^{-30}\sum_{j=1}^{20}\left\lfloor\frac{2\cdot10^{30}n'_j}{b_j}\right\rfloor
 = 0.000000008277929398455539665796 .
\]
I counted the same range a second time with \emph{TwinPrime.cpp} \cite{src45}, splitting each block into 16 pieces. The 320 counts add up to the first program's result in every one of the twenty blocks. I have included the \href{\repo/blob/main/calculator/extension.csv}{block counts} and the \href{\repo/blob/main/calculator/recount.txt}{subcounts}. Lean checks the arithmetic assuming the reported counts are lower bounds. Neither enumeration is certified by that calculation.

Adding this last sum to the two lower bounds gives the two entries in \linkrow{E1}. With exact original counts but no sums of positions, $B(X')\ge1.84180170074071235$. Including the original positions gives $B(X')\ge1.84180170532689612$. Both comparisons use the same lower endpoint for $B(10^{17})$. A weighted overcount of $D\le1{,}845{,}876{,}176$ in the original file still gives $B>1.84180169704896$ by the first method. The gain over the published lower bound includes the extra range. The comparison at the same endpoint is in Proposition~\ref{thm:occupancy}. \proofref{rightobserved}

The calculator lets one discard the extra range, use only a lower bound on its count, or use its 20 block counts. The choice affects the lower bound only. Choosing a different tail estimate changes the upper bound independently. \proofref{livetests}

\subsection{A smaller integral in the upper bound}\label{sec:pole}

The upper bound on $B$ has a finite part and an infinite part. The credit in \linkrow{E3} reduces the first. I now reduce the second by integrating a rational function against an exponential. This changes the error allowance even if I discard both sums of positions.

I use Gu's decomposition \cite[Sections 2--4]{src35} with the version 2 parameters of \cite{src2}. I state the analytic inputs because a numerical bound on their sum would not suffice to change the calculation. Let
\[
 \begin{array}{lll}
 V=43.399,&U=44.832598,& h=.35,\\
 s=2.0381275,&r=.056001620758,&\epsilon=.0015940944,\\
 C=1.320324,&\delta=5/16,&b\ge\delta/C .
 \end{array}
\]
Put $u=U+t$, $E=e^{-t/8}$, $R_t=R(e^{V+t})$, and
\[
 A(t)=(1+\epsilon E)(u-s+rE)/u^3,\qquad t\ge0.
\]
Here $C$ is the numerical upper endpoint used in the certificate. Put $F_*=16(C/\delta)^2$.

\paragraph{Checking the normalization.}
For this calculation I use
\[
 b=\frac8{35}\lim_{n\to\infty}
 \prod_{\substack{7<p<n\\p\ {\rm prime}}}\left(1+\frac1{p(p-2)}\right),\qquad
 \frac\delta b=2\prod_{p>2}\left(1-\frac1{(p-1)^2}\right).
\]
These are the normalizations in \cite{src35}. The first product increases and is bounded, since the product over all integers $3\le k<n$ telescopes to $2(n-2)/(n-1)$. The second identity follows by cancelling each factor above 7 and evaluating those at 3, 5 and 7. \proofref{primeproduct}

Start with the integer $a=10^{20}$. For each $p=8,\ldots,2240007$ with $\gcd(p,\min(1500,p-1)!)=1$, replace $a$ by $a+\lfloor a/(p(p-2))\rfloor$. This condition excludes every composite in the range by the square root test. Omitting any prime only weakens the lower bound. Rounding down at every update gives
\[
 a=103549419852719087024,\qquad
 b\ge\frac8{35}\frac a{10^{20}},\qquad
 \frac\delta b\le1.320323669553<C.
\]
The kernel checks 224 blocks of 10,000 tests. No file of purported primes is an input. \proofref{primeinteger}

\paragraph{Two weight estimates.}
Here are the weights used below. Take $v=\log n\ge V$, $z=.24 e^{v/4}$ and $\mathcal D_N$ the squarefree $d<N$ coprime to 210. Define
\[
 G_N^*(z)=\sum_{d\in\mathcal D_N}e^{-d/z}\prod_{\ell\mid d}\frac{1}{\ell-2},
 \qquad G^*(z)=\lim_{N\to\infty}G_N^*(z)
\]
with products over primes. Write $\eta=4(\log2+\frac12\log3+\frac14\log5+\frac16\log7+\log(.24))$. At $v=V+t$ I need the two estimates
\begin{align*}
 G^*(z)/b&\ge (v+\eta)/4-.009068932773 E,\\
 G^*(z/2)/b&\le (v+\eta-4\log 2+rE)/4 .
\end{align*}
In particular $G_N(t)=G_N^*(z/2)\le G^*(z/2)$.

\begin{proposition}\label{p:wheel}
For every $z>0$,
\[
 \left|G^*(z)-b(\log z+A_0)\right|\le .23839/\sqrt z,
 \qquad A_0=\sum_{p\mid210,\ p\ {\rm prime}}\frac{\log p}{p-1}.
\]
Consequently both weight estimates above hold for all $t\ge0$.
\end{proposition}

\begin{proof}
Gu expands the weight as a convolution \cite[Section 1]{src35}. Tiruviluamala's certificate \cite{src2} gives decay as $z^{-1/2}$. I give a proof at this exponent that keeps the square multiples in the sum during the induction.

Put $D=8/35$. For a finite set $S$ of primes greater than 7, start with
\[
 H_\varnothing(x)=\sum_{(n,210)=1}e^{-nx}/n,\qquad x>0.
\]
For each $p\in S$ delete the terms with $p^2\mid n$ and multiply the remaining terms with $p\mid n$ by $p/(p-2)$. Denote the result by $H_S$. All coefficients lie between zero and one. When $S$ contains all the primes in $(7,n]$, the coefficient of $e^{-nx}$ has its final value. Comparison with the geometric series therefore gives $H_S(1/z)\to G^*(z)$ as these initial segments grow.

Write $c_p=1/(p(p-2))$ and subtract the logarithmic term,
\[
 Q_S(x)=H_S(x)-D(A_0-\log x)\prod_{p\in S}(1+c_p).
\]
Separating multiples of $p$ and $p^2$ gives, for $p\notin S$ and $p>7$ prime,
\[
 Q_{S\cup\{p\}}(x)=Q_S(x)+c_p\{2Q_S(px)-Q_S(p^2x)\}.
\]
The two terms involving $\log p$ cancel. Now take any finite set $T$ of positive integers coprime to 210 and to all primes in $S$. Suppose that for all such $T$ and all $x>0$,
\begin{equation}\label{e:reserve}
 \sum_{n\in T}|Q_S(n^2x)|/n^2\le a_S\sqrt x.
\end{equation}
When $p$ also divides no member of $T$, the sets $T$ and $pT$ are disjoint. In the square term write $c_p=p^{-2}+2c_p/p$. Use \eqref{e:reserve} on $T\cup pT$ for the original terms and the part with coefficient $p^{-2}$. Apply it twice more on $T$, at $px$ and $p^2x$. Thus
\[
 a_{S\cup\{p\}}=a_S\{1+2c_p(\sqrt p+1)\}
\]
suffices. Bounding the whole square term separately would have introduced a contribution of order $1/p$ at this step. \proofref{wheelfactors}

The product of these last multipliers is at most $1.538$. Through 160007 use the preceding factorial test and start at $10^{15}$. At each retained $p$, set $j=\lfloor\sqrt p\rfloor+1$ and add to the accumulator $a$ the integer
\[
  1+\left\lfloor\frac{a(p+j^2+2j)}{jp(p-2)}\right\rfloor .
\]
Since $p+j^2\ge 2j\sqrt p$, this rounds up. All primes pass. The final value is $1518094581769543$. For $n\ge160008$,
\[
 \left(1+\frac{2(\sqrt n+1)}{n(n-2)}\right)
 (1+5/\sqrt{n+1})\le 1+5/\sqrt n .
\]
This follows by putting $v=\sqrt n$, using $\sqrt{n+1}\le v+1$ after rationalizing the difference of reciprocals, and expanding at $v=400$. The factors telescope even if we include all the remaining integers. \proofref{wheelmult}

It remains to prove \eqref{e:reserve} with $S=\varnothing$ and $a_\varnothing=.155$. Write $Q=Q_\varnothing$. For the odd integers alone the corresponding error is
\[
 \tfrac12\log\!\left(\frac{x(e^x+1)}{2(e^x-1)}\right)\in[0,x^2/24].
\]
The lower inequality follows by differentiating $(x-2)e^x+x+2$. Its derivative is nonnegative since $e^{-x}\ge1-x$. For the upper inequality use $\log u\le u-1$ and the degree-five Taylor lower bound on $e^x$ after clearing the positive denominator. Removing multiples of $3,5,7$ replaces an error $J(x)$ successively by $J(x)-J(px)/p$. This leaves $-5x^2\le Q(x)\le3x^2$, sufficient through $x=.029$. At the other end, $0\le H_\varnothing(x)\le1/(e^x-1)$ gives
\[
 |Q(y^2)|\le .48(\log y-1)\qquad (y\ge5).
\]
Here $.4500871225\le DA_0\le.4500871226$. \proofref{wheelodd}

On $.029\le x\le25$ the kernel verifies
\[
 \begin{array}{ll}
 |Q(x)|\le\min(.145x,.116\sqrt x),\\
 |Q(x)|\le .031x& (x\ge4),\\
 |Q(x)|\le .1\sqrt x& (x\le1).
 \end{array}
\]
Divide $[0,8]$ into 2000 equal intervals for $4-\log x$. Use integer arithmetic in units of $10^{-24}$, rounding each multiplication and division outwards. To enclose $e^{-u}$, square the bounds $1-u/2^{28}$ and $1/(1+u/2^{28})$ repeatedly, 28 times. All arguments used here are less than $2^{28}$. If $l$ is the resulting lower endpoint for $x$, start at $N=1+\lfloor22/l\rfloor$ with the interval $[0,100]$. Working backwards, add $\mathbf1_{(i,210)=1}/i$ to $e^{-x}$ times the preceding interval, using zero for the term at $i=0$. The starting interval contains the omitted sum after removal of $e^{-Nx}$, since $1/(1-e^{-x})\le1+1/x$. This checks the inequalities on whole intervals. \proofref{wheelgrid}

To sum these bounds set $t=\sqrt x$, $f(y)=|Q(y^2)|/y^2$ and $M(y)=.48\log(y)/y$ for $y\ge5$. Extend $M$ continuously to the left, with slope $-.031$ on $[2,5]$ and $-.145$ on $[0,2]$. The preceding bounds imply
\[
 (v-u)f(y)\le M(u)-M(v),\qquad 0\le u\le v\le y,\quad y>0.
\]
Indeed $-M'$ decreases above 5 and dominates $f$ there. If $n_j$ is the $j$th positive integer coprime to 210 then $n_j\ge4j-1$ for $j\ge2$. Check the first period and use the fact that each further 210 integers contribute 48. Apply the last inequality on $[(4j-5)t,(4j-1)t]$ with $y=n_jt$. In units of $t$ the tail starting at $j$ costs at most $M((4j-5)t)/4$.

For $t\le1/2$ the total in these units is at most $.145t+M(3t)/4<.155$. For $t\ge1/2$ take $1,11,13$ separately. For $y\ge5$, $|Q(y^2)|/y\le .066$ by the tangent to $\log y$ at $7.3$. Thus the last two of these three terms together cost at most $.066(1/11+1/13)$. The first costs at most $.1$ for $1/2\le t\le1$ and $.116$ for $t\ge1$. Use $M(5)/4$ and $M(11)/4$, respectively, for the remaining terms. Both totals are below $.155$. \proofref{wheelsum}

Taking $T=\{1\}$ in \eqref{e:reserve} and passing to the limit now gives $.155\cdot1.538=.23839$. For the two stated scales use $b\ge\delta/C$, $e^{V/8}>226.8$ and $\sqrt{25/6}<2.042$. The second error increases by $\sqrt2$ on replacing $z$ by $z/2$.
\end{proof}

\paragraph{Remaining analytic inputs.}
For a neighbour $q=n\pm2$ and an odd prime $\ell$ put $k=\ell-2$. Take $u_\ell=0$ if $\ell\mid n$, $-1$ if $\ell\mid q$ alone and $1/k$ otherwise. Let $i_\ell(d)$ be the indicator of $\ell\mid d$ and $w_\ell(d)=u_\ell^{i_\ell(d)}$, taking $0^0=1$. Gu's weight \cite[eq.~(5)]{src35} is
\begin{align*}
 S_N(n,q)&=\delta\prod_{\ell\mid105}(1+u_\ell)
 \sum_{d,e\in\mathcal D_N} e^{-(d+e)/z}\prod_{\substack{2<\ell<N\\ \ell\ {\rm prime}}}
 \left(w_\ell(d)w_\ell(e)+\frac{\mathbf1_{\ell\mid n}}{\ell-2}i_\ell(d)i_\ell(e)\right).
\end{align*}
Sum the following expression over integers $n$ with $\log n\ge V$ and over the two choices of $q$ to obtain $T_N$.
\[
 \frac{R(n)}{n}\frac{16}{b^2}\Lambda(n)\frac{1+\epsilon E}{u^3}S_N(n,q),
 \qquad t=\log n-V .
\]

For every $\xi>0$ assume there is a finite $L\ge h$ such that
\[
 T_N\le 2\delta\frac{16}{b^2}\int_0^L R_t
   \frac{1+\epsilon E}{u^3}\,G_N(t)\,dt+
   8\delta F_*|Z_N|+\xi,\qquad
 G_N(t)\le\tfrac b4(u-s+rE).
\]
The second inequality follows from the half-scale estimate by rounding $U-V+4\log 2-\eta$ down to $s$. The integrand is continuous on the finite interval. Write the zero contribution in the following form, with the truncation index suppressed:
\begin{align*}
 Z_N&=\sum_i \nu_i\zeta_i H_i/d_i,\quad
 \nu_i\ge0,\quad|\zeta_i|\le1,\quad d_i\ne0,\quad w_i>0,\\
 \sum_i\nu_i w_i/|d_i|^2&\le .000130415742680231,\qquad
 \sum_i\nu_i|H_i|^2/w_i\le .000000373547221312689.
\end{align*}
It suffices to bound all finite partial sums in the two inequalities. These are nonnegative sums and the bounds imply absolute convergence in the first line as well. In the notation of \cite[eq.~(12)]{src35}, $d_i=a+\mathrm{i}\gamma$ with $a=.568$ and $H_i$ is the transformed weight at that zero. The index includes the character and the two sieve divisors. The decimal ceilings round up the two factors in \cite{src2} before the final square root. The explicit formula with its zero-location input and the estimates for the two square sums remain hypotheses here \cite{src35,src2,src43}. The weight estimates have been proved above.

\begin{proposition}\label{thm:price}
Under these inputs $T\le.234437090640462104$. With the starting interval and reported counts,
\[
 B<2.07599605616941.
\]
Using the two sums of positions as well gives $B<2.07599605158322$. \proofref{wheelbound}
\end{proposition}

\begin{proof}
Cauchy--Schwarz on each finite subsum, followed by passage to the limit, gives $8\delta F_*|Z_N|<.00498377867971$. The other term before $\xi$ is at most $8(\delta/b)\int_0^L R_t A(t)\,dt$. A bound uniform in $L$ therefore gives one uniform in $N$ by taking $\xi$ arbitrarily small. For any finite set of centers, the smaller members are distinct, as are the larger members. Use the lower payments from the squares identified below, pass to the limit in $N$ and then increase the set of centers. This proves the required passage from the $T_N$ to $T$. \proofref{component}

To estimate the integral, first discard $R_t$ and expand
\[
 A(t)=u^{-2}-s u^{-3}+\epsilon E u^{-2}
             +(r-\epsilon s)E u^{-3}+\epsilon r E^2 u^{-3}.
\]
The first two terms integrate to at most $1/U-s/(2U^2)$. For the last three take $(a,j)=(8,2),(8,3),(4,3)$ respectively. My estimate is
\[
 \int_0^L e^{-t/a}u^{-j}\,dt
 \le \frac{a}{U^j}\frac{P_j(a/U)}{Q_j(a/U)} .
\]
The rows below give coefficients in increasing powers of $x$.
\[
\begin{array}{c|rrrrr|rrrrr|r}
 &\multicolumn{5}{c|}{P_j}&\multicolumn{5}{c|}{Q_j}&\\
 j&1&x&x^2&x^3&x^4&1&x&x^2&x^3&x^4&k_j\\\hline
 2&1&22&138&240&24&1&24&180&480&360&17280\\
 3&1&25&180&360&24&1&28&252&840&840&60480
\end{array}
\]
The coefficients cancel all powers below degree nine in
\[
 (1+jx)P_jQ_j+x^2(P'_jQ_j-P_jQ'_j)-Q_j^2=k_jx^9 .
\]
For $x=a/u$ the derivative of $-a e^{-t/a}u^{-j}P_j(x)/Q_j(x)$ is therefore at least $e^{-t/a}u^{-j}$. The primitive is nonpositive at $L$. After multiplication by $8C$, the unweighted integral costs at most $.230329709593091$. \proofref{unramped}

Now put the ramp back. In the expansion of $A$, replace $E$ by $1-t/8$ and $E^2$ by $1-t/4$. The resulting rational function $g$ is a lower bound since the three coefficients are positive. Let $m=3h/10$. The tangent line to $g$ at $m$ lies below $g$ on $[0,h]$. Indeed,
\[
 (U+t)^3\{g(t)-g(m)-g'(m)(t-m)\}=(t-m)^2 Q(t)
\]
where $Q$ is quadratic with three positive coefficients. Integrating $1-R_t$ and $t(1-R_t)$ on $[0,h]$ gives $h/2$ and $3h^2/20$. The slope thus contributes zero. We can deduct at least $8C(h/2)g(m)>.0008763402053975$ from the unweighted price. This gives $8C\int_0^L R_t A(t)\,dt<.2294533693877$. \proofref{rampprice}
The actual coefficient is smaller. Multiply the last bound by $1.320323669553/C$ to get an upper bound of $.229453311960752104$. The contribution from the zeros uses the original, larger $C$. Adding the two terms proves the assertion about $T$. Add either of the two bounds on $B-T$. \proofref{pricescaled}
\end{proof}

With only the count data, the same argument as in Proposition~\ref{thm:drift} gives
\[
 B\le 2.075996056169408313851500326200+
         \frac{2D}{10^{18}-10}.
\]
In particular $D\le7{,}794{,}515{,}295{,}843$ suffices for the former target of $2.0760116452$. The increase in tolerance comes from the smaller integral. It provides no evidence about the actual size of $D$. \proofref{polejoint}

\paragraph{Why the weights suffice.}
Expand the product in $S_N$. For each choice of diagonal entries the double sum is a nonnegative coefficient times a square. Keeping only the term with no diagonal entries leaves
\[
 \delta\prod_{\ell\mid105}(1+u_\ell)
 \left(\sum_{d\in\mathcal D_N}e^{-d/z}\prod_{\ell\mid d}u_\ell\right)^2.
\]
All terms in the definition of $T_N$ are nonnegative. For fixed $N$, $S_N$ is bounded independently of $n$ since each local factor has modulus at most two. The remaining factor is $O_b(1/(n\log^2 n))$. For $n\ge3$ this last function is bounded by $1/\log(n-1)-1/\log n$. Thus $T_N$ is finite. \proofref{tensor}

When $n$ and $q$ are both prime the prefactor of the square is one. Let $S$ denote the limiting square. For $d<n-2$ all the factors in its inner sum agree with those of $G^*(z)$. The other terms cost at most
\[
 2\sum_{d\ge n-2}e^{-d/z}
 \le\frac{2e^{-v-40}}{1-e^{-1/(2z)}}
 \le 10^{-10}bE .
\]
Indeed $d/(2z)\ge e^{3v/4}\ge v+40$ in that range. Keep the other half of the exponential to sum the geometric series. The reciprocal of the denominator is at most $1+2z$. In particular the limiting inner sum is at least $G^*(z)-10^{-10}bE>0$. \proofref{payment}

Put $d_0=.009068932773+10^{-10}$. The limiting payment from this square at $n=e^{V+t}$ is $R(n)/n$ times
\[
 \frac{16}{b^2}(V+t)\frac{1+\epsilon E}{u^3}\,S.
\]
To see that the multiplier is at least one, write $G=G^*(z)$ and put $\eta_0=2.16805922\le\eta$ and $q_0=4d_0/(V+\eta_0)$. The polynomial $(V+t)(V+t+\eta_0)^2-u^3$ has positive coefficients. For $0\le y\le1$, the cubic $(1+\epsilon y)(1-q_0y)^2$ lies above its chord and both endpoints are at least one. Use $y=E$ and $4(G/b-10^{-10}E)\ge(V+t+\eta_0)(1-q_0E)\ge0$. Below $e^V$ the payments may vanish. \proofref{scale} \proofref{bothG}

\subsection{How many of the 99 digits enter the result?}
The three cumulative position sums in \cite{src34} have 31, 33 and 35 digits. I tried erasing the last few digits of each one. For the two bounds together I could erase 65. I could also show why erasing one more fails in this particular calculation.

Write $M_j$ for the sum of both primes in all pairs with center below $10^j$, $j=17,18,19$, and $m_j$ for the corresponding reported sum. The two moment differences used above are $m_{18}-m_{17}$ and $m_{19}-m_{18}$. Let $e_j=M_j-m_j$. If $(r,s)$ are the two prices used for the same endpoint in the two decades, put
\[
 Q_{r,s}=10^{18}\left(\frac{e_{18}-e_{17}}{r^2}+\frac{e_{19}-e_{18}}{s^2}\right).
\]
By the two block inequalities, in units of $10^{-18}$ the debit against the lower endpoint is $Q_{u_1,u_2}$ and the debit against the upper endpoint is $-Q_{v_1,v_2}$. This keeps the two occurrences of $e_{18}$ together. For the lower endpoint add the count debit $1.473D+.886J$ of Proposition~\ref{thm:drift}. For the tighter upper endpoint I use the exact block counts. \proofref{momentprice}

Keeping $i$ leading digits of a $w$-digit integer $m$ gives the interval
$[h\lfloor m/h\rfloor,h(\lfloor m/h\rfloor+1))$ with $h=10^{w-i}$. Take its closure and allow the three sums to vary independently. As $r<s$, the largest lower debit uses the left endpoint for $M_{17}$ and the right endpoints for $M_{18},M_{19}$. Reverse the choices for the upper debit. The table gives the least total number of digits with zero count debit and the count error still affordable at one minimizing choice. The second line assumes the four levels of summation above.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Target & Digits at $17,18,19$ & Total & Sufficient $D$\\
\midrule
$B>1.84180169704896$ & $10,12,12$ & 34 & $\le274$\\
Same, four levels & $9,11,10$ & 30 & $\le10{,}811$\\
$B<2.07601163765$ & $7,8,9$ & 24 & $0$\\
\bottomrule
\end{tabular}
\end{center}
The respective debits from the digits alone are below $6074.945$, $183979.495$ and $3912179$. For example the first leaves enough for $2.359\cdot274$. The last line assumes $T\le.2344526767$. With exact counts and the original starting interval the first choice also suffices for the last line. \proofref{digitcosts}

For minimality, more digits can only decrease the worst debit. In the first line, even allowing 33 digits at each of the other two positions, $8$ digits at $17$, $11$ at $18$ or $11$ at $19$ each give a debit above $6723.398140312167$. That leaves only $(9,12,12)$ with total at most 33, and it also fails. For the second line, any triple with total at most 29 is bounded coordinatewise by one of
\[
 (7,29,29),\ (29,9,29),\ (29,29,9),\ (8,10,11),\ (8,11,10),\ (9,10,10).
\]
For the last line the three triples are $(6,23,23)$, $(23,7,23)$ and $(23,23,8)$. The six substitutions for the second line all give debits above $209483.398140312167$. The three for the last line give debits above $7251703.101726405791$. I count a digit beyond the last as giving no further refinement. These minima concern independent decimal intervals and fixed prices. They say nothing about the accuracy of the original counts. \proofref{digitmin}

\section{How to repeat the calculations}\label{sec:repeat}

For the weighted sums in Section~\ref{sec:moments} open the all-factor equation in the calculator. Enter the left endpoint and set the error allowance. Automatic mode uses the midpoint correction in \eqref{eq:centre} and shows the number of sums needed. To recover a count, provide the sums in decreasing order of the argument and the maximum absolute error per sum. The calculator uses rational upper bounds on the arguments in the error calculation. It does not generate the observations. The three-sum example reproduces Proposition~\ref{prop:range-demo}. For Corollary~\ref{cor:late} use step one, scale $1/2$ and ten overlapping bounds. Compare trial deficits $0.019684675944$ and $0.019684675945$ in units of $M/L$. The first would suffice. The second accepts a table with zero twins by Theorem~\ref{thm:best}. Select \emph{Try two bounds together} to reproduce the example after Theorem~\ref{thm:paired-score}. For the separate test in Section~\ref{sec:misses}, enter an upper bound on the drop in units of $M/L$, with scale $1/2$. Use \emph{Combine a group and a drop} for the two $0.20$ bounds in Section~\ref{sec:split-drop}. The button \emph{Compare three trial bounds} reproduces the example after Theorem~\ref{thm:sweep}. The \href{\repo/blob/main/Lean/Proofs/PairedSelect.lean}{Lean proof of the paired estimate} uses the analytic library in the unified build.

For \eqref{eq:two-grid} select \emph{Two sums} or \emph{Only $F_2$} in the fixed screen calculation. Select \emph{Solve for $F_3$} to compare the sufficient bounds given by \eqref{eq:seven-score} and \eqref{eq:two-grid}. The question mark denotes an omitted input. Select \emph{All three} for the $-0.73$ example and \emph{Twelve sums} for Section~\ref{sec:ladder}.

Select \emph{Four percent} or \emph{Six hits} to reproduce the two rows following \eqref{eq:slide-calculator}. Select \emph{Moving cutoff} for the sum in \eqref{eq:slide-sum}. These calculations take a proposed lower bound on the fraction of survivors with one or four factors. The calculator does not infer the rate from the size of the interval.

For the other calculations start with the two sieves in Section~\ref{sec:measured}. The calculator uses rational arithmetic for the count constraints. A proposed input is a hypothesis until a proof or data source supplies it. The finite tests and the analytic estimates use different quantifiers. A table of observations at one value of $X$ does not give an estimate on arbitrarily late intervals.

For the comparison with single-prime deletion in Section~\ref{sec:marks}, put $m(\varnothing)=34$ and
\[
 m(S)=\min_{q\in S}\min\{n:n-\lfloor n/q\rfloor\ge m(S\setminus\{q\})\}.
\]
The recurrence tries every order on the eleven primes through 31. It gives 187. The overlap step uses information absent from this recurrence.

The \href{\repo/tree/main/Lean}{unified project} checks the 2,034 distinct theorems behind the superscript Lean links with Lean 4.38.0-rc2. A single import brings in the sieve arguments, the analytic calculation in Section~\ref{sec:signed} and the verification of Corollary~\ref{cor:ford} and Theorem~\ref{thm:paired} using the libraries in \cite{src49}. The latter verification expands the condition on three consecutive primes and has no hypotheses. The implication in Section~\ref{sec:signed} concludes with the twin prime statement in PaperLib \cite{src12}. The unresolved prime estimates and the empirical inputs to the Brun calculation are explicit hypotheses. The \href{\repo/blob/main/PrimeWindows-Appendix.pdf}{source appendix} lists the project files retained for this build. The comparison tables also link to the original calculations.

The \href{\repo/blob/main/REPRODUCE.md}{reproduction guide} gives the build commands and the versions used for the counts. To check a particular implication, follow its link in the \href{\repo/blob/main/paper/PROOFS.md}{theorem index} and read the hypotheses in the Lean statement. Of the 19 comparisons in the \href{\repo/blob/main/paper/status.pdf}{proof audit}, three have proofs in the stated ranges without further inputs (\linkrow{E7}, \linkrow{E26}, \linkrow{E27}). The other 16 use data, theorems from the literature or estimates still to be proved. The index and the audit identify those dependencies separately.

\section{What I would try next}\label{sec:next}

I would start with \eqref{eq:slide-open}. Can I estimate the number of neighbors with $\Omega(p+2)\equiv1\bmod3$ without separately estimating the primes in that group? The question gets harder as I raise the cutoff. Fewer composites can pass for primes, but I lose the other survivors at the same time.

I would try to bound $F_2+0.445 F_3$ directly. Equation~\eqref{eq:two-grid} gives a numerical target. If I bound the sums separately, the two estimates have to hold on the same intervals. I would also look for a lower bound on the signed difference in \eqref{eq:joint}. The useful test is whether the new information distinguishes a prime from a product of two primes that survives every cutoff in the table. The calculation in Section~\ref{sec:calculation} supplies a way to reject a proposed input that cannot do that, even at its most favorable value.

I would try to bound $F_X(r)-2F_X(r/2)$ directly, keeping the sign of the error. I would also bound $F_X(r)-F_X(r/2)$ on the same intervals and use \eqref{eq:both-rule}. The bounds on $T-H_m$ alone cannot force $T>0$.

Here are the other experiments I would run. Some of them only test how well we can estimate an error or choose the shifts. I list them separately because improving either of those can leave the minimum number of twins equal to zero.

\paragraph{Choosing shifts (E7, E9).}
For \linkrow{E7} I would try to close the interval $167\le A(34)\le181$ from both ends. For the lower end, exhibit a set of 167 integers from which no 34 admissible marks can be chosen. For the upper end, try simultaneous omissions on 180 entries and certify every branch, including ties. For \linkrow{E9}, the width of the pattern on multiples of six is already optimal at 34 marks. To shorten the guaranteed gap I would try two hits at fewer marks, or exclude the longest difference when it is the only one available.

\paragraph{Smooth differences (E12--E15).}
For each of the four prime cutoffs $37,41,43,47$ I would keep the cutoff fixed and reduce the width. Join two positions if their positive difference has no prime factor above the cutoff. Look for 34 mutually joined positions omitting a residue at each prime through 31. A successful search certifies a pattern. To obtain a recurring consecutive gap from it, use the same weighted mean as in \linkrow{E8}. To claim a minimum width, certify infeasibility at every smaller width, or at the largest smaller width by containment.

\paragraph{Counting prime hits (E16--E18).}
Evaluate the two weights on the same tuples. For \linkrow{E16} check the first block, the discarded profiles and the signed sum over prime hits separately. For \linkrow{E17} keep the signed sum and change the last two coordinates of the quadratic form. For \linkrow{E18} bound the insertion score before losses in the same normalization. These checks would tell us how much of the gain in the integral calculation survives when applied to primes.

\paragraph{Counting products (E22, E23).}
At $b=.75$ and $.6744$ bound the products $rq$ that were counted in \linkrow{E21} but have $r>q^b$, $r\le q$ prime. Test the two costs separately. An estimate for two-prime products cannot pay for the three-prime sum in \linkrow{E21}.

\paragraph{Screening errors (E26, E27).}
For base two I would lower the cutoff $\log\log\log x\ge4096$ by redoing the inequalities before rounding. For a varying base I would record where the bound on its size is used and optimize those inequalities together. For either test I would also count the errors at $p+2$ with $p$ prime. At present the error bound counts composites regardless of what precedes them.

\begin{table}[p]
\caption{External comparisons. Read each line with the hypotheses in its group. A smaller coefficient has meaning only for the same population and assumptions.}\label{tab:external}
\tableface
\begin{tabularx}{\linewidth}{@{}L{.043\linewidth}V L{.178\linewidth}L{.193\linewidth}L{.158\linewidth}L{.113\linewidth}L{.078\linewidth}@{}}
\toprule
ID & Quantity & Reference & Our result & Change & Links & Status\\
\midrule
\catrow{7}{Unconditional calculations and consequences of cited results}
\rid{E7} & $A(34)$, $A(38)$, $A(50)$ \cite{src6}, \cite{src26} & $187^*,211,295$ & \go{calculator/SingleBaseline}{$181$}, \go{calculator/Selection38}{$207$}, \go{calculator/Weighted50}{$291$} & $-6^*,-4,-4$ & \toid{E8}, \linkrow{E10} & Better\\
\rid{E26} & Base two \cite{src14} & $x^{1-v/(2u)}$ & \go{calculator/FermatColumns}{$\frac{x^{1-s/(2u)}}{25Y^2}$} & $\div(25Y^2 x^{\frac{s-v}{2u}})$ & \sameid{E27} & Better\\
\rid{E27} & Allowed bases \cite{src14} & $2\le A\le x$ & \go{calculator/FermatColumns}{$2\le A\le e^{Y^2/400}$} & $\log A$ cap $\times Y/400$ & \sameid{E26} & Better\\
\rid{E28} & Base-two growth \cite{src15} & $C(x)=x^{1-o(1)}$ & \go{src/CarmichaelGate}{$P_2(x)=x^{1-o(1)}$} & By inclusion & \sameid{E26} & No\\
\rid{E24} & Bases 2, 3 \cite{src11} & $O(N^{2/3})$ & \go{src/PartnerQuarter}{$O(N^{13/21}/\log N)$} & Restricted set & \fromid{I15} & No\\
\catrow{7}{Reciprocal sums from published data. E2 also needs the analytic inputs of Section~\ref{sec:pole}.}
\rid{E1} & Finite lower bound on $B$ \cite{src1} & $1.841801696727904$ & \go{calculator/RightObserved}{$1.84180170074071$}\newline\go{calculator/RightObserved}{$1.84180170532689$} & $+4.01\cdot10^{-9}$\newline$+8.60\cdot10^{-9}$ & \sameid{E4} & Data\\
\rid{E2} & Upper bound on $B$ \cite{src2} & $2.0760415264$ & \go{calculator/BrunWithoutWeights}{$2.07599605616941$}\newline\go{calculator/BrunWithoutWeights}{$2.07599605158322$} & $-.00004547023059$\newline$-.00004547481678$ & \fromid{E3} & If\\
\rid{E3} & Finite complement \cite{src35} & $1.84158884968$ & \go{calculator/DirectCredit}{$1.84155896095$} & $-.00002988873$ & \toid{E2} & Data\\
\rid{E4} & Width at $10^{19}$ \cite{src3} & $1.50005\cdot10^{-5}$ & \go{src/BrunWidth}{$3.15349\cdot10^{-8}$} & $475.68$ times narrower & \sameid{E1}, \linkrow{E3} & Data\\
\rid{E5} & Pairs to $10^{19}$ \cite{src4} & $7237518093734545$ & \go{src/brun/Check}{$7237518093734545$} & $0$ pairs & \sameid{E4} & Data\\
\catrow{7}{Changing a sieve input. E19 is a requirement. E20--E23 are conditional.}
\rid{E19} & Outer sum \cite{src8} & Prime marks & \go{src/ShiftMarks}{Odd marks} & Absolute errors required & Independent & No\\
\rid{E20} & Twin cap \cite{src9} & $3.187026454$ & \go{calculator/GroupBudget}{$3.185724292952299$}\newline\go{calculator/GroupTransfer}{$3.185136280952299$} & $-.001302161048$\newline$-.001890173048$ & \toid{I14} & If\\
\rid{E21} & At most two factors \cite{src10} & $1.2820398166$ & \go{calculator/SingleConclusion}{$1.288202979676815$}\newline\go{calculator/CancelResult}{$1.288597718360015$} & $+.006163163076$\newline$+.006557901760$ & \toid{E22}, \linkrow{E23} & If\\
\rid{E22} & $b=.75$ \cite{src10} & $.350959440$ & \go{calculator/SingleConclusion}{$.353038660935258$}\newline\go{calculator/CancelResult}{$.353433399618458$} & $+.002079220935$\newline$+.002473959618$ & \toid{I14} & If\\
\rid{E23} & $b=.6744$ \cite{src10} & $.007082942$ & \go{calculator/SingleConclusion}{$.007653837892488$}\newline\go{calculator/CancelResult}{$.008048576575688$} & $+.000570895892$\newline$+.000965634575$ & \fromid{E21} & If\\
\rid{E25} & Twin primes \cite{src12} & Open & \go{calculator/SignedWindow}{Open} & No conclusion & \sameid{I14} & No\\
\bottomrule
\end{tabularx}
\par\medskip\raggedright
The row labels link the tables. Select an entry under Our result to see the relevant source.
A link marked Feeds or Uses follows a mathematical dependency. With denotes a common input or population. Needs denotes a conditional application. A link need not transmit a numerical change.
\par\smallskip
Better means a proved improvement over the cited bound with matching parameters. It makes no claim of priority. Data denotes a calculation from an external census. If marks a conclusion that requires a further estimate. No means there is no comparable gain. In E7 the asterisk denotes the best order of single deletions for 34 shifts. The comparison with 211 is for 38 shifts and the comparison with 295 is for 50 shifts.
\par\smallskip
For E26 and E27, use Theorem~\ref{thm:wide} with $v\ge4096$. For E28, $C(x)$ counts Carmichael numbers. The exponent for E24 is for the restricted products in Section~\ref{sec:screen}.
In E1--E4 see Section~\ref{sec:brun} for exact endpoints and the comparison holding all data fixed. E20--E23 use $H(x)$ as the unit. The second E20 figure includes the additional saving $\Delta$ of Section~\ref{sec:groups}. For E21--E23 the first figure uses only the direct deduction and the second uses both deductions of Section~\ref{sec:products}. Changes are rounded.
\end{table}

\begin{table}[p]
\caption*{\textbf{Table~\ref{tab:external} continued.} Consecutive prime gaps. An admissible pattern, two prime hits and a consecutive pair are three different assertions.}
\tableface
\begin{tabularx}{\linewidth}{@{}L{.043\linewidth}V L{.178\linewidth}L{.193\linewidth}L{.158\linewidth}L{.113\linewidth}L{.078\linewidth}@{}}
\toprule
ID & Quantity & Reference & Our result & Change & Links & Status\\
\midrule
\catrow{7}{Gap sizes. E8 uses 50 forms first, then 34 shifts with the estimates in Section~\ref{sec:gap}.}
\rid{E6} & Recurring gap \cite{src5} & $\le156$ & \go{src/Gap156}{$\le156$} & $0$ & \sameid{E17} & No\\
\rid{E8} & Sizes to $10^6$ \cite{src6}, \cite{src49} & $3{,}401$ in $P_-$ & \go{calculator/recurrence/Certified}{$3{,}509$ (50)}\newline\go{calculator/LastRows}{$5{,}596$ (34)} & $+108$\newline$+2{,}195$ & \fromid{E7}, \linkrow{E10} & Lean\newline Cited\\
\rid{E9} & Multiple of $6a$ \cite{src6} & $d\le510a$ & \go{calculator/recurrence/SixGrid}{$d\le510a$ (50)}\newline\go{calculator/OneProgression}{$d\le324a$ (34)} & $0$\newline$-186a$ & \sameid{E8} & Lean\newline Cited\\
\rid{E10} & Previous gap \cite{src6} & Unbounded & \go{calculator/FullThreshold}{$>c\log x$} & $bx/\log^{34}x$ triples & \toid{E8}, \linkrow{E9} & If\\
\catrow{7}{Prime differences, as in \cite{src7}. Cited uses the two-hit preprint \cite{src5} for 34 marks.}
\rid{E11} & 31-smooth $d$~\cite{src7} & $d\le3{,}240$ & \go{calculator/DifferenceRows}{$d\le2{,}880$} & $-360$ & \sameid{I1} & Cited\\
\rid{E12} & 37-smooth $d$~\cite{src7} & $d\le3{,}240$ & \go{calculator/DifferenceRows}{$d\le1{,}320$} & $-1{,}920$ & \sameid{I1} & Cited\\
\rid{E13} & 41-smooth $d$~\cite{src7} & $d\le3{,}240$ & \go{calculator/DifferenceRows}{$d\le1{,}080$} & $-2{,}160$ & \sameid{I1} & Cited\\
\rid{E14} & 43-smooth $d$~\cite{src7} & $d\le3{,}240$ & \go{calculator/DifferenceRows}{$d\le456$} & $-2{,}784$ & \sameid{I1} & Cited\\
\rid{E15} & 47-smooth $d$~\cite{src7} & $d\le3{,}240$ & \go{calculator/DifferenceRows}{$d\le336$} & $-2{,}904$ & \sameid{I1} & Cited\\
\catrow{7}{Sieve scores. The passage from the integrals to prime sums is conditional.}
\rid{E16} & Original trial~\cite{src5} & $6.605$ ppm & \go{calculator/RootScores}{$26.01468994$ ppm} & $+19.40968994$ ppm & \toid{E8}, \linkrow{E18} & If\\
\rid{E17} & Revised trial~\cite{src5} & $6.605$ ppm & \go{calculator/RootScores}{$26.05122716$ ppm} & $+19.44622716$ ppm & \toid{E10}, \linkrow{I10} & If\\
\rid{E18} & Loss fraction~\cite{src5} & $<.9999919$ & \go{calculator/RootScores}{$<.99996808629$} & $-.00002381371$ & \fromid{E16} & If\\
\bottomrule
\end{tabularx}
\par\medskip\raggedright
For E6 the reference is the two-hit assertion in \cite{src5}. In E8 and E9 Lean proves the first line including the prime input. Each second line uses Lemma~3.1115 of \cite{src5}. Here $P_-$ consists of recurring gaps with arbitrarily large preceding gaps. The set $P_{\log}$ also specifies a logarithmic preceding gap and a lower bound on frequency along a sequence. Counts are lower bounds. E9 compares guarantees for a fixed integer $a\ge1$.
\par\smallskip
For E11--E15 the reference pattern in \cite{src7} gives differences with all prime factors at most 31 and hence also at most the larger cutoffs. The displayed widths on the right are for different patterns. Concluding that one of the differences occurs infinitely often between consecutive primes requires local control over the intervening positions.
\par\smallskip
The numerical inequalities in E16--E18 are proved for the stated integrals. To draw conclusions about primes one needs a comparison with the limiting weighted sums. The unit in E16 and E17 is one part per million of excess over one weighted prime hit. E18 measures the fraction of the original excess lost in the passage to the final score. Increasing the weighted average need not reduce the diameter of the admitted tuple.
\end{table}

\begin{table}[p]
\caption{Internal comparisons. Each row holds fixed the population and assumptions specified in the text. A change in a trial input measures sensitivity.}\label{tab:internal}
\tableface
\begin{tabularx}{\linewidth}{@{}L{.045\linewidth}V L{.152\linewidth}L{.200\linewidth}L{.178\linewidth}L{.134\linewidth}@{}}
\toprule
ID & Quantity & Earlier & Our result & Change & Links\\
\midrule
\catrow{6}{Patterns and starts. I2--I9 and I19 assume eventual absence of gaps at most 154.}
\rid{I1} & Mark pairs equal mod 31 & $\ge3$ of 561 & \go{src/GapResidueLimit}{$\ge4$ of 561} & $+1$ & \sameid{E11}\\
\rid{I2} & Recurring gap sizes to 208 & $\ge1$ & \go{src/GapSix}{$\ge6$} & $+5$ & \toid{I4}\\
\rid{I3} & Starts of 156 modulo 73 & $\ge1$ class & \go{src/GapAllClasses}{all 71 classes} & $+70$ & \sameid{I5}\\
\rid{I4} & Recurring gap sizes to $10^6$ & $\ge6{,}414$ & \go{src/GapBlockCount}{$\ge14{,}286$} & $+7{,}872$ & \fromid{I2}\\
\rid{I5} & Starts of 156 by residue & $1{,}836$ mod $31\#$ & \go{src/GapEndAssembly}{$75{,}276$ mod $Q$} & $+73{,}440$ & \toid{I7}\\
\rid{I6} & Block and residue labels & $\ge249{,}951$ & \go{src/GapBlockLabels}{$\ge591{,}387{,}840$} & $+591{,}137{,}889$ & \toid{I7},\,\linkrow{I8}\\
\rid{I7} & Starts with $g_n\le10^6$ & $\ge325{,}231$ & \go{src/GapMatched}{$\ge591{,}463{,}116$} & $+591{,}137{,}885$ & \toid{I9}\\
\rid{I8} & Starts with $g_n>10^6$ & $\ge5{,}555$ & \go{src/GapMatched}{$\ge591{,}387{,}840$} & $+591{,}382{,}285$ & \toid{I9}\\
\rid{I9} & Excluded starts per class & $330{,}785$ & \go{src/GapRightFlow}{$1{,}182{,}850{,}955$} & $+1{,}182{,}520{,}170$ & \toid{I21}\\
\rid{I19} & Copies of each label & $1$ & \go{src/GapLabelCopies}{any fixed $K\ge1$} & $\times K$ & \toid{I7},\,\linkrow{I8}\\
\catrow{6}{Isolated endpoint pairs with the sample and weight assumptions of Section~\ref{sec:gap}}
\rid{I10} & Required pair weight in ppm & $>6.227816$ & \go{calculator/ScoreProof}{$>24.55973$} & $3.944$ times larger & \toid{I12},\,\linkrow{I21}\\
\rid{I11} & Isolated starts, $R\ge156$ & $\le x$ & \go{src/GapFlankJoint}{$\le 1+\lfloor\frac{x-1}{157+R}\rfloor$} & spacing $157+R$ & \toid{I21}\\
\rid{I12} & Auxiliary square in ppm~\cite{src16} & budget $24.55973$ & \go{src/GapTraceCost}{cost $>5{,}502.96253$} & $>224\times$ too high & \fromid{I10}\\
\rid{I13} & Sifted starts in one class & $O(x/\log x)$ & \go{src/GapMarkedJoint}{$O(x/\log^{34}x)$} & $33$ log powers & \toid{I21}\\
\rid{I20} & Leading term in I13 & $1$ & \go{src/GapWheelJoint}{$<1/1{,}150{,}392$} & $24$ primes & \toid{I13}\\
\rid{I21} & Cap times count & All survivors & \go{calculator/LiveCap}{$>24.55710854$ ppm} & Forced cost & \fromid{I9},\,\linkrow{I11},\,\linkrow{I13}\\
\catrow{6}{Cumulative counts and tests for composites}
\rid{I14} & First multiplier of $y$ & $10$ & \go{calculator/CancelWindow}{$10$} & 9 steps to 9 & \fromid{E20},\,\linkrow{E22}\\
\rid{I15} & Two-base error bound & $26\cdot2^{13j}/(4j)$ & \go{src/PartnerQuarter}{$5\cdot2^{13j}/(16j)$} & $20.8$ times smaller & \toid{E24}\\
\rid{I16} & Growing base list & $O(N^{13/21}/\log N)$ & \go{src/PartnerDense}{$O(N^{3/7}\log\log N)$} & $-4/21$ in power & \ifid{E25}\\
\rid{I17} & Error rate at $N=2^{4096}$ & $6/2^{42}$ & \go{src/GapTransfer64}{$4/(5\cdot2^{64})$} & $\div31{,}457{,}280$ & \ifid{I10}\\
\rid{I18} & Error cost in disjoint windows & $157ED$ & \go{src/GapPacked}{$ED$} & $\div157$ & \ifid{I10}\\
\bottomrule
\end{tabularx}
\par\medskip\raggedright
I3--I9 and I19 also use the local or frequency assumptions described in Section~\ref{sec:gap} where needed. I7--I9 count distinct starts for one copy of each label. I12 measures a cost that exceeds the available allowance. I20 changes a leading coefficient. I21 gives the cost forced by eventual separation under the stated estimates. An upper bound at or below the displayed threshold would contradict that separation. Proposition~\ref{thm:cap} explains why I20 alone cannot supply it.
\par\smallskip
The steps in I14 each lower the proposed cap by $.0005$. I15 and I16 count false positives among $A_{.75}$. In I17 the denominator $N$ is the ambient cutoff. I18 uses $E$ individual errors and cost $D$ per affected window.
\end{table}
\end{document}